\documentclass[10pt,a4paper,reqno]{amsart}

\usepackage[OT1]{fontenc}
\usepackage{amsmath,amssymb,mathrsfs}
\usepackage{tikz-cd}
\usepackage[margin=27mm,top=26mm,bottom=27mm,headheight=16pt]{geometry}
\usepackage[hyphens]{url}
\usepackage[unicode,hypertexnames=false,hidelinks]{hyperref}

\let\S\secmark
\hypersetup{pdftitle={Kato's main conjecture II: The residually reducible case},pdfauthor={Fan Yangyu, Wan Xin}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\newtheorem*{mainC}{Theorem C}
\newtheorem*{mainD}{Theorem D}
\newtheorem*{mainE}{Theorem E}
\newtheorem*{mainF}{Theorem F}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}

\newcommand{\cO}{\mathcal O}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\C}{\mathbf C}
\newcommand{\R}{\mathbf R}
\newcommand{\Qp}{\mathbf Q_p}
\newcommand{\Zp}{\mathbf Z_p}
\DeclareMathOperator{\Fil}{Fil}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\loc}{loc}
\DeclareMathOperator{\inv}{inv}
\DeclareMathOperator{\Sha}{Sha}
\title[Kato's main conjecture II]{Kato's main conjecture II: The residually reducible case}
\author{Fan Yangyu}
\address{School of Mathematics and Statistics, Beijing Institute of Technology, Beijing, China}
\author{Wan Xin}
\address{Academy of Mathematics and Systems Science, Chinese Academy of Sciences, Beijing, China}
\date{}
\begin{document}
\begin{abstract}
We establish Kato's integral cyclotomic main conjecture for
cuspidal newforms with globally reducible residual semisimplification
and supercuspidal component at an odd prime $p$, by reduction to good
ordinary forms and comparison of Rankin--Selberg constructions.
Together with Part I, this treats every residual representation at
odd supercuspidal primes, in all weights and on all tame branches.
For the minimal $p$-adic interpolation we compute the coefficient
in the Bloch--Kato Selmer rank degree for arbitrary stable lattices
and Hodge sections. Using the cited finiteness and polar height
results, we obtain the $p$-adic Birch--Swinnerton-Dyer formula for
elliptic curves, modular abelian varieties and cyclotomic base changes.
With the stated realization and period inputs we obtain exact central
order in all even weights. We also prove noncentral critical-value
formulas and converse criteria for the determinant assertion.
\end{abstract}
\maketitle

\section*{Introduction}

Kato's main conjecture relates the cyclotomic zeta class of a
modular form to the integral determinant of its global Iwasawa
cohomology \cite[Conjecture 12.10]{Ka}. In Part I \cite{Comp} we
considered forms with absolutely irreducible global residual
representation. We now treat the remaining residual case at odd supercuspidal
primes and derive the corresponding arithmetic formulas for arbitrary
stable lattices.

\subsection*{1. Kato's main conjecture}
Let $f$ be a normalized cuspidal newform of weight $\kappa\ge2$ and
level $N$, and let $p$ be an odd prime. Write $E$, $\cO$, $\mathbf k$
and $\varpi$ for a coefficient field, its ring of integers, its
residue field and a uniformizer, respectively. As in Part I, let
$V_{f,\mathrm{ar}}=V_1(f)^\vee$, where $V_1(f)$ is the cohomological
representation, and let $T_{f,\mathrm{ar}}$ be a stable lattice.
Write $\chi_{\rm cyc}=\omega\Psi$ for the arithmetic cyclotomic
character, with its Teichm\"uller and principal parts, and put
\[
 \Gamma=1+p\Zp,\qquad \Lambda=\cO[[\Gamma]],\qquad X=[1+p]-1.
\]
For $b\in\Z/(p-1)\Z$ set $T=T_{f,\mathrm{ar}}\omega^{-b}$ and
\[
 C_b=C(T)=R\Gamma\bigl(G_{\Q,S},T\otimes_{\cO}
                         \Lambda(\Psi^{-1})\bigr),
\]
where $S$ contains $p,\infty$, the primes dividing $N$ and all
ramified primes. The action on the second factor is
$g\mapsto[\Psi(g)]^{-1}$. Use the supported Kato class $z_{S,b}$
at arithmetic index one, with primitive negative Betti input as
in \cite[Introduction and \S5]{Comp}. The Euler multiplier at
$q\in S\setminus\{p,\infty\}$ is
\[
 P_{f,q}\bigl(q^{-1}\omega(q)^{-b}[\langle q\rangle]^{-1}\bigr),
 \qquad
 P_{f,q}(Z)=\det(1-Z\operatorname{Fr}_{q,\mathrm{geom}}
                      \mid V_1(f)^{I_q}),
\]
where $\langle q\rangle=q/\omega(q)$ and $I_q$ denotes inertia.

The generic cohomology of $C_b$ is a line in degree one. Let
$w_T$ be the image of a basis of $\det^{-1}_\Lambda C_b$ under
this generic identification. Thus $z_{S,b}=U_{f,b}w_T$ with
$U_{f,b}\in\operatorname{Frac}\Lambda$. The integral determinant
form of the conjecture is the assertion $U_{f,b}\in\Lambda^\times$.
It does not involve a choice of local height or Hodge section.

\begin{mainA}[Supercuspidal primes]
Suppose that $f$ has supercuspidal local component at the odd
prime $p$. If the global residual semisimplification of
$V_{f,\mathrm{ar}}$ over $\overline{\mathbf k}$ is reducible, then
for every branch $b$, every stable lattice and every common
support $S$ as above,
\[
 z_{S,b}=U_{f,b}w_T,\qquad U_{f,b}\in\Lambda^\times.
\]
In conjunction with Part I, Theorem A, the same assertion holds
without any condition on the global residual representation.
For every lattice satisfying $H^0(\Q,T/\varpi T)=0$, one also has
$z_{S,b}\in H^1(C_b)$ and
\[
 \operatorname{char}_\Lambda\bigl(H^1(C_b)/\Lambda z_{S,b}\bigr)
      =\operatorname{char}_\Lambda H^2(C_b).
\]
Such a lattice exists on each branch after a finite coefficient
extension. There is no restriction on the weight, nebentype,
rank or residual characters at $p$ beyond the hypotheses above.
\end{mainA}

The reducible case is Theorem~\ref{th:reducible}; the combined
statement is Theorem~\ref{th:all}. We also prove that the
supported determinant assertion for a residually reducible
supercuspidal newform reduces to that for a good ordinary
newform of weight between $2$ and $p+1$, with the same twisted
residual pair (Theorem~\ref{th:openred}). In particular the
ordinary calculation in this paper is used to establish the
supercuspidal assertion, rather than to assert a main conjecture
for every local type in the reducible case.

\subsection*{2. The central leading term}
Suppose henceforth in this subsection that $\kappa=2c\ge2$ and
$f$ is supercuspidal at $p$. Put
\[
 \begin{aligned}
 T&=T_{f,\mathrm{ar}}(1-c),& V&=T[1/p]=V_1(f^*)(c),\\
 T^\dagger&=\operatorname{Hom}_{\cO}(T,\cO(1)),&
 V^\dagger&=T^\dagger[1/p]=V_1(f)(c),\\
 A&=V/T,& A^\dagger&=V^\dagger/T^\dagger.
 \end{aligned}
\]
Here $f^*$ is the conjugate newform. For any one of these modules
write $\mathcal S(\cdot)$ for the Bloch--Kato Selmer group,
with the propagated finite local conditions on lattices and
quotients. Write $M_{\rm fr}$ for the quotient of a finitely
generated module by torsion, and $M_{\rm div}$ for the maximal
divisible subgroup of a discrete module. Put
\[
 \mathcal X^\dagger=\mathcal S(A^\dagger)/
                              \mathcal S(A^\dagger)_{\rm div}.
\]
This is a finite module, regardless of whether the full discrete
Selmer group is finite. For a finite $\cO$-module $M$ let
$\mathfrak f(M)=\operatorname{Fitt}_{\cO}(M)$.

Let $\mathfrak s$ be a section of the Hodge quotient of
$D_{\rm dR}(V)$ and choose a nonzero algebraic vector
$\alpha\in\Fil^0D_{\rm dR}(V)$. At a supercuspidal prime both
crystalline modules vanish. The finite local groups of $V$ and
$V^\dagger$ at $p$ are lines, and the Bloch--Kato logarithm on
$H^1_f(\Qp,V^\dagger)$ is an isomorphism onto its tangent line.
For a generator $y_0$ of $H^1_f(\Qp,T^\dagger)_{\rm fr}$ put
$d_\alpha=\langle\alpha,\log_{V^\dagger}y_0\rangle$ (up to the
fixed reciprocity sign). The corresponding arithmetic ideal is
\[
 \begin{aligned}
 \mathfrak c_q(T^\dagger)&=
   \mathfrak f\bigl((H^1(I_q,T^\dagger)_{\rm tors})^{F_q=1}\bigr)
                              &&(q\ne p),\\
 \mathfrak c_p(T^\dagger,\alpha)&=
   d_\alpha^{-1}\mathfrak f\bigl(H^0(\Qp,A^\dagger)\bigr),\\
 \mathfrak A_\alpha(T)&=
 \frac{\mathfrak f(\mathcal X^\dagger)\,
       \mathfrak c_p(T^\dagger,\alpha)\prod_{q\ne p}\mathfrak c_q(T^\dagger)}
      {\mathfrak f(H^0(\Q,A))\,\mathfrak f(H^0(\Q,A^\dagger))}.
 \end{aligned}
\]
Here $F_q$ is arithmetic Frobenius on inertia cohomology and
$q$ runs over finite primes; the product is finite. The occurrence
of both global invariant factors is essential when the residual
representation is reducible.

We use the minimal interpolation of \cite{Hex}, extended here to
arbitrary reduction. Change the generator of $\Gamma$ to
$\gamma=\exp(p)$, so that $X=[\gamma]-1$.
With $\sigma=(-1)^{c-1}$, choose a primitive Betti vector $e^\sigma$
for $f^*$ and normalize $\Omega^\sigma$ by
\[
 \operatorname{per}_{f^*}(\alpha)^\sigma
     =(2\pi i)^{\kappa-1}\Omega^\sigma e^\sigma.
\]
The interpolation nodes and values, for $1\le j<\kappa$ and
characters $\chi$ of conductor $p^n$ with
$\chi|_{\mu_{p-1}}=\omega^{j-c}$, are
\[
 \begin{aligned}
 X_{j,\chi}&=\gamma^{j-c}\chi^{-1}(\gamma)-1,\\
 A_{j,\chi}&=\frac{p^{nj}}{\tau(\chi)}
    \left[\frac{(j-1)!L^{(p)}(f,\chi,j)}
                {(2\pi i)^j\Omega^\sigma}\right]_p.
 \end{aligned}
\]
The brackets denote the chosen $p$-adic embedding of an algebraic
number, $\tau(\chi)$ is the Gauss sum, and $L^{(p)}$ omits the
factor at $p$. Use the actual conductor and $\tau(1)=1$.
Let $F(X)$ be the critical interpolation of \cite{Fan}, with
these values and growth $O((1-\rho)^{1-\kappa})$ in the Gauss
norm of radius $\rho<1$. Put
\[
 D_c(X)=\log_p(1+X)
 \prod_{\substack{1\le j<\kappa\\j\ne c}}
   \frac{\log_p(1+X)-(j-c)p}{(c-j)p}.
\]
The local Kato class $z_p$ (with only the $p$-factor omitted)
and $\mathfrak s$ determine a Taylor polynomial $C_{\mathfrak s}$
and an integer $h$ by \eqref{bsd:eq:C}. Explicitly, if
$m=\ord_X z_p$, $\widetilde z=X^{-m}z_p$ and
$\ell_\alpha=\exp^*/\alpha$, put
\[
 (h,C_{\mathfrak s})=\begin{cases}
 (m,(c-1)!X^m\ell_\alpha(\widetilde z\bmod X)),
      &\ell_\alpha(\widetilde z\bmod X)\ne0,\\
 (m+1,(c-1)!X^{m+1}[X]J(\widetilde z)),&\text{otherwise}.
 \end{cases}
\]
Here $J$ is a lift of $\ell_\alpha$ with first variation
prescribed by $\mathfrak s$ in \eqref{bsd:eq:jet}; the displayed
coefficient is independent of the remaining choices of $J$.
The minimal correction and the resulting function are
\[
 \begin{aligned}
 Q_{\min}&=[(C_{\mathfrak s}-F)/D_c]_{<h},\
 L^{\min}_{p,\mathfrak s}(f,s)&=
        (F+D_cQ_{\min})(\exp(p(s-c))-1).
 \end{aligned}
\]
The truncation at degrees strictly less than $h$ is zero for
$h=0$. Neither the Selmer rank nor the regulator enters this
definition. The function is not defined using a crystalline
refinement; in particular it should not be identified with a
refined classical interpolation at primes of good reduction.

Use Nekov\'a\v{r}'s height $h_{\mathfrak s}$ for the logarithm of
the cyclotomic character and the chosen Hodge section
\cite{Nek,PT}. Let $R_{\mathfrak s,\log}(T)$ be its determinant
on bases of $\mathcal S(T^\dagger)_{\rm fr}$ and
$\mathcal S(T)_{\rm fr}$, with the empty determinant equal to one.

\begin{mainB}[Selmer leading coefficient]
For every $f$ and $p$ as in Theorem A, with $\kappa=2c$, every
stable lattice and every Hodge section $\mathfrak s$, the two
rational Selmer groups have the same dimension
\[
 r=\dim_E H^1_f(\Q,V)=\dim_E H^1_f(\Q,V^\dagger).
\]
If $\rho$ denotes the nullity of $h_{\mathfrak s}$, then
\[
 \begin{aligned}
 \ord_{s=c}L^{\min}_{p,\mathfrak s}(f,s)&\ge r+\rho,\\
 \left(\frac{(L^{\min}_{p,\mathfrak s})^{(r)}(f,c)}{r!}\right)\cO
   &=(c-1)!R_{\mathfrak s,\log}(T)\,\mathfrak A_\alpha(T).
 \end{aligned}
\]
The order is exactly $r$ if and only if the height is perfect.
There is no residual irreducibility or finiteness hypothesis
on a motivic Tate--Shafarevich group in this statement.
\end{mainB}

Theorem~\ref{bsd:th:coefficient} gives the coefficient in rank
degree. Theorem~\ref{bsd:th:higher} also gives the actual order
and leading ideal if the height is singular: for any admissible
row $J$ realizing the interpolation in the central completion,
\[
 \ord_{s=c}L^{\min}_{p,\mathfrak s}=\sum_{j\ge1}\dim_E U_j=n_J,
 \qquad
 [ (s-c)^{n_J}] L^{\min}_{p,\mathfrak s}\,\cO
       =(c-1)!\mathfrak R_J\mathfrak A_\alpha(T),
\]
where the decreasing filtration $U_j$ and the derived regulator
ideal $\mathfrak R_J$ are defined by the successive Bocksteins
in \eqref{bsd:eq:deriveddef}. Theorem~\ref{bsd:th:vector} gives,
in addition, an adjugate formula for the first surviving Kato
class, with a common generator of $\mathfrak A_\alpha(T)$ for
all sections.

\subsection*{3. Exact order and the Birch--Swinnerton-Dyer formula}
The inertia-polar section of \cite[Theorem 1.1(a)]{Pol} is a
canonical choice at supercuspidal primes. Theorem B separates
the determinant assertion from the nondegeneracy of the height.
The latter gives the following exact-order results.

\begin{mainC}[Even weights]
Under the hypotheses of Theorem B, take the inertia-polar
section. In weight two use the height theorem of
\cite[Theorem 1.1]{Pol}. In higher even weight use the simultaneous
realization and period results of \cite{Curve,ATC} specified in
Sections~\ref{bsd:sec:mixed} and~\ref{bsd:sec:polar}. Then the
polar height is perfect and for every stable lattice
\[
 \begin{aligned}
 \ord_{s=c} L^{\min}_{p,{\rm pol}}(f,s)&=r,\\
 \frac{(L^{\min}_{p,{\rm pol}})^{(r)}(f,c)}{r!}\cO
     &=(c-1)!R_{\rm pol,\log}(T)\,\mathfrak A_\alpha(T).
 \end{aligned}
\]
For $r>0$, under the realization and period hypotheses,
$\ord_X z^{(p)}=\ord_X z_p=r-1$, and the first nonzero localized
coefficient belongs to $H^1_f(\Qp,V)$. Both orders are zero
if $r=0$. With the central-order theorem of
\cite[Theorem 1.1]{Order}, one has $r=\ord_{s=c}L(f,s)$.
\end{mainC}

The higher-weight statement is Theorem~\ref{bsd:th:even}.
The realization and period theorems are additional inputs to
this statement, not hypotheses required by Theorem A or B.
For abelian varieties we use the finiteness theorem for
Tate--Shafarevich groups \cite[Theorem 1.1]{Fin}. We obtain
the analogue of the formulas of Mazur--Tate--Teitelbaum
\cite{MTT} and Perrin-Riou \cite{PR}, in the supercuspidal
setting and without a residual hypothesis.

\begin{mainD}[Elliptic curves and modular abelian varieties]
Let $A/\Q$ be an abelian variety in the $\Q$-isogeny class of
a product of modular abelian varieties attached to weight-two
newforms, all supercuspidal at an odd prime $p$. Let
$\mathcal L_p(A,s)$ denote the product of the minimal polar
interpolations, normalized by integral Betti and N\'eron bases
as in \eqref{bsd:eq:product}. Let $R_{\rm pol,\log}(A)$ be the
regulator of the induced polar height on integral bases of
$A(\Q)$ and $A^\vee(\Q)$ modulo torsion. Put
$r_A=\operatorname{rank}A(\Q)$. Then
\[
 \begin{aligned}
 \ord_{s=1}\mathcal L_p(A,s)&=r_A,\\
 \frac{\mathcal L_p^{(r_A)}(A,1)}{r_A!}
  &\sim_p R_{\rm pol,\log}(A)
       \frac{\#\Sha(A/\Q)[p^\infty]\prod_{q<\infty}c_q(A)}
       {\#A(\Q)_{\rm tors}\,\#A^\vee(\Q)_{\rm tors}}.
 \end{aligned}
\]
Here $c_q(A)$ is the Tamagawa number and $\sim_p$ denotes
equality up to a $p$-adic unit. The product includes $q=p$.
Neither an integral newform decomposition nor a restriction
on the degree of a polarization is required. In particular,
for an elliptic curve $E/\Q$ of supercuspidal type at $p$ and
rank $r$, in the N\'eron normalization one has
\[
 \begin{aligned}
 \ord_{s=1}L^{\min}_{p,{\rm pol}}(E,s)&=r,\\
 \frac{(L^{\min}_{p,{\rm pol}})^{(r)}(E,1)}{r!}
 &\sim_p R_{\rm pol,\log}(E)
      \frac{\#\Sha(E/\Q)[p^\infty]\prod_{q<\infty}c_q(E)}
           {\bigl(\#E(\Q)_{\rm tors}\bigr)^2}.
 \end{aligned}
\]
The elliptic regulator is taken on a basis of $E(\Q)$ modulo
torsion. For $r=0$ it equals one, and the left coefficient is
the $p$-adic image of $L(E,1)/\Omega_0$, where $\Omega_0$ is the
period of a primitive real cycle.
\end{mainD}

The precise normalizations are in Corollary~\ref{bsd:cor:ell}
and Theorem~\ref{bsd:th:product}. Compare the good ordinary
modular abelian variety formula in \cite{BMS}. The argument
uses the actual Tate lattice of $A$, not the direct sum lattice
obtained after decomposing over a coefficient field.

\subsection*{4. Cyclotomic extension and converse statements}
Let $E/\Q$ be as in Theorem D and $F\subset\Q(\mu_{p^\infty})$
a finite extension of $\Q$. Define $L_F(s)$ as $\mathcal L_p$
of $\operatorname{Res}_{F/\Q}E_F$, using the same cyclotomic
variable and the normalized product over twists by the
characters of $\operatorname{Gal}(F/\Q)$. Let
$\operatorname{Reg}^{\rm MW}_F$ be the regulator on $E(F)$
for the polar height induced by this restriction of scalars.

\begin{mainE}[Cyclotomic fields]
Writing $r_F=\operatorname{rank}E(F)$, one has
\[
 \begin{aligned}
 \ord_{s=1}L_F(s)&=r_F,\\
 \frac{L_F^{(r_F)}(1)}{r_F!}
  &\sim_p \operatorname{Reg}^{\rm MW}_F\,
       \frac{\#\Sha(E/F)[p^\infty]\prod_{w\nmid\infty}c_w(E_F)}
            {\bigl(\#E(F)_{\rm tors}\bigr)^2}.
 \end{aligned}
\]
There is no residual hypothesis or restriction on $[F:\Q]$.
For globally reducible $E[p]$, before using the determinant,
finiteness and height theorems, replace $\Sha(E/F)[p^\infty]$
in the right side by its quotient by the maximal divisible
subgroup. Then the asserted order and ideal together are
equivalent to finiteness of $\Sha(E/F)[p^\infty]$, nondegeneracy
of the induced height on $E(F)\otimes\Qp$, and the supported
main conjecture on every branch $b$ for which a character
$\theta$ of $\operatorname{Gal}(F/\Q)$ satisfies
$\theta|_{\mu_{p-1}}=\omega^{-b}$. In particular the formula
for $F=\Q(\mu_p)$ detects the main conjecture on all branches
once the finiteness and height inputs are used.
\end{mainE}

This is Theorem~\ref{bsd:th:field}. The argument also gives a
converse for Theorem B on a single branch. Before using the
reverse divisibility in the residually reducible case, write
$U(X)=X^\nu(u_\nu+O(X))$ for the supported determinant coordinate
transported to the central twist, with $u_\nu\ne0$ integral.
Then Theorem~\ref{bsd:th:converse} gives
\[
 \begin{aligned}
 \ord_{s=c}L^{\min}_{p,\mathfrak s}(f,s)&\ge r+\rho+\nu,\\
 [ (s-c)^{r+\nu}]L^{\min}_{p,\mathfrak s}(f,s)\,\cO
  &=p^\nu u_\nu(c-1)!R_{\mathfrak s,\log}(T)\,\mathfrak A_\alpha(T).
 \end{aligned}
\]
Consequently the equality of the order with $r$ and the ideal
of Theorem B together characterize the integral determinant
unit and perfection of the height. The integral twist formula
(Theorem~\ref{bsd:th:twist}) takes this criterion to all tame
branches for finite-order twists. Theorem~\ref{bsd:th:growth}
gives a quantitative form: for $F_m=\Q(\mu_{p^{m+1}})$, let
$D_m$ be the $p$-adic valuation of the quotient of the actual
leading coefficient by the Selmer regulator and the arithmetic
fraction with the reduced Tate--Shafarevich group
(as defined in \eqref{bsd:eq:dm}). Assuming perfection of the
induced rational Selmer height, the $D_m$ are nonnegative and
nondecreasing, and for sufficiently large $m$,
\[
 D_m-D_{m-1}=\varphi(p^m)\sum_{b\bmod p-1}\mu_b
                         +\sum_{b\bmod p-1}\lambda_b,
\]
where $\mu_b,\lambda_b$ are the Weierstrass invariants of $U_b$.
Boundedness even on an infinite subsequence, or equivalently
$D_0=0$, characterizes the supported main conjecture on all
branches. These are converse criteria before the corresponding
unit assertion is used, not proofs of that assertion.

\subsection*{5. Noncentral critical values}
There is also a formula at critical integers away from the
centre, including every critical integer in odd weight. It
uses neither polar height nondegeneracy nor the realization,
period or finiteness theorems needed above. Use the same
notation for the arithmetic ideal, now formed with the
following Tate twists.

\begin{mainF}[Noncentral critical integers]
Let $f$ satisfy Theorem A and let $1\le j\le\kappa-1$ with
$2j\ne\kappa$. Set
\[
 V_j=V_1(f^*)(\kappa-j),\qquad W_j=V_1(f)(j)=V_j^\vee(1),
\]
choose any stable lattice $T_j\subset V_j$, and put
$A'_j=W_j/T_j^\dagger$. Take the primitive Betti input of sign
$\sigma_j=(-1)^{\kappa-j-1}$ on $T_j(j-\kappa)$ and normalize
$\Omega_f^{\sigma_j}$ with the de Rham vector $\alpha$ as above.
Then
\[
 \begin{gathered}
 H^1_f(\Q,V_j)=H^1_f(\Q,W_j)=0,\qquad
                      \#\mathcal S(A'_j)<\infty,\\
 \left((j-1)!\left[\frac{L(f,j)}
                    {(2\pi i)^j\Omega_f^{\sigma_j}}\right]_p\right)\cO
     =(j-1)!\mathfrak A_\alpha(T_j).
 \end{gathered}
\]
In $\mathfrak A_\alpha(T_j)$ the finite Selmer factor is now
$\mathfrak f(\mathcal S(A'_j))$, and the local logarithm in
$d_\alpha$ is that of $W_j$. For globally reducible residual
semisimplification, the two vanishing statements and finiteness
hold without the reverse divisibility; the value ideal then
has the additional factor $U_{f,j}(0)$. Thus equality of the
stated ideals tests the entire branch $j-1\bmod(p-1)$.
\end{mainF}

This is Theorem~\ref{bsd:th:critical}. In even weight the central
formula and this formula together cover all critical integers,
with the period inputs in Theorem C required only at the centre.

\subsection*{6. Relation to earlier work and organization}
Congruences at reducible primes have played an important role
in Iwasawa theory since Greenberg--Vatsal \cite{GV}; Hirano
\cite{Hirano} treats higher weights up to $p$-power.
Castella--Grossi--Skinner \cite[Theorem A]{CGS} prove Mazur's
main conjecture for elliptic curves of good reduction at
Eisenstein primes under a local restriction on the isogeny
character. Fouquet--Wan \cite[Theorems 1.7--1.8]{FoW} allow
arbitrary local types at $p$ for trivial nebentype and the
specified residual hypotheses. Castella--Liu--Wan
\cite[Theorem A]{CLW26} treat good nonordinary $p$-regular forms
in the Fontaine--Laffaille range under their level and branch
conditions. The difference in Theorem A is the integral
determinant assertion for supercuspidal primes with no residual
restriction, including the case of a trivial even residual
character.

Sections~\ref{sec:lattice}--\ref{sec:test} establish forward
integrality, independence of the lattice and a finite residual
criterion. The trace and moment comparison in
Sections~\ref{sec:trace}--\ref{sec:finite} reduces the problem
to fixed level; Theorem~\ref{th:openred} reduces it further to
good ordinary forms. The ordinary calculation compares the
localization determinant with four Dirichlet factors and the
two orders of the Rankin projection
(Theorems~\ref{th:charfibre}, \ref{th:fixedmixed} and
\ref{th:fixedarc}). For the common CM, tame trace, period and
regulator calculations we use \cite[\S\S53--56, 63--74,
79--80]{Comp}; those calculations use local and classical
hypotheses, not the main theorem of Part I. Part I, Theorem A,
enters only in combining the two residual cases.

Sections~\ref{bsd:sec:integral}--\ref{bsd:sec:coefficient} extend
the integral specialization of \cite[\S\S96--98]{Comp}.
The compact support sequence and the degree-zero Smith block
account for the two global invariant factors; duality identifies
the first connecting map with the local height prescription.
Sections~\ref{bsd:sec:curves}--\ref{bsd:sec:growth} treat the
N\'eron normalization, products, twists and converse criteria.
Sections~\ref{bsd:sec:mixed}--\ref{bsd:sec:polar} use the stated
period results to establish higher-weight polar nondegeneracy.
The remaining sections establish the formula away from the
centre and describe the interpolations having the predicted
leading ideal.

\tableofcontents

\part{Integral determinants and residual criteria}
\section{The determinant and the choice of lattice}\label{sec:lattice}

Retain the conventions of the introduction and Part I. Fix the
coefficient integers $\mathcal O$, uniformizer $\varpi$, residue
field $\mathbf k$ and a branch $b$. Enlarge the coefficients to split
the residual characters if necessary. As in Part I, put
$R={\mathbf k}[[X]]$, $Q(R)={\mathbf k}((X))$.
Write $C(M)$ for the same complex over $R$ for a module $M$
killed by $\varpi$, and $C_\xi=C(\mathbf k(\xi))$ for a character $\xi$.
For the branch-twisted arithmetic representation write
$V=V_{f,\mathrm{ar}}\omega^{-b}$ and let $T$ be a stable lattice.
The residual assumption in this section and the next is
\[
 (T/\varpi T)^{\rm ss}={\mathbf k}(\phi)\oplus {\mathbf k}(\psi),\qquad
             \phi(c)=-1,\quad \psi(c)=1,
\]
where $c$ is complex conjugation. The characters include the branch.
Their distinct signs follow from oddness. Define
\[
 \lambda_\xi=\operatorname{length}_{R}H^2(C_\xi),\quad
 L=\lambda_\phi+\lambda_\psi,\quad
 \delta={\bf1}_{\psi=1}.
\]

When varying the lattice on the fixed branch, abbreviate
$z_{S,b},U_{f,b}$ to $z_T,U_T$. Thus $z_T=U_Tw_T$ with the
same primitive input and Euler factors as in Part I.
 
\begin{theorem}\label{th:forward}
The two lengths above are finite. For every stable lattice
$0\ne U_T\in\Lambda$, and its principal ideal is independent of $T$
and of additional common Euler deletions. Moreover
$H^2(C(T))_{(\varpi)}=0$.
There is a stable lattice $T$ with nonsplit reduction
\begin{equation}\label{eq:orient}
       0\longrightarrow {\mathbf k}(\phi)\longrightarrow M=T/\varpi T
        \longrightarrow {\mathbf k}(\psi)\longrightarrow0 .
\end{equation}
For this $T$, or any $T$ with $H^0(\mathbf Q,M)=0$, $H^1(C(T))$
is free of rank one, $z_T$ is integral and
\[
 \operatorname{char}_\Lambda H^2(C(T))
    \ \mid\ \operatorname{char}_\Lambda(H^1(C(T))/\Lambda z_T).
\]
Equality is equivalent to the determinant conjecture.
\end{theorem}

\begin{proof}
We use the perfect complexes of continuous cochains. Reduction
of coefficients and specialization of the variable commute:
\[
\begin{tikzcd}[column sep=large]
 C(T) \arrow[r,"\otimes^{\mathbf L}_\Lambda R"] \arrow[d,"\otimes^{\mathbf L}_\Lambda\mathcal O"'] &
 C(T/\varpi T) \arrow[d,"\otimes^{\mathbf L}_R {\mathbf k}"]\\
 R\Gamma(G_{\mathbf Q,S},T) \arrow[r,"\otimes^{\mathbf L}_{\mathcal O} {\mathbf k}"'] &
 R\Gamma(G_{\mathbf Q,S},T/\varpi T).
\end{tikzcd}
\]
Here $\Lambda\to\mathcal O$ and $R\to {\mathbf k}$ send $X$ to zero.
The complexes admit finite free models in degrees zero through two. Modulo the maximal ideal the cohomology is finite, vanishes
above degree two by odd $p$ and global cohomological dimension, and
commutes with derived specialization. The latter can be seen by
successive multiplication by $\varpi$ and $X$ on the coefficients,
using continuous lifts of cochains by coefficient sections. The
compact complexes are derived complete by passage through the finite
quotients. The complete local perfectness criterion, or successive
lifting of a minimal free model, gives free terms in degrees $0,1,2$
with ranks the residual dimensions. The same reasoning works over $R$.

\emph{The vertical prime.}
Lift either $\xi$ to its Teichm\"uller character. Apply
\cite[Definition 7.1 and Theorem 7.4(i)]{Wi} to that lift, the
cyclotomic $\mathbf Z_p$-extension of $\mathbf Q$ and
$\operatorname{Spec}\mathbf Z[1/\prod_{q\in S_f}q]$.
Both the extension and the character are unramified on this open.
Witte's induced module uses the inverse action, and the continuous
cochains compute the open complex by \cite[pp.~7--9]{Wi}.
The cone of the cyclotomic submodule placed in degree one is acyclic
at $(\varpi)$. Hence degree two vanishes there, regardless of the
parity or vanishing of the cyclotomic element. Derived reduction
gives $H^2(C_\xi)\otimes_R {Q(R)}=0$ since there is no degree three.
This proves finiteness. A filtration by the characters, followed by
Nakayama over $\Lambda_{(\varpi)}$, gives the claimed vanishing for $T$.

\emph{The zeta line.}
First work in the primitive convention of
\cite[\S\S8.2--8.3, 12.2 and Theorems 12.4--12.6]{Ka}.
Use the modular lattice there for $f^*$.
The full cyclotomic algebra is the product of its tame branches
because $p$ is odd. Simultaneous Tate transport permutes these and
changes the principal variable by an automorphism preserving
$(\varpi)$. The input on each branch spans the relevant sign line.
Kato's Theorems 12.4 and 12.5(1)--(2) give the generic ranks and
nonvanishing. By the definition at the start of Theorem 12.5(4), before
the image hypothesis (12.5.2), $Z(f^*,T_0)$ is generated by
$\mathbf z_\gamma^{(p)}$ for \emph{all} $\gamma$ in the stable
lattice $T_0$. In particular it contains the class of a primitive
sign vector of the modular lattice in Theorem 12.6. Only the
definition from (4) is used. The separate Theorem 12.6 has no
condition (12.5.2). At $(\varpi)$ the finite quotient in Theorem 12.6
vanishes, so the primitive zeta class belongs to localized integral
degree one. A finite module here has support only at the closed
point of the branch. At height one away from $p$ use Theorem 12.5(3).
Its local correction vanishes. Indeed \cite[Theorems 0 and 1]{Sa}
applies over $\mathbf Q$, of odd degree, also to $f^*$. At a
coefficient place away from $p$ the supercuspidal parameter has
zero monodromy and finite inertial action, giving potential good
reduction in \cite[Remark 12.7(2)]{Ka}. At the chosen place above
$p$ the potentially semistable representation has irreducible
Frobenius-semisimplified Weil parameter. It is absolutely irreducible,
since a stable line after any scalar extension would give a line
in the parameter by exactness on potentially semistable representations.
Dualizing and twisting preserve this conclusion.

For the support comparison, the local calculation of
Part I, \cite[\S5, Changing support]{Comp}, uses the singular
quotient $R\Gamma(\mathbf F_q,H^1(I_q,T)\otimes\Lambda(\Psi^{-1}))[-1]$.
It identifies its rational determinant with the Euler
multiplier in Part I; inertia torsion contributes no divisor because
Frobenius minus one is injective with finite cokernel on its
residual layers. These local assertions do not require residual
irreducibility. Here degree one is unchanged and the local degree
two contributes the full Euler factor by the vanishing of primitive
degree three in \cite[(12.2.1)]{Ka}. Thus the support comparison
holds also in the reducible case.

Over any height-one DVR the image of the inverse determinant is
the degree-one lattice multiplied by a uniformizer to the length
of degree two. This follows by Smith form, using torsion freeness
of degree one from Theorem 12.4. The vertical vanishing and the
horizontal inequality therefore give $U_T\in\Lambda$ by normality.

\emph{Changing the lattice.}
For $T\subset T'$ put $B=T'/T$. The exponent of the determinant
lattice for $T$ relative to that for $T'$ is zero away from
$(\varpi)$. There it is
\[
 \sum_i(-1)^{i+1}
 \operatorname{length}_{\Lambda_{(\varpi)}} H^i(C(B))_{(\varpi)}
       =\operatorname{length}_{\mathcal O} B^- ,
\]
where for finite $B$ we use the same Iwasawa coefficients.
Indeed the triangle gives the alternating lengths, with positive
sign for a quotient in degree one. Filter $B$ by powers of $\varpi$.
For each graded piece the alternating generic dimension over $Q(R)$
is the alternating dimension at $X=0$ by derived specialization.
The global Euler characteristic formula gives the minus dimension
with this sign. Taking minus parts is exact. The input changes by
precisely this index, and the rational zeta morphism is linear.
This proves the statement by a common sublattice. Finite extension
of coefficients preserves the comparisons and reflects integrality
and units by faithful flatness.

\emph{An oriented lattice.}
Diagonalize $c$ in a stable basis, odd vector first. Write $b_g$
and $d_g$ for the upper and lower off-diagonal entries of $g$.
Both sets have a nonzero member by absolute irreducibility in
characteristic zero. Put $a=\min_g v_\varpi(b_g)$ and
$a'=\min_g v_\varpi(d_g)$, where $v_\varpi(\varpi)=1$.
Then $a+a'\ge1$, since a residual stable line must be one of
the two $c$-lines. Multiply the first basis vector by $\varpi^a$.
The upper entries now generate the unit ideal and the lower entries
vanish modulo $\varpi$. The even line cannot be a stable complement.
This proves \eqref{eq:orient} and excludes global fixed vectors,
including when $\psi=1$.

If there are no residual fixed vectors the minimal model has terms
only in degrees one and two. Its shape is
$\Lambda^{h+1}\xrightarrow{A}\Lambda^h$. The kernel is a second
syzygy over a regular local ring of dimension two, hence is free,
of rank one by the generic calculation. The signed maximal minors
represent $w_T$ up to a unit. Thus $z_T=U_Tw_T$ is integral.
The two characteristic ideals differ by precisely $(U_T)$ by the
height-one calculation.

The proof also applies when the form has level prime to $p$:
good reduction gives the horizontal inequality in
\cite[Remark 12.7(2)]{Ka}, and all vertical, lattice and support
arguments are unchanged. In the lattice argument use the ordinary
characteristic-zero irreducibility of a cuspidal newform, rather
than the local supercuspidality.
\end{proof}

\section{A finite criterion independent of the denominator}\label{sec:test}

Choose \eqref{eq:orient} and let $T'$ be the inverse image of
${\mathbf k}(\phi)$ in $T$. Then $T/T'={\mathbf k}(\psi)$ and reduction of the inclusion
induces $T'\twoheadrightarrow {\mathbf k}(\phi)$. For $n\ge1$ put
\[
 H^i_n(B)=H^i(G_{\mathbf Q,S},B\otimes_{\mathbf k}
                        (R/X^n)(\Psi^{-1}))
\]
for a residual representation $B$. Write $H^i_n(\xi)$ for a
character. Let $z_n$ be the reduction of $z_T$ in $H^1_n(M)$.

\begin{theorem}\label{th:test}
Put $n=L+1$ and $m=n+\delta$.
Lift $X^\delta z_m$ through
$H^1_m(\phi)\longrightarrow H^1_m(M)$ and reduce any such
lift to $H^1_n(\phi)$. This is possible and the answer $q_n$
is independent of the lift. It vanishes at depth $L$ and
\[
              U_T\in\Lambda^\times\quad\Longleftrightarrow\quad
                             q_n\ne0 .
\]
Depth zero means the zero module. Equivalently, with
$d=\operatorname{length}_R H^2(C(M))$ one has the shorter test
\[
         U_T\in\Lambda^\times
                 \quad\Longleftrightarrow\quad z_{d+1}\ne0,
         \qquad L-\delta\le d\le L .
\]
All three lengths can be determined from finite groups by stopping
at the first equality of two successive dimensions in degree two.
\end{theorem}

\begin{proof}
For a residual character $\xi$, $H^0(C_\xi)=0$ by the infinite
tautological action. The torsion of $H^1(C_\xi)$ is the invariant
part of $({Q(R)}/R)(\xi\Psi^{-1})$, by the localization sequence.
It is zero for $\xi\ne1$ and $X^{-1}R/R$ for $\xi=1$. Indeed in
the first case some action minus one is a unit, and in the second
these differences generate $(X)$. By the global Euler characteristic
and Theorem~\ref{th:forward}, $H^1(C_\phi)$ is free of rank one,
whereas $H^1(C_\psi)$ has length $\delta$ and is killed by $X^\delta$.
The long exact sequence of \eqref{eq:orient} gives
\[
 d=L-\delta+
 \operatorname{length}_R\operatorname{im}
       (H^1(C(M))\longrightarrow H^1(C_\psi)).
\]
In particular $H^1(C_\phi)\to H^1(C(M))$ is injective with cokernel
of length $e=d-L+\delta$. Both are free lines, the second by reducing
the two-term model and taking the kernel over $R$.

Write $z_R$ for the reduction in $H^1(C(M))$.
The maximal minors reduce to the maximal minors of $\bar A$.
Smith form over $R$ gives their column as $X^d$ times a generator of
$\ker\bar A$, up to a unit. Thus $z_R$ is $X^d\bar U_T$ times a
generator. For every $s\ge1$ the natural map
$H^1(C(M))/X^s\to H^1_s(M)$ is injective by the coefficient sequence.
This proves the shorter test.

The element $X^\delta z_R$ has a unique lift to $H^1(C_\phi)$.
Since the inclusion of lines has index $X^e$, this lift is
\[
                  u X^{d+\delta-e}\bar U_T c_\phi
                 =u X^L\bar U_T c_\phi
\]
for a basis $c_\phi$ and some $u\in R^\times$. At finite depth $m$
this supplies a lift. Two lifts differ by the image of
$H^0_m(\psi)$ under the connecting homomorphism. This group is zero
for $\psi\ne1$. For $\psi=1$ it is $X^{m-1}R/X^m$, which maps to
zero at depth $n=m-1$. Naturality kills the ambiguity. The same
degree-one injection for $\phi$ gives the first test.
Equivalently one can first lift $X^\delta z_T$ to $H^1(C(T'))$
using $T/T'={\mathbf k}(\psi)$, then project to $\phi$. The lift is unique
since $H^0(C_\psi)=0$.

Finally for $B=M,{\mathbf k}(\phi),{\mathbf k}(\psi)$ one has
$H^2_s(B)=H^2(C(B))/X^s$ by vanishing in degree three.
Equality of the dimensions at $s$ and $s+1$ kills
$X^sH^2(C(B))$ by Nakayama, and finiteness ensures termination.
In particular one can replace a required depth by a larger depth
$p^r$ and then project. At depth $p^r$ the coefficients use the
actual group algebra of $\Gamma/\Gamma^{p^r}$, by the binomial
identity in characteristic $p$.
\end{proof}

\part{Reduction to good ordinary forms}
\section{Trace through supercuspidal cohomology}\label{sec:trace}

Fix an odd prime $p$. Let $\mathcal O$ be the integers of a
finite extension of $\mathbf Q_p$ containing $\zeta_p$, a primitive
$p$th root of unity. Write $\mathbf k$ for the residue field, $\varpi$
for a uniformizer and $F$ for the fraction field. Let $D\ge 3$
be prime to $p$ and let $Y_i=Y(Dp^i)$ be the open full-level
modular curve, with \emph{all} determinant components. Work over
$\overline{\mathbf Q}$, with the natural Galois action. Use frames
of points and put
\[
 K_i=1+p^iM_2(\mathbf Z_p),\qquad
 M_i=H^1(Y_i,\mathcal O)(1)\otimes\omega^{-b},\quad i\ge1,
\]
where $\omega$ is the Teichm\"uller character and $b$ is any
integer. The last two factors are common external twists. We use
ordinary cohomology of the open curve, with no slope projector.
The full-level maps below forget part of the frame.

Let $n\ge2$. On the deck group $H=K_n/K_{n+1}$ take
\[
 \theta(1+p^nA)=\zeta_p^{\,{\rm tr}(BA)},\qquad
 B\in M_2(\mathbf F_p)
 \quad\text{with irreducible characteristic polynomial}.
\]
Such a matrix exists by taking $B=\bigl(\begin{smallmatrix}0&u\\1&0\end{smallmatrix}\bigr)$
with $u$ a nonsquare. Use the right frame convention and its
pullback action, or replace $\theta$ throughout by its inverse.
Let $L$ be the \emph{image} of $M_{n+1}$ in its rational
$\theta$-space under the characteristic-zero averaging projector.
We do not regard that projector as integral.

\begin{theorem}\label{th:trace}
The trace from level $n+1$ to $n-1$ modulo $\varpi$ factors as
surjections
\[
 M_{n+1}/\varpi\ \longrightarrow\ L/\varpi\
                 \longrightarrow\ M_{n-1}/\varpi .
\]
Both maps commute with Galois and the prime-to-$Dp$ isogeny
correspondences carrying the frame forward. The rational space of
$L$ is entirely cuspidal, with every local representation at $p$
supercuspidal.
\end{theorem}

\begin{proof}
After removing the two common external twists, the $\theta$-coinvariants
of $M_{n+1}$ identify with $H^1(Y_n,\mathscr L_\theta)$ for
the rank-one quotient $\mathscr L_\theta$ of the pushforward of the
constant sheaf, obtained by imposing $h=\theta(h)$ on the regular
fibre. Indeed, present this quotient by the sum of $h-\theta(h)$
from copies of the pushforward. Taking $H^1$ is right exact on
these sheaves. This follows by comparison with the noncompact
complex curves, each homotopy equivalent to a finite graph.
The assertion also follows by taking finite coefficients first.
The kernel of the map from these coinvariants to $L$ is exactly
their $\mathcal O$-torsion, by semisimplicity after inverting $p$.
Reduction of the coefficient quotient gives the usual trace to
$Y_n$ since every deck character here reduces to one. In particular
we must still account for this torsion after reduction.

On a component of $Y_n$, geometric monodromy in $H$ is the
trace-zero subspace. In fact the determinant is fixed and
$\mathrm{SL}_2(\mathbf Z)$ surjects onto
$\mathrm{SL}_2(\mathbf Z/Dp^{n+1})$ by elementary matrices.
The restriction of the trace pairing with $B$ is nonzero on
$\mathfrak{sl}_2(\mathbf F_p)$, since its annihilator consists
of the scalar matrices. Thus the monodromy character $\chi$ of
$\mathscr L_\theta$ has order $p$. The torsion group is the image
of $H^0(Y_n,\mathscr L_\theta\otimes F/\mathcal O)$ by the
connecting map on this component. In a trivialization its source
is $(\zeta_p-1)^{-1}\mathcal O/\mathcal O$. Reducing the boundary
cocycle for a generator gives
\[
   g\longmapsto\frac{\chi(g)-1}{\zeta_p-1}\pmod{\varpi}.
\]
In particular this is a homomorphism factoring through the
congruence quotient at $n,n+1$.

Fix a component below and a component above it. In compatible
coordinates for these two components the lower and upper
fundamental groups are $\Gamma_{n-1}$ and $\Gamma_n$, the
principal congruence subgroups of levels $Dp^{n-1}$ and $Dp^n$.
One may conjugate the frame, changing the linear form on the
congruence quotient. The quotient $\Gamma_{n-1}/\Gamma_n$ is
elementary abelian of order $p^3$ by the same surjectivity.
Each of the displayed homomorphisms on $\Gamma_n$ is invariant
under conjugation by $\Gamma_{n-1}$, because this group is the
identity modulo $p$ and $n\ge2$. For $g\in\Gamma_{n-1}$ let
$e=1$ or $p$ be its order modulo $\Gamma_n$. In the transfer
formula the cosets form $p^3/e$ cycles, each contributing the
value of the homomorphism at a conjugate of $g^e$. These
contributions are identical and their number is divisible by
$p$. Thus the trace to $Y_{n-1}$ kills the reduction of all the
torsion, component by component. This proves the factorization.
Trace is surjective on open $H^1$, also over $\mathbf k$, by the same
right exactness applied to the surjection of sheaves given by
trace. The original maps are equivariant, since deck operations
are defined over $\mathbf Q$, commute with changes of prime-to-level
isogeny, and the external twists are common. Surjectivity of the
first map gives equivariance on the quotient.

It remains to identify the characteristic-zero spectrum. For
any conjugate by $\mathrm{GL}_2(\mathbf Z_p)$ of the subgroup
$1+p^n\mathbf Z_p E_{12}$ the restriction of $\theta$ is
nontrivial. Indeed vanishing would make the lower left entry
of a conjugate of $B$ zero and give a rational eigenline.
The stabilizer of each cusp contains such a subgroup modulo
$K_{n+1}$, with the identity at $D$. For the standard cusp this
follows from translations by multiples of $Dp^n$ and for the
others by changing the frame. Hence the residue permutation
representation has no $\theta$-space. The open curve therefore
contributes only interior cohomology to $L$.

By the classical cuspidal decomposition of cohomology of modular
curves, the local factors in the full tower are the smooth local
representations, up to duality and determinant conventions. Any
nonsupercuspidal factor is a subquotient of a principal series.
In its induced model a $\theta$-vector must vanish at every
$k_0\in\mathrm{GL}_2(\mathbf Z_p)$, since
$k_0^{-1}(1+p^n\mathbf Z_p E_{12})k_0$ acts trivially on
evaluation there and nontrivially by $\theta$. Iwasawa
decomposition gives vanishing everywhere. Taking this character
space is exact in characteristic zero. Duals and determinant
twists preserve this exclusion, proving the last assertion.
\end{proof}

\begin{corollary}\label{cor:trace-moment}
Let $N\ge4$ divide $Dp^{n-1}$, and let $a\ge0$.
On $Y_1(N)$ let $\mathscr V$ be the covariant $p$-adic Tate
module of the universal elliptic curve. Let $T$ be any image
lattice of
\[
 H^1(Y_1(N),{\rm Sym}^a\mathscr V\otimes\mathcal O)(1)
                           \otimes\omega^{-b}
\]
in a rational quotient. The maps from $M_{n+1}/\varpi$ to
$T/\varpi$ given by multiplying by $P^i Q^{a-i}$, $0\le i\le a$,
tracing and projecting, all factor through $L/\varpi$. The
sum of their images equals $T/\varpi$. Here $P,Q$ are the
ordered points of the reduced $p$-frame. For a Galois and
Hecke-equivariant projection these maps are equivariant for
Galois and the matched good isogeny operators.
\end{corollary}

\begin{proof}
The monomials descend to $Y_{n-1}$, so the first assertion is
the projection formula and Theorem~\ref{th:trace}. On this lower
full curve the two markings form a basis of the pulled-back
torsion system. Their monomials form a basis in the symmetric
\emph{quotient}, even for $a\ge p$. Thus the direct sum of the
indicated maps from pushforwards of the constant sheaf onto the
reduced coefficient system downstairs is surjective on every
geometric fibre. The same holds on $H^1$ by right exactness.
This cohomology is the reduction of integral open cohomology
because there is no $H^2$. Projection to the image lattice
remains surjective after reduction. Good isogenies transport
the marked points, and trace and reduction commute with these
correspondences.
\end{proof}

\section{Reduction to weight two with the same residual characters}
\label{sec:transfer}

Retain the arithmetic, coefficient and support conventions of
Section~\ref{sec:lattice}. Put $A=\Lambda_{(\varpi)}$ and
$V_f=V_{f,\mathrm{ar}}\omega^{-b}$. Write
$Z_f:T^-\to H^1(C(T))\otimes_\Lambda Q(\Lambda)$
for the supported Kato map; on a primitive generator its value is
$U_{f,b}w_T$. The sign and Euler multipliers are those of Part I.
We use the forward divisibility theorem
in Theorem~\ref{th:forward} and the proof of Theorem~\ref{th:test}.
In particular, for globally reducible residual semisimplification,
$U_{f,b}\in\Lambda$, its ideal is independent of the lattice and
of extra common deletions, and $H^2(C(T))_A=0$. Define
\[
             \nu(f,b)=\operatorname{ord}_X(\overline U_{f,b}),
                  \qquad \operatorname{ord}_X(0)=+\infty .
\]
The conjecture is $\nu(f,b)=0$.

\begin{theorem}\label{th:transfer}
Suppose $\overline V_f^{\,\mathrm{ss}}={\mathbf k}(\phi)\oplus {\mathbf k}(\psi)$,
where $\phi$ is odd and $\psi$ is even, including the branch.
There exists a weight-two newform $g$, supercuspidal at $p$,
with the same residual semisimplification on branch $b$, such that
\[
                          \nu(f,b)=\nu(g,b).
\]
More precisely, choose $D\ge3$ prime to $p$ and $n\ge2$ with
$N\mid Dp^{n-1}$. For any regular elliptic character of the
last layer at full level $B=Dp^{n+1}$ as in
Theorem~\ref{th:trace}, one can take $g^*$ among the systems
in that character space. The comparison allows the trivial even
character, arbitrary rank and $p=3$.
\end{theorem}

\subsection{A scalar on the negative eigenspace}

Choose $s$ in $G_{\mathbf Q,S}$ with $\Psi(s)=1+p$.
For any of our finite free coefficient representations, let $s_*$
denote its action including the inverse variable. Then $s_*-1$
is invertible over $A$, since its determinant reduces to a nonzero
Laurent series. For an integral cocycle $a$ and a second element $t$
put
\[
 E(a)=e^-\big(a(t)-(t_*-1)(s_*-1)^{-1}a(s)\big),\qquad
 e^-=(1-c_\infty)/2 ,
\]
where $c_\infty$ is complex conjugation. This is evaluation on
the unique representative vanishing at $s$, followed by projection.
It kills coboundaries, is functorial and commutes with reduction
to $Q(R)$. These assertions make sense directly on cochains before
localizing, by clearing the displayed determinant. Residual
localization kills $H^0$ by the same invertibility. Hence multiplication
by $\varpi$ on integral $H^1$ is injective after localization.

For each $\xi=\phi,\psi$, write
$\lambda_\xi=\operatorname{length}_R H^2(C_\xi)$.
The forward theorem gives finite lengths,
$H^1(C_\phi)$ free of rank one and
$H^1(C_\psi)$ of length $\delta={\bf1}_{\psi=1}$.
Choose $t$ so that $E$ is nonzero on the odd line over $Q(R)$.
Indeed if every evaluation vanished then the normalized cocycle
would be zero as a function, and clearing the denominator would
annihilate its class. For a basis of the odd cohomology over $R$,
let $u$ be the order in $X$ of its evaluation relative to a
$\mathbf k$-basis of ${\mathbf k}(\phi)$.

For any newform $h$ in the same residual pair, write $d_h$ for
the scalar of $E Z_h$ on its negative line. Then
\begin{equation}\label{eq:shift}
 d_h\in A,\qquad
 \operatorname{ord}_X\overline d_h
   =\nu(h,b)+u+\lambda_\phi+\lambda_\psi-\delta .
\end{equation}
To see this, over $A$ the determinant identifies with $H^1$,
since degrees zero and two vanish there and degree one is free.
Reduce its basis to $Q(R)$ by derived base change. The determinant
line over $R$ is the tensor product for the two characters,
regardless of the extension direction. The same holds for the
negative input by exactness of $e^-$. Over $Q(R)$ only the odd
character contributes, and functoriality identifies its evaluation
with the evaluation on the extension, by injection or projection
as applicable. Smith form on a perfect complex over $R$ gives
a factor $X^l$ for torsion of length $l$ in degree two and
$X^{-l}$ in degree one in the image of the inverse determinant.
There is no $H^0$ over $R$. This proves \eqref{eq:shift}.
It also explains why a test using the uncorrected order of a
single cocycle can give a wrong answer.

\subsection{The weight-two class on a full curve}

Let $S$ be the primes of $B$ and infinity, with $S_f$ its finite
part. Put $M_B=H^1(Y(B),\mathcal O)(1)\omega^{-b}$, with
geometric cohomology and all components. We use Kato's left action
on a column of points. Transposing between row and column conventions
preserves the class of regular elliptic characters. Let $L$ be
the image lattice of Theorem~\ref{th:trace}. In characteristic zero
its summands are copies of $V_1(g^*)(1)\omega^{-b}$ with $g$
supercuspidal at $p$, unramified outside $S$. Use the direct sum
$Z_L$ of their supported Kato maps on $L^-$, with the identity
on multiplicity spaces, initially rationally. For this assertion
we use the classical modular-curve decomposition with comparison
in Betti, de Rham and \'etale realizations. More explicitly the
newvector copy comes by pullback from $Y_1(N_g)$ at sufficiently
high common level. Its finite adelic translates span the isotypic
space by irreducibility, and averaging down gives the full-level
invariants. These are rational isogeny correspondences over
$\mathbf Q$ on the tower with all components, compatible with
periods and comparison. Thus the same multiplicity coordinates
are used for the source and target. In particular $Z_L$ is
independent of a simultaneous change of these coordinates.

Choose positive integers $c,d>1$ prime to $6B$ and congruent to
one modulo $B$. Write $\sigma_v$ for cyclotomic action by $v$ in
the full tower, on the coefficient twist in use. Denote by $\Delta_B$
the weight-two path class $\delta_{B,B}(2,1)$ of \cite[\S4.7]{Ka}.
For $h\ge1$ take $C_h=\operatorname{lcm}(B,p^h)$ and trace
\[
             {}_{c,d}z^{(p)}_{C_h,C_h}(2,1,1)
        \quad\text{to}\quad Y(B)\times\operatorname{Spec}
                                      \mathbf Q(\zeta_{p^h}).
\]
The map uses the forgetful projection and the cyclotomic component
of the full frame. It can land in a union of components. Trace
includes extension by zero on the others. By
\cite[Proposition 8.7(1), \S8.6]{Ka} the system defines an integral
Iwasawa class $y_B$ on open support, before taking the branch.
We use the usual specialization by the fixed compatible roots
for simultaneous Tate transport. Write
\[
                 F=(c^2-c\sigma_c)(d^2-d\sigma_d).
\]
On branch $b$, for every $\alpha\in\mathrm{GL}_2(\mathbf Z/B)$,
with $q:M_B\to L$ the quotient, we claim
\begin{equation}\label{eq:full}
   q_*(\alpha^* y_B)_b
          =F Z_L\big(q e^- (\alpha^*\Delta_B)(1)\omega^{-b}\big).
\end{equation}
Twists on a vector mean tensoring with the chosen generators,
and the sign projector is applied after twisting.

Here are details of the reciprocity calculation. Apply
\cite[Theorems 9.5 and 4.6]{Ka} upstairs at $r=r'=1$.
The dual exponential is the smoothed modular form. Its positive
period is the operator series of \cite[\S4.5]{Ka} at $1$ on
the positive projection of
\[
       (c^2-c\,\mathrm{diag}(c,1)^*)
       (d^2-d\,\mathrm{diag}(1,d)^*)\Delta_{C_h}.
\]
Trace of the path lands on the standard component in the external
cyclotomic factor, with coefficient $\Delta_B$. This follows on
relative homology by pushing forward the single imaginary axis.
The two diagonal actions become $\sigma_c,\sigma_d$ on the
external factor and identity at $B$. For $m$ prime to $B$ the
operator $T'(m)\mathrm{diag}(1/m,1)^*$ descends under trace as
\[
              T'_B(m)\mathrm{diag}(1/m,1)^*
                               \otimes\sigma_m^{-1}.
\]
Indeed the $T'$ correspondence preserves the determinant
component, and the diagonal changes it by $1/m$
\cite[\S\S1.6, 4.9, 5.4, 5.7]{Ka}. For a prime $\ell$ the
corrected correspondence pulls from the quotient isogeny
$\pi:E\to E'$ with both marked points sent to
$\ell^{-1}\pi(P),\ell^{-1}\pi(Q)$, by
\cite[\S\S2.8--2.9,4.8--4.9]{Ka}. Lifts of a frame before and
after such an isogeny correspond bijectively, proving the trace
identity. For higher powers use the same Hecke recursion, whose
corrected second term acts by the scalar matrix $\ell^{-1}I$
and so by $\sigma_\ell^{-2}$ externally. The corrected operator
commutes with the whole frame action and on the $g^*$ summand
acts by $a_m(g)$ by descent to the newvector and commutation
with level translates at $S_f$. The computation with the series
first holds in absolute convergence and continues to $1$.

On the external factor use the functional summing embeddings
$\sigma$ with weights $\beta(\sigma)$ for a cyclotomic character
$\beta$ of level $p^h$. It takes action by $\sigma_v$ to
$\beta(v)^{-1}$ and the standard component to $1$. It takes the
positive projector for simultaneous conjugation to the projector
of sign $\beta(-1)$ on the internal curve. Thus on each copy the
period value after applying $\alpha^*$ and projecting is exactly
\[
 (c^2-c\beta(c)^{-1})(d^2-d\beta(d)^{-1})
 L_{S_f}(g,\beta,1)\,(q\alpha^*\Delta_B)^{\beta(-1)}
\]
in that copy before the external twists. This is the interpolation
of the right hand side by \cite[Theorem 12.5(1)]{Ka}.
For uniqueness, on a fixed branch rational generic cohomology
has dimension one, and a generator given by a nonzero signed
Kato input has nonzero evaluation for infinitely many such
characters by \cite[Theorem 13.5(2)]{Ka}. A nonzero bounded
power series has only finitely many zeros in the open disc.
Clearing denominators in the rank-one comparison therefore gives
\eqref{eq:full}. The argument uses a number field of definition
for the projections before extending scalars. The primitive and
open rational degree-one spaces agree by the support calculation
in the proof of Theorem~\ref{th:forward}.

The element $F$ is a unit in $A$ since each principal group element
is nonconstant modulo $\varpi$, since $c,d>1$. By
\cite[Theorem 13.6]{Ka} the translates of $\Delta_B$ span full
integral cohomology. Thus \eqref{eq:full} proves integrality of
$Z_L$ over $A$ on the entire image lattice. In this argument
no integral projection onto eigenforms is needed.

\subsection{Specializing the frame moments}

Use the modular image lattice of $f^*$ transported to $V_f$.
Put $a=\kappa-2$. Let $m_j:M_B/\varpi\to T/\varpi$ multiply
by $P^{j-1}Q^{\kappa-j-1}$ on the reduced $p$-frame, trace to
$Y_1(N)$ and project, for $1\le j\le\kappa-1$.
Here $T_pE=R^1\lambda_*\mathbf Z_p(1)$ by duality.
Theorem~\ref{th:trace} gives $m_j=\rho_j\bar q$, and their images
together span. We prove over $Q(R)$ that
\begin{equation}\label{eq:moment}
       (\rho_j)_* \overline Z_L
                       =\overline Z_f\,\rho_j^- .
\end{equation}
Bars on vertical classes mean reduction followed by base change
to $Q(R)$. We may use any common compatible Betti and Tate bases,
with the identification in \cite[\S8.4]{Ka} throughout.

First take $\alpha=1$. In the Chern class construction
\cite[(8.4.2)--(8.4.3), pp.~182--183]{Ka}, before the last
trace, weight two uses $\zeta^{-1}$. The indices
$(\kappa,r,r')=(\kappa,\kappa-1,j)$ use
\[
        e_1^{j-1}e_2^{\kappa-j-1}\zeta^{-(\kappa-1)} .
\]
After reduction modulo $\varpi$ the point factors descend to
$Y(B)$. The ratio of the root factors is $\zeta^{-a}$,
pulled back from the external cyclotomic component at every
depth $h\ge1$. Transporting the higher class by $a$ Tate
twists cancels it. In detail, at auxiliary level $C_hp^l$ in
the Chern construction the basis modulo $p$ is obtained by
multiplying the marked points by $C_hp^{l-1}$. The root modulo
$p$ is the image of the total constant root, hence equals the
fixed $\zeta_p$ on the chosen external embedding. Tensoring
there by $\zeta_p^a$ realizes the twist on the Shapiro class.
Thus the projection formula, compatibility of the edge map with
trace, and \cite[\S\S8.9,8.11]{Ka} give the reduction of the
transported smoothed higher-weight class with path index $j$.
This computation is at every cyclotomic level, before taking the
inverse limit. Finite coefficient cohomology is finite at each
level, so there is no derived limit ambiguity.

For the translates fix a lift $\alpha=\alpha_0 D_v$ at $B$,
where $\alpha_0\in\mathrm{SL}_2(\mathbf Z)$ and
$D_v=\mathrm{diag}(v,1)$ with $v$ prime to $B$.
This is possible by elementary generation modulo $B$.
Use the same product at $C_h$. Moving $\alpha^*$ on the internal
curve upstairs produces $(\alpha_0D_v)^*$ upstairs together with
$\sigma_v^{-1}$ externally, by equivariance of the trace.
Move the moment through the pullback by expanding
\[
        (P^{j-1}Q^{a-j+1})\circ\alpha^{-1}
                    =\sum_i b_i P^{i-1}Q^{a-i+1}
\]
as a polynomial on the column of frame points over $\mathbf k$.
For each term apply the preceding Chern calculation before
pullback. At this step the external twist is already incorporated
on the higher class since the two inverse root powers were cancelled
on the full curve before applying the matrix. Equivalently the
operation on $Y(B)$ times the external field is
$(1\otimes\sigma_v^{-1})(\alpha^*\otimes\sigma_v)$ on the
transported system. The last pullback $D_v^*$ forgets to the
identity on $Y_1(N)$ and to $\sigma_v$ on the field, cancelling
the external inverse. This leaves the linear combination with
coefficients $b_i$ of the higher classes indexed by $(i,\alpha_0)$.
One can check the cancellation on the canonical sheet by using
the points at the transformed frame and the root at that same
frame in both Chern products.

On Betti inputs the same expansion carries $\alpha^*\Delta_B$
to $\sum_i b_i\delta(f^*,i,\alpha_0)$ after transport.
Indeed the standard path has marked homology basis $(yi,1)$
modulo $p$ under division by $p$. Multiplying its Poincar\'e dual
by the section decorates the path by exactly the monomial
of \cite[\S\S4.7,5.5]{Ka}. The last $D_v^*$ disappears under
trace. Identifying the alternating pairing in opposite orders
would change the comparison by a single sign to the power $a$.
We take the same identification on both sides.

Finally, before the $a$ additional Tate twists the smoothing
multiplier for index $i$ is
\[
       (c^2-c^{\kappa-i}\sigma_c)(d^2-d^i\sigma_d).
\]
This follows directly by \cite[Theorems 6.6(1), 9.7,
12.5(1)]{Ka} at $r=\kappa-1$, using all deleted factors.
Indeed its character evaluations give exactly the two factors
of Theorem 6.6. The rank-one uniqueness argument applies again,
using Theorem 13.5(1) there for twists if $\kappa\ge3$
and 13.5(2) for weight two. At the good primes of deletion
the extra inverse Euler factors cannot vanish for infinitely
many characters on a fixed branch, since the principal
Frobenius has infinite order. For old bad primes the same
argument applies to their nonzero polynomials.
The additional twist multiplies each $\sigma_v$ by $v^{-a}$
in the multiplier, by tensoring the compatible systems.
All the multipliers now reduce to $\overline F$ since
$c,d\equiv1\bmod p$. These identifications are rational first,
then integral at $A$ by the forward theorem and injectivity
there. Cancelling $\overline F$ in \eqref{eq:full} proves
\eqref{eq:moment} on the spanning paths and hence on $L^-$.

\subsection{Extraction of one eigenvalue}

Use the corrected operators $T'(\ell)\mathrm{diag}(1/\ell,1)^*$
for $\ell\nmid B$. The maps $\rho_j$ intertwine them with
$T'(\ell)$ downstairs. Indeed pullback on $H^1(1)$ corresponds
to the dual isogeny, taking $\ell^{-1}\pi(P)$ back to $P$ and
likewise for $Q$. The isogeny correspondence commutes with
forgetting the frame by the same bijection of lifts.
On $T/\varpi$ the operators act by the reductions of
$a_\ell(f)$. Localize $L$ at this residual system. This is an
integral direct summand by the idempotent decomposition of the
finite commutative algebra over the complete coefficient ring.
Some $\rho_j^-$ is nonzero there since the maps jointly surject
and taking negative parts is exact. Every characteristic-zero
system $g^*$ in the summand has $a_\ell(g)\equiv a_\ell(f)$
at all these primes. Density and the trace identity at squares
give equal residual characteristic polynomials since $p$ is odd.
Brauer--Nesbitt gives the required global semisimplification.

The endomorphism $E Z_L$ preserves this summand over $A$, since
it acts rationally as $d_g$ on each negative copy. Its
characteristic polynomial is the product of $Y-d_g$ with
multiplicities. By \eqref{eq:moment} and functoriality of $E$,
the reduction has the one-dimensional quotient with eigenvalue
$\overline d_f$. Thus $\overline d_f=\overline d_g$ in $Q(R)$
for some system in the summand. Apply \eqref{eq:shift} to both,
with exactly the same $s,t,S,\phi,\psi$, to conclude.
\hfill$\square$

\section{Reduction to fixed full level}
\label{sec:fixed}

Fix $p,b,D$ as in Theorem~\ref{th:transfer}, with $D\ge3$
prime to $p$. In this section $S$ consists of infinity and
the primes of $Dp$. Fix a residual system $\mathfrak m$ away
from $Dp$ of the type in that theorem, with characters $\phi,\psi$
including the branch. Use the corrected good Hecke operators
of Section~\ref{sec:transfer}. Use the same $s,t$ as in
\eqref{eq:shift} for this pair, and put
\[
       r_{\rm res}=u+\lambda_\phi+\lambda_\psi-{\bf1}_{\psi=1}.
\]
Extend the coefficient field whenever necessary. All comparisons
between two levels can be made over a single finite extension.

For $n\ge2$ let $L_{n,\theta}$ denote the image lattice of
Theorem~\ref{th:trace} at $Dp^{n+1}$. Let $\mathcal G_{n,\theta}$
be the set of weight-two eigenforms $g$, with chosen embeddings,
for which $g^*$ occurs in this space at $\mathfrak m$. It is a
finite set by finite dimensionality and strong multiplicity one.
The full-level condition is on the space of vectors, with no
assertion that the newform conductor equals the full level.

\begin{theorem}\label{th:fixed}
The set
\[
       \{\nu(g,b):g\in\mathcal G_{n,\theta}\}
\]
is independent of $n\ge2$ and of the regular elliptic character
$\theta$. In particular, for any single choice at $n=2$ this
set contains $\nu(f,b)$ for \emph{every} supercuspidal newform
as in Theorem~\ref{th:transfer} at $\mathfrak m$ with prime-to-$p$
part of the level dividing $D$, irrespective of weight or
the exponent of $p$ in the level.

There is a common operator $A_1$ over $Q(R)$ on
\[
       W_1=\big((M_1/\varpi)^-\big)_{\mathfrak m}
                       \otimes_{\mathbf k} {Q(R)},\qquad h=\dim_{Q(R)} W_1 ,
\]
where $M_1$ is the open cohomology at $Dp$ of
Theorem~\ref{th:trace}. The simultaneous unit assertion for
the indicated finite set is equivalent to
\begin{equation}\label{eq:fixed}
                     [X^{h r_{\rm res}}]\det A_1\ne0 .
\end{equation}
This is a test on a Laurent series, including when $r_{\rm res}<0$.
For fixed $p$, imposing \eqref{eq:fixed} for all $D,b,\mathfrak m$
as above is equivalent to the globally residually reducible
supercuspidal main conjecture at $p$ in all weights.
\end{theorem}

\begin{proof}
First omit localization at $\mathfrak m$. Put $P=K_1/K_{n+1}$
in the notation for congruence subgroups of
Section~\ref{sec:trace}. This is a finite $p$-group. It centralizes
$K_n/K_{n+1}$, since the commutator lies in $K_{n+1}$.
Consequently it acts on $L_{n,\theta}$ and the image map $q$
is $P$-equivariant. On the full geometric tower the deck
operations commute with Galois, also on the set of all components.
In particular they commute with the sign projector.

Trace gives a canonical isomorphism
\[
              (M_{n+1}/\varpi)_P\simeq M_1/\varpi .
\]
Indeed the pushforward of the constant $\mathbf k$-sheaf along the full
cover has regular fibres. Its coinvariant quotient is the
constant sheaf by the augmentation, which is sheaf trace.
Present it by the sum of $a-1$ on copies of the pushforward
for $a\in P$. The open-curve right exactness used in
Theorem~\ref{th:trace} gives precisely the asserted isomorphism
on $H^1$. The cohomology here agrees with integral cohomology
reduced modulo $\varpi$ and the twists are external.
On the other hand this same trace factors through
$L_{n,\theta}/\varpi$ by Theorem~\ref{th:trace} and further
trace. Thus the surjective first arrow in
\[
  (M_{n+1}/\varpi)_P\longrightarrow
  (L_{n,\theta}/\varpi)_P\longrightarrow M_1/\varpi
\]
is also injective and the second is an isomorphism.
All these maps respect the corrected operators away from $Dp$.

Consider the reduction of $E Z_{L_{n,\theta}}$ from
Section~\ref{sec:transfer} on the negative part over $Q(R)$.
This endomorphism commutes with $P$ and with the good operators.
Indeed in characteristic zero it is scalar on the negative part
of each isotypic summand, including its multiplicity space.
The finite frame action acts on those multiplicities, and the
integrality at $\Lambda_{(\varpi)}$ proved using \eqref{eq:full}
allows reduction of the commutation identities. The endomorphism
therefore descends to the negative part at $Dp$ by the preceding
isomorphism. We claim that the descended operator is the same
for all $n,\theta$.

To compare two choices take $c,d$ of Section~\ref{sec:transfer}
congruent to one at both full levels. Write $B_1=Dp$ and define
$y_{B_1}$ by the same trace construction, with these $c,d$.
At every sufficiently high cyclotomic depth $j$, the three
auxiliary levels $\operatorname{lcm}(Dp^{n+1},p^j)$ for the two
choices and $\operatorname{lcm}(Dp,p^j)$ all equal $Dp^j$.
Consequently the trace of $y_{Dp^{n+1}}$ to $B_1$ is $y_{B_1}$
by transitivity, with the external cyclotomic component unchanged.
Equality on this cofinal tail suffices. The same trace sends
the path to $\Delta_{B_1}$ by pushforward of the imaginary axis.
For a frame action $\alpha$ at $B_1$ take any lift upstairs.
Trace intertwines this lift with $\alpha$. Apply $E$ to
\eqref{eq:full}, reduce and descend. By functoriality of $E$,
the descended operator sends
\begin{equation}\label{eq:low}
 e^-(\alpha^*\overline\Delta_{B_1})(1)\omega^{-b}
 \quad\longmapsto\quad
 \overline F^{-1} E\big((\alpha^*\overline y_{B_1})_b\big).
\end{equation}
All cohomology on the right has coefficients reduced and
extended to $Q(R)$. These inputs span by trace from the spanning
paths upstairs. The right side is common to both choices.
Independence of the simultaneous smoothing choice also follows
by comparison with the fixed operator upstairs. Localize the
result at $\mathfrak m$ to obtain $A_1$. Localization commutes
with these coinvariants by the equivariant presentations, or
by the residual Hecke idempotent.

For a finite dimensional space in characteristic $p$ and an
endomorphism commuting with a finite $p$-group, passage to
coinvariants preserves the \emph{set} of eigenvalues. To see
this extend scalars to split the characteristic polynomial.
Each nonzero generalized eigenspace is stable under the group
and has nonzero coinvariants since the augmentation ideal of
the group algebra is nilpotent. The direct sum decomposition
passes to coinvariants and a nilpotent endomorphism stays
nilpotent on the quotient. No preservation of multiplicities
is needed.

Apply this to the negative part of $L_{n,\theta}/\varpi$ over
$Q(R)$ at $\mathfrak m$. The characteristic polynomial upstairs
is the reduction of the product of the factors $Y-d_g$ with
multiplicities, as in Section~\ref{sec:transfer}. Every such
system has the prescribed residual pair by the same
Brauer--Nesbitt argument. Hence
\[
    \operatorname{Spec}_{\rm eig}(A_1)
         =\{\overline d_g:g\in\mathcal G_{n,\theta}\}.
\]
Taking orders and subtracting $r_{\rm res}$ via \eqref{eq:shift}
proves the independence, with the order of zero still infinite.
For any $f$ in the statement first use Theorem~\ref{th:transfer}
at a sufficiently high $n$, then use independence to take $n=2$.

All eigenvalues have order at least $r_{\rm res}$. The determinant
therefore has order at least $h r_{\rm res}$, with equality precisely
when every eigenvalue has order $r_{\rm res}$. This includes the empty
space by the determinant convention. It proves \eqref{eq:fixed}.
If all the tests hold, take $D$ divisible by the prime-to-$p$
level of the given form and use the inclusion just proved.
Conversely every system tested upstairs is itself a globally
residually reducible supercuspidal system of weight two, so the
general conjecture implies all the tests.
\end{proof}

\section{Detection at a finite cyclotomic layer}
\label{sec:finite}

We express the criterion of Theorem~\ref{th:fixed} in finite
cohomology.
The only zeta class needed here is a smoothed class with open
cohomology coefficients. In particular the input to the test
does not require finding the individual newforms or projecting
onto them integrally.

Keep $D,p,b,\mathfrak m,\phi,\psi,S$ as in Section~\ref{sec:fixed}.
Choose any $p$-subgroup $Q$ of the group of changes of frame at
$Dp$, for instance a Sylow subgroup. Use the finite $\mathbf k$-spaces
\[
       V=\big((M_1/\varpi)_{\mathfrak m}\big)_Q,\qquad
       H=V^-,\qquad h_Q=\dim_{\mathbf k} H.
\]
Here the subscript $Q$ denotes coinvariants and the projection
to $V$ will be denoted by $\pi$. The good operators commute
with the frame action, as do Galois and the sign. Take $s,t$
in the definition of $E$ so that $\Psi(s)=1+p$, $\phi(s)\ne1$
and $u=0$. The existence of these choices is proved below.
Write $a$ for the size of the largest Jordan block at eigenvalue
one of $s$ on $V$ \emph{before} the variable action, taking
$a=0$ if there is none. Set
\begin{equation}\label{eq:precision}
   l=\lambda_\phi+\lambda_\psi-{\bf1}_{\psi=1},
   \qquad j_0=h_Q(2p^2+a+l),\qquad N_0=j_0+1 .
\end{equation}
In particular $N_0\ge1$. Choose $c,d>1$ prime to $6Dp$,
one modulo $Dp^3$ and with
$v_p(c-1)=v_p(d-1)=3$. This is possible by choosing each
integer as one plus $Dp^3$ times an integer prime to $p$ and
divisible by every prime dividing $6$ other than $p$.
Form $y_{Dp}$ with these $c,d$ as in \eqref{eq:low}.

\begin{theorem}\label{th:finite}
Work modulo $X^{N_0}$. On the spanning vectors
$\pi e^-(\alpha^*\overline\Delta_{Dp})(1)\omega^{-b}$ of $H$,
with twists understood as in \eqref{eq:low}, define the
columns of an operator $B$ by
\begin{equation}\label{eq:eval}
   e^-\left(X^a z_\alpha(t)
       -(t_*-1)\big[X^a(s_*-1)^{-1}\big]z_\alpha(s)\right),
   \qquad
   z_\alpha\ \text{representing}\
              \pi_*((\alpha^*\overline y_{Dp})_b).
\end{equation}
Here the bracket is formed integrally over $R$ before truncating.
This rule gives a well-defined endomorphism on
$H\otimes_{\mathbf k} R/(X^{N_0})$. Then
\begin{equation}\label{eq:one-layer}
      [X^{j_0}]\det B\ne0
      \quad\Longleftrightarrow\quad
      \nu(g,b)=0\quad\text{for every }g\in\mathcal G_{2,\theta}
\end{equation}
for any fixed regular elliptic $\theta$ at $Dp^3$.
All lower coefficients of this determinant vanish.
For the zeta input to \eqref{eq:eval}, any one cyclotomic layer
$\mathbf Q(\mu_{p^{m+1}})$ with $m\ge0$ and $p^m\ge N_0$
suffices. In particular the system of tests \eqref{eq:one-layer}
as $D,b,\mathfrak m$ vary is equivalent to the general conjecture
in the globally reducible case at $p$.
\end{theorem}

\begin{proof}
Starting with any lift of $1+p$, multiply by complex conjugation
if needed to secure $\phi(s)\ne1$, since $\phi$ is odd and
$\Psi(c_\infty)=1$. On the odd character $s_*-1$ is then a unit
over $R$. A generator of the free line $H^1(C_\phi)$
has nonzero reduction in $H^1_1(\phi)$ by the coefficient
sequence for $X$. Normalize its cocycle to vanish at $s$.
The reduction of this representative is nonzero at some $t$.
Projection to the minus part on ${\mathbf k}(\phi)$ is the identity,
so $u=0$ for this choice. The character lengths and the
reduced generator used here can be obtained from finite depths.
For the latter take the image of $H^1_i(\phi)$ in $H^1_1(\phi)$
for $i>\lambda_\phi$. Indeed the cokernel of
$H^1(C_\phi)/X^i\to H^1_i(\phi)$ is
$H^2(C_\phi)[X^i]$ and its transition to depth one is
multiplication by $X^{i-1}$, hence zero. For the lengths use
Theorem~\ref{th:test}.

By the path rule \eqref{eq:low} the operator $A_1$ commutes
with the \emph{whole} frame group at $Dp$. Applying a frame
change to both input and output simply composes the translate
on the spanning paths, since $E$ commutes with frame change.
This also holds on the localization. Thus $A_1$ gives an
operator $A_Q$ on $H\otimes_{\mathbf k} {Q(R)}$, since negative projection
commutes with coinvariants. The generalized eigenspace argument
of Theorem~\ref{th:fixed} gives exactly the same eigenvalue set.
In particular each eigenvalue has order at least $l$, and the
order of $\det A_Q$ equals $h_Q l$ precisely when the right
side of \eqref{eq:one-layer} holds.

If $S_0$ denotes the action of $s$ on $V$, then
\[
       (s_*-1)^{-1}=(1+X)(S_0-(1+X)I)^{-1}.
\]
Outside the generalized one-eigenspace the inverse is integral.
On that eigenspace the finite expansion in powers of $S_0-I$
has poles of order at most $a$. Thus \eqref{eq:eval} uses only
integral matrices. Its value on a coboundary vanishes already
over the truncated ring, since the bracket times $s_*-1$ equals
$X^a I$. By \eqref{eq:low} and functoriality the untruncated
columns represent $X^a\overline F A_Q$ over $Q(R)$. They are
integral, and all relations on the spanning vectors hold over
$R$ by injectivity into $Q(R)$. Reducing this matrix gives exactly
the stated rule even for an arbitrary representative of the
specified truncated class.

The exponent $\log(c)/\log(1+p)$ has $p$-adic valuation two,
and similarly for $d$. The two factors of $\overline F$ each
have order $p^2$. Indeed the scalar and tame factors reduce to
one and $(1+X)^{p^2 v}-1$ has order $p^2$ in ${\mathbf k}[[X]]$ when
$v\in\mathbf Z_p^\times$, also for the inverse action.
Consequently the untruncated determinant has order
$h_Q(2p^2+a)+\operatorname{ord}_X\det A_Q$. This proves the
coefficient assertion with the prescribed precision, including
zero eigenvalues and the empty determinant.

Finally ${\mathbf k}[\Gamma/\Gamma^{p^m}]=R/(X^{p^m})$ since
$(1+X)^{p^m}-1=X^{p^m}$ in characteristic $p$. Under Shapiro
and tame projection, reduction of the compatible class to this
group ring is its layer at $p^{m+1}$, by the definition of the
traced system in Section~\ref{sec:transfer}. Further projection
supplies the desired truncation. Apply Theorem~\ref{th:fixed}
for the last equivalence.
\end{proof}

\section{Tame characters and reduction to ordinary forms}
\label{sec:openred}

Retain the conventions of Sections~\ref{sec:transfer} and
\ref{sec:fixed}. In particular $b$ denotes an inverse branch
twist $\omega^{-b}$ on the arithmetic representation, $A$ is the
height-one ring $\Lambda_{(\varpi)}$, and $E$ denotes the
normalized cocycle evaluation with fixed $s,t$. All the levels
in a single comparison use the same support $S$. The operator on
the full frame at level $Dp$ is $A_1$ of \eqref{eq:low}.
The two characters $\phi,\psi$ include the twist and are odd and
even respectively. Write
\[
 d_0=u+\lambda_\phi+\lambda_\psi-{\bf1}_{\psi=1}.
\]
The notation $d_h$ in \eqref{eq:shift} includes the branch in use
on $h$.

\begin{theorem}\label{th:openred}
For a fixed odd $p$ it suffices to prove the supported determinant
unit assertion for newforms and branches satisfying both conditions below.
\begin{enumerate}
\item exact level $M\ge5$ prime to $p$, arbitrary nebentype,
      $2\le k_h\le p+1$ and ordinary at $p$,
\item arbitrary branch with globally reducible residual
      semisimplification.
\end{enumerate}
More precisely, if a supercuspidal form $f$ as in
Theorem~\ref{th:transfer} has $\nu(f,b)>0$, possibly infinite,
there is such an $h$ on some branch with the same twisted
residual pair and exactly the same positive order.
\end{theorem}

Use the good-reduction case of Theorem~\ref{th:forward} and
the same calculation of \eqref{eq:shift} on the chosen modular images.
Thus the residual order $\nu(h,b')$ has the same determinant
normalization as $\nu(f,b)$.

\subsection{An operator on the entire tame open curve}

Use full tame level $D\ge 5$ prime to $p$, divisible by an
auxiliary prime $q_0\equiv 1\bmod p$ with $q_0\ge5$. We take
$D$ divisible by the prime-to-$p$ part of the level of $f$, and
$S$ to consist of infinity and the primes of $Dp$.
For $0\le a\le p-1$ and any $b'$ let
\[
 M(a,b')=H^1(Y(D)_{\overline{\mathbf Q}},
               \operatorname{Sym}^a\mathscr V)(1)\omega^{-b'},
 \qquad \mathscr V=T_p\mathcal E\otimes\mathcal O ,
\]
where $\mathcal E$ is the universal elliptic curve. Use all
components. These modules are free and reduce to the indicated
cohomology over $\mathbf k$. Indeed the geometric monodromy on a
component contains $\mathrm{SL}_2(\mathbf F_p)$ modulo $p$.
For $1\le a\le p-1$ the symmetric power is irreducible and
nontrivial on this group, so no invariants occur mod $\varpi$.
For $a=0$ the invariants lift. The degree-two group on the
open geometric curve vanishes. These assertions imply the
freeness and base change by the multiplication sequence.

We construct an endomorphism $B(a,b')$ on $M(a,b')^-\otimes A$.
On every cuspidal summand it will act by $d_h$ on branch $b'$.
We specify also its action on the residue quotient. Work first
in characteristic zero. We may separate the cuspidal and
residue systems by good Hecke operators by purity and their
distinct Euler roots. The Hecke operators here are the corrected
$T'(\ell)\operatorname{diag}(1/\ell,1)^*$, $\ell\nmid Dp$,
acting on the symmetric coefficient by pullback. The same
adelic translate argument as in Section~\ref{sec:transfer}
identifies the cuspidal part with copies for $h^*$ of tame level
supported on $D$, with the coefficients transported to
$V_1(h^*)(a+1)\omega^{-b'}$. We require no integral splitting.

Here are the geometric roots on the residue space. Write a frame
of the Tate curve as two points with column of exponents $U$
of $\zeta_D$ and column of exponents $V$ of the parameter to
power $1/D$. The columns form a basis modulo $D$. A change of
root adds a multiple of $V$ to $U$, and changing both signs
acts on the coefficient by $(-1)^a$. At a cusp the
coinvariants of $\operatorname{Sym}^a\mathscr V$ in characteristic
zero are generated by the power of the parameter direction in
the Tate module. The residue twist cancels $(1)$.
Consequently prior to the finite twist the residue is an
Artin space. The operators $U\mapsto lU$ and $V\mapsto lV$
on cusp generators, with the same parameter basis, commute.
The first is arithmetic Galois action for $l$ a prime away
from $Dp$.

In fact the corrected correspondence on residues is
\begin{equation}\label{eq:cuspG}
             [U,V]\longmapsto [\ell U,V]
                          +\ell^{a+1}[U,\ell V].
\end{equation}
By \cite[\S\S2.8--2.9, 4.8--4.9]{Ka} the new frame is
$\ell^{-1}\pi$ of the old, for $\pi$ the quotient isogeny.
For the multiplicative subgroup the forward cusp map is
$(U,\ell^{-1}V)$, the pullback on residues has ramification
index $\ell$ and the dual isogeny on the parameter direction
acts by $\ell$. For the other subgroups the forward map is
$(\ell^{-1}U,V)$ on cusp classes. They form one orbit of the
width-$D$ cusp inertia since $\ell\nmid D$. Here the index
on the quotient side is one and the dual isogeny is identity
on the parameter direction. Trace of a residue sums over
geometric points with no ramification multiplier. This gives
\eqref{eq:cuspG} including the inverse changes of cusp indices.
The image of residue is stable under both actions. For $a>0$
there is no geometric degree-two compactly supported quotient,
by the vanishing of coinvariants over the field, and for $a=0$
one imposes degree zero on each component.
The roots on a simultaneous line are therefore
\[
      \Phi(\ell),\quad \ell^{a+1}\Xi(\ell),\qquad
      \Phi(-1)\Xi(-1)=(-1)^a
\]
with characters of conductor dividing $D$. We can take
one-dimensional coordinates also in multiplicity spaces.
The two characters giving the twisted Euler traces are
$\Phi\omega^{-b'}$ and $\epsilon^{a+1}\Xi\omega^{-b'}$.
Only the first occurs as Galois action on the residue. On a
negative line the first is odd and the second even.

\subsection{Evaluation on the Artin part}

Set $l=a+1$ in this subsection. We describe the full smoothed
classes on the paths of weight $a+2$, using the period at $l$
and path index $i$ with $1\le i\le l$. Before transport by $a$
the branch is $c_0=b'-a$. Indeed on branch $b'$ the group
element $\sigma_v$ acts by $\omega^{b'}(v)[\Psi(v)]$, with
inverse action on coefficients. Tate transport by $a$ replaces
$\sigma_v$ by $v^{-a}\sigma_v$. Put
\[
 T_o=\mathcal O(\Phi\epsilon^{-a}\omega^{-c_0}),\qquad
 T_e=\mathcal O(\epsilon\Xi\omega^{-c_0}).
\]
The first is odd and the second even. Write $c_o$ and $S_e$ for
Witte's cyclotomic element for $T_o$ and $L$-element for $T_e$
on this open. In the generic trivializations,
\begin{equation}\label{eq:Wtwo}
 \det{}^{-1} C(T_o)=\Lambda c_o,\qquad
 \det{}^{-1} C(T_e)=\Lambda S_e .
\end{equation}
Indeed take the cyclotomic $\mathbf Z_p$-extension of
$\mathbf Q$ and invert $Dp$. All ramification has been removed.
Use \cite[Definitions 1.4, 6.1, 7.1, Lemmas 7.2, 7.6,
Theorem 7.4]{Wi} with inverse tautological action. For odd
coefficients the cone of the inclusion of the free cyclotomic
submodule has characteristic ideal one. For even coefficients
the cyclotomic element is zero and the characteristic ideal of
the complex is the fractional ideal of the $L$-element.
In particular these formulas allow $p$-parts in tame characters
and trivial reduction of the even character.

At conductor $p^n$, take $\beta=\omega^{-c_0}\chi$ with $\chi$ a
sufficiently ramified character of $\Gamma$, using evaluation
$\sigma_v\mapsto\beta(v)^{-1}$ before taking the branch. On
$\Lambda$ this is evaluation at $\chi^{-1}$. Put $m=Dp^n$.
Then
\[
 S_e(\chi^{-1})
  =-\sum_{x\in(\mathbf Z/m)^\times}(\Xi\beta)(x)(x/m-1/2)
  = L^{(S)}(\Xi\beta,0),
\]
using $0<x<m$. This uses geometric Frobenius in the sum and
$\operatorname{Tw}_{\Xi^{-1}\omega^{c_0}}$ on group elements.
Write $L^{(S)}$ for omission of the primes of $Dp$ throughout.

We give the dual exponential for $c_o$ explicitly to control
all scalar factors of positive valuation. Over
$F=\mathbf Q_p(\mu_D)$ take $V=\mathbf Q_p(1)$, $h=1$ and
\[
 y=\log(1-\zeta_D(1+T))\,t_{\rm dR}^{-1}e_1,\qquad
 t_{\rm dR}=\log(1+T).
\]
Here $e_1$ in the crystalline expression is a Tate basis.
The logarithm is analytic on the open unit disc since
$1-\zeta_D$ is a unit. The product over the $p$-th roots of
unity of $1-\zeta_D\zeta(1+T)$ is
$1-\zeta_D^p(1+T)^p$, so $\psi$ on the logarithm gives
$p^{-1}$ times the logarithm. The crystalline basis cancels
this factor. In \cite[Theorems II.8, II.10]{Ber} the twist
index zero specializes $\nabla_0 y$ to the Kummer class of
$1-\zeta_D^{\mathrm{Fr}^{-n}}\zeta_{p^n}$, by the exponential
for the multiplicative group. Indeed inverse Frobenius on the
basis cancels $p^{-n}$, and the logarithm is taken with the
unramified Teichm\"uller factor removed. Choose compatible
roots so that the product inside this last unit is $\zeta_m$,
allowing a fixed unit change of the system of roots. Equality
at all finite levels with rational coefficients suffices here since
a difference of integral systems killed rationally at every
level belongs, after clearing a bounded denominator, to the
inverse limit of torsion units. This has only a single
cyclotomic action and vanishes at the high finite tests.

In the same formula take the twist index $-l$. The dual
exponential in the basis $t_{\rm dR}^{a}e_{-a}$ now gives
\[
 \frac{p^{-nl}}{a!}
 \left(\left(Z\frac{d}{dZ}\right)^a\frac{Z}{Z-1}\right)_{Z=\zeta_m}.
\]
Here $p^{-na}$ comes from inverse Frobenius on the new basis,
and the first derivative of the logarithm gives the fraction.
For instance choose $\zeta_{p^n}$ in the computation to be
the $D^{-1}$ power of the standard root at $p^n$, so that the
tame part of $\zeta_m$ is $\zeta_D^{\mathrm{Fr}^{-n}}$.
Changing the Tate basis scales by a $p$-unit. With the same
bases in Shapiro and in the period test, a change of compatible
roots can also give a group element, hence a unit of $\Lambda$.

Twist by the finite part and trace. In a geometric Artin
coordinate the resulting character sum is the sum over $x$
prime to $m$ with weights $(\Phi\beta)(x)$. To see the direction,
tensor the class at the splitting layer with the basis of
$\Phi\omega^{-c_0}$ after Tate twist. Corestriction followed
by evaluation in that coordinate sums over the kernel of the
projection to the principal layer, acting on that basis by
$\Phi(x)\omega^{-c_0}(x)$. Summing the principal conjugates with
$\chi$ then runs over the whole group. This is also the scalar
change in \cite[Definition 6.1]{Wi}. The positive projector
before twisting acts as identity on this test by parity.
There is no division by the tame degree. The convention of using
the full instead of the principal sum on the external $p$-layer
can insert $p-1$, a unit.

Writing $Z=\exp(2\pi i z)$, one has
$Z/(Z-1)=1/2+\cot(\pi z)/(2i)$. Pairing $x,-x$ in the
partial fraction expansion and differentiating $a$ times gives
\begin{equation}\label{eq:Wcot}
 \frac{p^{-nl}}{a!}\sum_x(\Phi\beta)(x)
 \left(\left(Z\frac{d}{dZ}\right)^a\frac{Z}{Z-1}\right)_{Z=\zeta_m^x}
 =
 2(-1)^a D^l\frac{L^{(S)}(\Phi\beta,l)}{(2\pi i)^l}.
\end{equation}
Indeed $(\Phi\beta)(-1)=(-1)^l$. Use symmetric partial
fractions if $l=1$, when the constant term drops out.

We compare with Kato on the full tame level. For each path
$\alpha^*\Delta_{D,i}$, where
$\Delta_{D,i}=\delta_{D,D}(a+2,i)$, trace the full class
of indices $(a+2,l,i)$ from $Dp^n$ to $D$ and the external
$p^n$-field, and then apply $\alpha^*$ on the internal curve.
Choose both smoothing integers $c,d>1$ prime to $6Dp$ and
congruent to one modulo $Dp$. Trace compatibility holds on
the tail $n\ge1$ by \cite[Proposition 8.7(1)]{Ka}.
The period computation of \eqref{eq:full} applies before the
last $a$ Tate twists with multiplier
\[
                F_i=(c^2-c^{a+2-i}\sigma_c)(d^2-d^i\sigma_d).
\]
For clarity, \cite[Theorems 9.5 and 4.6]{Ka} at $r=l$ have
$i_{\rm dR}=1$, exponent of $2\pi i$ zero and positive
simultaneous projector. Trace of the decorated path gives
$\Delta_{D,i}$ on the standard external component. The two
diagonals are identity on the tame frame and act by
$\sigma_c,\sigma_d$ externally. The corrected series descends
with external factor $\sigma_v^{-1}$ in its $v$-th coefficient
by the bijection on frames in \eqref{eq:full}, now with the
same isogeny pullback on coefficients on both levels. Applying
the external sum gives the sign $\beta(-1)$ before transport
and the Euler series twisted by $\beta$. This sign equals
$(-1)^{a+b'}$, precisely the sign needed before twisting the
untwisted Betti cohomology by $a+1$ and $\omega^{-b'}$.

Thus, with the multiplier divided out, the dual exponential
in a negative residue coordinate gives, per unit of input,
\[
           \frac{L^{(S)}(\Phi\beta,l)L^{(S)}(\Xi\beta,0)}
                {(2\pi i)^l}.
\]
Here the residue of the untwisted cohomological realization is
the Artin line with Tate exponent $-l$. The comparison on it
has period $(2\pi i)^l$. One factor comes from the positive
loop in the cusp uniformizer and $a$ from the Tate quotient
of the symmetric cohomological coefficient. Equivalently the
basis $t_{\rm dR}^a e_{-a}$ in the dual exponential maps to
$t_{\rm dR}^l e_{-l}$ by the filtration identification
\cite[\S9.4]{Ka}. This uses the geometric generator on both
sides, so the scalar of projection onto the Artin line is the
same on input and output. We use comparison with the residue
map in the logarithmic de Rham and Betti realizations.
The comparison of values here and in \eqref{eq:Wcot} takes
place on algebraic coordinates.

By \eqref{eq:Wcot} and the Bernoulli sum this identifies the
class, per unit input, with a fixed Iwasawa unit times
$c_oS_e$. In detail the generic odd cohomology is a line by
\eqref{eq:Wtwo}. The evaluation of $c_o$ is nonzero at
infinitely many of these characters by the displayed formula,
absolute convergence for $l>1$, nonvanishing at one for $l=1$
and the finite deletions. Annihilators of torsion and
denominators can be cleared before testing. Weierstrass
preparation then proves the identification for each path,
including zero inputs. In a repeated coordinate the computation
uses exactly the same scalar. Transporting by $a$ and changing
branch from $c_0$ to $b'$ twists both lines by $\Psi^a$,
so that their characters become $\Phi\omega^{-b'}$ and
$\epsilon^{a+1}\Xi\omega^{-b'}$ respectively. This operation
acts by a variable automorphism inducing identity modulo
$\varpi$.

On a cuspidal coordinate the same period calculation gives
the supported Kato map, by Theorem 12.5(1) of \cite{Ka} and
the uniqueness argument of Section~\ref{sec:transfer}, using
\cite[Theorem 13.5]{Ka}. All comparisons use the level primes
of $Dp$ as deletions. Apply $E$ after transport to the indicated
branch. Rationally this defines the endomorphism $B(a,b')$
on the entire negative space. It preserves the lattice over
$A$. In fact the paths with their translates and all $i$ span
by \cite[Theorem 13.6]{Ka}, and the prescribed output on each
is the evaluation of the integral traced class divided by the
transported $F_i$, a unit in $A$. This argument takes place
on the whole lattice since the characteristic-zero projections
are jointly injective. It requires no denominator for splitting
off the cusps. It also shows that the reduction on these paths
is obtained by applying $E$ to the reduced classes and dividing
by $\bar F$ in \eqref{eq:low}, because $c,d\equiv1\bmod p$.

In a residual system with the indicated twisted pair, every
residue eigenvalue of $B(a,b')$ has reduced order $d_0$.
Indeed on this coordinate \eqref{eq:Wtwo} gives both determinant
factors. Reducing the first and applying $E$ contributes
$\lambda_\phi+u$, and reducing the second contributes
$\lambda_\psi-{\bf1}_{\psi=1}$ by the Smith form argument
of \eqref{eq:shift}. On a cuspidal coordinate the order is
$d_0+\nu(h,b')$. In these assertions the pair is identified
by the good traces after the branch twist. Density and the
identity for the trace at squares recover the determinant,
since $p$ is odd.

\subsection{Detection by all frame quotients}

Put $G=\mathrm{GL}_2(\mathbf F_p)$ and let
$\pi:Y(Dp)\to Y(D)$ forget the $p$-frame.
Use the right action on frames $u\mapsto ug$ with
$u:\mathbf F_p^2\to\mathcal E[p]$. On the direct image sheaf
use the corresponding right permutation action on the delta
functions $[u]$. This amounts to inverse pullback, with the
appropriate transpose if the points are a column. For a left
weight
\[
  W_{a,j}=\operatorname{Sym}^a {\mathbf k}^2\otimes\det^j,\qquad
  0\le a\le p-1,\quad j\bmod p-1,
\]
there is a natural isomorphism
\begin{equation}\label{eq:mpush}
 (M_1/\varpi)\otimes_{{\mathbf k}[G]}W_{a,j}
                    \ \simeq\ M(a,b-j)/\varpi.
\end{equation}
Indeed it is induced by $[u]\otimes w\mapsto u(w)$, using the
Weil pairing for the determinant. This is a sheaf isomorphism
after the tensor product by the frame torsor description.
Choose a free presentation of the weight. On the open curve
$H^1$ is right exact on constructible $\mathbf k$-sheaves since
$H^2=0$. Applying it to the presentation proves
\eqref{eq:mpush}. All twists are external after using the
pairing. It commutes with Galois and passes to negative parts.
Write $m_w$ for the map with a fixed vector $w$ in the weight.
For $\ell\nmid Dp$ the corrected operator upstairs corresponds
under \eqref{eq:mpush} to $\ell^j$ times the corrected operator
downstairs. Indeed dual isogeny takes the new frame
$\ell^{-1}\pi_\ell u$ to $u$, whereas its Weil determinant
in the target curve is $\ell^{-1}$ times the original one,
in additive notation for the pairing. This proves the stated
direction of the factor, since the determinant in $m_w$ on the
target of the isogeny is taken before pulling the coefficient
back. Thus multiplication by $\omega^{-b}(\ell)$ upstairs gives
the residual branch twist $\omega^{-(b-j)}(\ell)$ downstairs.

We claim that after extension to $Q(R)$ one has
\begin{equation}\label{eq:mop}
                 m_w A_1=\overline{B(a,b-j)}\,m_w .
\end{equation}
Here $A_1$ commutes with $G$. This follows directly by applying
a frame pullback to the spanning formula \eqref{eq:low}, which
also holds before Hecke localization. We detail the comparison
with the determinant power in \eqref{eq:mpush}.
For the path at the standard frame, let the symmetric monomial
be $P^{i-1}Q^{a+1-i}$. The right side uses the path
$\Delta_{D,i}$ with this decoration, and the determinant
vector is identified by the Weil pairing of the standard
frame with a fixed generator of ${\mathbf k}(\omega)$. On the left,
before tracing from $Dp^n$ the same moment multiplies the
reduced cohomology class by precisely this monomial. The two
Chern products of \cite[(8.4.2)--(8.4.3)]{Ka} have root
exponents $-1$ and $-(a+1)$. The extra factor is canceled
by transport by $a$ on the external cyclotomic layer, as in
the proof of \eqref{eq:moment}. The determinant factor is the
$j$-th tensor power of the external root modulo $p$. Indeed
the frame reduced to $p$ from $Dp^n$ is the same frame as in
the moment, and its pairing is the projection of the full
Weil pairing to $\mu_p$. If opposite pairing conventions are
used this gives the same constant sign on the input and output.
On the canonical external sheet this factor tensors with the
chosen basis of $\omega^j$. In Shapiro coordinates that is
exactly the change of twist from $\omega^{-b}$ to
$\omega^{-(b-j)}$, with no change of the principal variable.
Equivalently, on a sheet with pairing $\zeta_p^x$ this
multiplication has factor $x^j$, which makes the tensor with
the fixed basis Galois equivariant. The projection formula
and trace transitivity prove the comparison on this path at
each depth. The smoothing factors reduce to the common $\bar F$.

For an arbitrary translated path the frame change splits by
the Chinese remainder theorem into a tame matrix and a
$p$-matrix. Move the $p$-matrix off the input by the tensor
relation in \eqref{eq:mpush}, using equivariance of $A_1$,
and expand the resulting weight vector in monomials. Lift the
tame matrix by identity at $p^n$. Its pullback commutes with
the external factor, the $p$-moment and trace to $Y(D)$.
The formula on that translate is thus the computation just
given with the tame pullback on both outputs. This proves
\eqref{eq:mop} on the spanning inputs by functoriality of $E$.
This comparison only uses operations on the open curve.

\begin{proof}[Proof of Theorem~\ref{th:openred}]
By Theorem~\ref{th:fixed} the order $\nu(f,b)+d_0$ occurs
as the order of an eigenvalue of $A_1$ in the given system.
Take its nonzero generalized eigenspace after scalar extension,
with that Hecke localization. It is a $G$-stable direct
summand of the negative space, and has a simple right quotient.
After splitting the field, the dual of this quotient is a
$W_{a,j}$ by Steinberg's classification
\cite[\S13, Theorem~43]{SteinbergRep} on $\mathrm{SL}_2(\mathbf F_p)$
and the determinant twists to $\mathrm{GL}_2(\mathbf F_p)$.
Its tensor product over the group algebra with the summand
is nonzero by evaluation against the quotient. The direct
summand property ensures this remains nonzero in
\eqref{eq:mpush}. By \eqref{eq:mop} the same eigenvalue
survives on the corresponding tame space in the adjusted
Hecke system. The localizations here are the reductions of
integral direct summands for the finite algebra of good Hecke
operators over the complete coefficient ring. Consequently
its characteristic polynomial on the tame space is obtained
by reducing the product over the characteristic-zero systems
there. Equivalently one can use the common annihilating
polynomial on the localized summand. The residual pair is
unchanged after the branch adjustment.

The Artin orders just computed exclude all residue lines if
$\nu(f,b)>0$. Thus there is a cuspidal $h$ of weight $a+2$
and level prime to $p$ with exactly the asserted order and
pair. It is ordinary. Otherwise the theorem of Fontaine
\cite[Theorem 2.6]{Ed} gives inertia characters of niveau two
with exponents $a+1,p(a+1)$, up to a niveau-one twist or
dualization. Neither is of niveau one since
$1\le a+1\le p$. The restrictions of the two global
characters have niveau one. This applies also at weight
$p+1$ and at $p=3$.

Finally suppose the exact level of this $h$ is less than five.
Let $\eta$ be of order $p$ modulo $q_0$. On the geometrically
split curve multiply a cohomology class by $\eta(z)$ on the
component where the $q_0$-pairing is $\zeta_{q_0}^z$.
Here $q_0$ may be chosen prime to the original level and to
occur just once in $D$. The multiplier $J$ is integral,
invertible and identity modulo $\varpi$. It commutes with
complex conjugation since $\eta(-1)=1$. It preserves parabolic
cohomology, being componentwise scalar. For the corrected
operator $T'_{\rm corr}(\ell)$,
\[
          T'_{\rm corr}(\ell)J
                  =\eta(\ell)^{-1} J T'_{\rm corr}(\ell)
\]
by the same pairing calculation. It therefore takes the
$h^*$-space into that for $(h\eta^{-1})^*$ by strong
multiplicity one, where the twist means its primitive form.
This is a good form at $p$ with unchanged reduction, whose
central character ramifies at $q_0$ since $\eta^2\ne1$.
Choose a primitive integral vector on the original negative
cuspidal space by intersecting a rational line with
$M(a,b-j)^-$. Its image by $J$ has the same nonzero reduction.
Both are eigenvectors of the integral operator $B(a,b-j)$
over $A$, so their eigenvalues have the same reduction in $Q(R)$.
The shift \eqref{eq:shift} is unchanged, hence their orders
agree. This finishes the proof.
\end{proof}

\part{Split localization and reverse divisibility}
\section{Localization and Dirichlet factors}
\label{sec:charfibre}

Fix a newform $g$ of weight $k\ge2$, exact level $M\ge5$ prime
to $p$, ordinary at $p$, and nebentype $\chi_g$. The branch
is $b$. Assume globally reducible residual semisimplification.
For the choice of characters below take $k\le p+1$. Here $k$
is the weight, $\mathbf k$ the residue field and $K$ the quadratic field. In fact the calculation only needs the
ordinary unramified quotient.
Use the arithmetic representation $V=V_1(g)^\vee$ and a
lattice $T$ in $V\omega^{-b}$. There are primitive Dirichlet
characters $\xi_1,\xi_2$ of conductor supported on $M$, of
order prime to $p$, with
\begin{equation}\label{eq:chars2}
     (T/\varpi)^{\rm ss}=\bar t_1\oplus\bar t_2,\qquad
     t_1=\xi_1\omega^{-b},\qquad
     t_2=\xi_2\epsilon^{k-1}\omega^{-b}.
\end{equation}
Indeed the unramified character in the ordinary description
before branch twist has value $\bar a_p(g)$ on arithmetic
Frobenius by \cite[Theorem 2.5]{Ed}. One of the global
characters has this restriction. Take its Teichm\"uller lift
and use the determinant for the other. Thus
$\bar\xi_1\bar\xi_2=\bar\chi_g$, and the parity of the product
is $(-1)^k$. No equality of the lifts with the given nebentype
is needed. In a local coincidence either choice works.

Choose $d>5$ prime with $d\equiv7\bmod 8$, coprime to $pM$,
such that $-d$ is a nonzero square modulo every odd prime of
$pM$ and $p\nmid d-1$. At $p=3$ use $d\equiv2\bmod 3$.
For larger $p$ there are at least two distinct nonzero squares
in $\mathbf F_p$,
so one can avoid $d=1\bmod p$. Existence follows by CRT and
Dirichlet's theorem. Set
\[
 K=\mathbf Q(\sqrt{-d}),\quad\delta=\epsilon_K,\quad
 p=vw,\quad\Sigma=\{\ell:\ell\mid dM\},\quad
 S=\Sigma\cup\{p,\infty\}.
\]
All primes of $M$ split in $K$. The condition
$p\nmid d\varphi(d)$ concerns the ordinary CM projection.
There is no class number condition. In the present section
we can also enlarge $\Sigma$ by split primes.
Take $\Gamma_K$ the free pro-$p$ abelian quotient over $K$
unramified outside $p$, of rank two by class field theory,
$\Psi_K$ the projection and
$\mathscr R=\mathcal O[[\Gamma_K]]=\mathcal O[[X,Y]]$.
Use the cyclotomic and anticyclotomic factors, with
$[\gamma]=1+X$, $\gamma=1+p$, on the first, and $1+Y$ the
minus generator. Thus $Y=0$ is the cyclotomic projection.
Indeed complex conjugation splits the free module for odd
$p$, and the principal units at either split place surject
onto the cyclotomic group. The class number can affect the
map from the two local unit groups to the minus factor.

Write $\mathbf x=[\Psi]$ on the cyclotomic line and
$\mathbb T=T\otimes\mathscr R([\Psi_K]^{-1})$ over $K$.
Use the complexes
\[
 C_K=R\Gamma(G_{K,S},\mathbb T),\qquad
 P_z=R\Gamma(K_z,\mathbb T),\quad z=v,w,\qquad
 D_v=\operatorname{fib}(C_K\to P_v).
\]
At $Y=0$ the last complex becomes
\begin{equation}\label{eq:sumloc}
 \mathcal D(T)=\operatorname{fib}\left(
 C(T)\oplus C(T\delta)\xrightarrow{\ \operatorname{loc}
               +\operatorname{loc}\ } P(T)\right),
 \quad P(T)=R\Gamma(\mathbf Q_p,T\otimes\Lambda(\mathbf x^{-1})).
\end{equation}
The integral Shapiro isomorphism and the choice of
trivialization at $v$ give the commutative diagram
\[
\begin{tikzcd}[column sep=large]
 C_K\otimes^{\mathbf L}_{\mathscr R}\Lambda
   \arrow[r,"\operatorname{loc}_v"] \arrow[d,"\sim"'] &
 P_v\otimes^{\mathbf L}_{\mathscr R}\Lambda \arrow[d,"\sim"]\\
 C(T)\oplus C(T\delta)
   \arrow[r,"\operatorname{loc}+\operatorname{loc}"'] & P(T).
\end{tikzcd}
\]
Taking fibres gives \eqref{eq:sumloc}. At $w$ the second
localization has the opposite sign.

For an odd variable character $u$ with the indicated arithmetic
Frobenius convention write $\mathcal B(u)$ for the Bernoulli
pseudomeasure with only $p$ omitted. On a finite character
$\rho$ it takes the value $L^{(p)}(\rho,0)$. This denotes the
primitive tame character convention, with a variable and an
integral power of $\epsilon$ inserted by scalar change on
$\Gamma$. Equivalently, integrate $u$ against the negative
first Bernoulli distribution on units with arithmetic indexing.
One can use \cite[Definition 6.1]{Wi} with the exact tame
conductor, removing extra Euler factors as necessary.
For any such variable character put
\[
  E_\Sigma(u)=
   \prod_{\substack{\ell\in\Sigma\\u\ {\rm unramified\ at}\ \ell}}
                     (1-u(\mathrm{Fr}_\ell)).
\]
The product here is on rational primes. For $u$ write $u_o,u_e$
for the odd and even members of $\{u,u\delta\}$. Set
\begin{equation}\label{eq:fourD}
 \begin{split}
   u_i&=t_i\epsilon^{-1}\mathbf x^{-1},\\
   \mathcal A_S&=\prod_{i=1,2}
       \mathcal B((u_i)_o)\,
       \mathcal B((u_i)_e^{-1}\epsilon^{-1})\,
       E_\Sigma(u_i) E_\Sigma(u_i\delta).
 \end{split}
\end{equation}
In particular the inverse in the second Bernoulli factor
inverts the variable too.

\begin{theorem}\label{th:charfibre}
The fibre \eqref{eq:sumloc} is acyclic over
$A=\Lambda_{(\varpi)}$. Over the fraction field of $\mathscr R$
both $C_K$ and $P_v$ have just degree one of dimension two.
In generators of their integral inverse determinants let
$\Delta_{\rm loc}$ be the determinant of the localization in degree one.
It is regular at the generic point of $Y=0$. There
\begin{equation}\label{eq:charord}
 \Delta_{\rm loc}(X,0),\ \mathcal A_S\in A^\times,\qquad
 \operatorname{ord}_X\overline{\Delta_{\rm loc}(X,0)}
    =\operatorname{ord}_X\overline{\mathcal A_S}.
\end{equation}
One can choose a lattice for which $C_K$ has a two-term
finite free model in degrees one and two. With this choice
the inverse determinant vector of $C_K$ pairs integrally
with wedges of integral linear functionals on $H^1(C_K)$.
No residual extension class or local distinctness condition
enters \eqref{eq:charord}.
\end{theorem}

\begin{proof}
First take one character $t$ from \eqref{eq:chars2} and denote
the two coefficients including variable by
$\mathfrak t_o,\mathfrak t_e$, ordered by parity. The even
complex is acyclic over $A$ by \cite[Theorem 7.4(i) and
Definition 6.1]{Wi}. Its inverse determinant in the generic
acyclic trivialization is generated by
\[
        \mathcal B(\mathfrak t_e\epsilon^{-1})\,
        E_\Sigma(\mathfrak t_e\epsilon^{-1}).
\]
Indeed for the real cyclotomic tower the even element $c$
vanishes, and Theorem 7.4(ii) gives the $L$-element. In
Definition 6.1 geometric Frobenius at $a$ has image $[a]^{-1}$
in principal notation and is multiplied by the arithmetic
value of the constant character divided by $\epsilon$.
This explains both the direction of the variable and the
Euler polynomials.

Take the fibre of the odd localization alone. It sits in a
triangle with compactly supported global cohomology as first
term and the sum of the remaining finite local complexes
as third term, by the definition of compact support. The
Tate term at infinity vanishes for odd $p$. By Poitou--Tate
the first term is the derived $\Lambda$-linear dual shifted
by $-3$ of the global complex for
$\mathfrak t_o^{-1}\epsilon$. This is the compact-coefficient
version, or follows by reducing the cup and trace pairing
on perfect models modulo the maximal ideal and using finite
Poitou--Tate and derived Nakayama. The dual variable is
already inverted. The dual and the shift cancel the two
changes of determinant exponent. Thus this term too is
acyclic over $A$, with inverse determinant generated by
\[
       \mathcal B(\mathfrak t_o^{-1})\,
       E_\Sigma(\mathfrak t_o^{-1}).
\]
Use inversion of the principal group ring in the even formula.

At a prime $\ell\in\Sigma$ where $t_o$ is ramified, inertia
cohomology is zero. In fact the finite inertial character
has order prime to $p$, so averaging over the kernel of
the tame pro-$p$ quotient kills invariants and higher
cohomology. At an unramified prime inertia has degree-zero
coefficient $\mathfrak t_o$ and degree-one coefficient
$\mathfrak t_o(-1)$. The Frobenius complexes are acyclic
over $A$, since each polynomial reduces at a nonconstant
principal group element. Their joint inverse determinant
in the full local complex is generated by
\[
       \frac{1-\ell^{-1}\mathfrak t_o(\mathrm{Fr}_\ell)}
            {1-\mathfrak t_o(\mathrm{Fr}_\ell)} .
\]
The denominator cancels the Euler factor for the even
dual up to a group unit. The fibre of the odd localization
maps to the fibre on the sum with quotient the even global
complex, regardless of the map on this second summand.
Multiplying the three formulas gives precisely the factor
of \eqref{eq:fourD} indexed by $t$. Each such factor is
a unit over $A$. We have used integral units over $\Lambda$
in the displayed generator comparisons, so that reduction
also controls the order at $X=0$.

All cochains here are perfect with derived base change, by
the finite cohomological dimension and finite residual
models as in Theorem~\ref{th:forward}. The same argument
works over the two-variable ring and for the local terms.
The reduction of \eqref{eq:sumloc} over $\mathbf k[[X]]$
is an extension in the derived category of the two reduced
character fibres. Both become acyclic over $\mathbf k((X))$.
Hence \eqref{eq:sumloc} is acyclic over $A$ by Nakayama.
An acyclic finite free complex there splits, so its
determinant trivialization reduces to the acyclic one.
Over $\mathbf k[[X]]$ the triangle multiplies the two
determinant lattices in that trivialization. This proves
the asserted order for the specialized inverse determinant.

For the ranks, on the cyclotomic line the global result
follows by Shapiro and the rank-one, degree-two torsion
statements of Kato for $g$ and the primitive quadratic twist
with all the deletions. For the local complexes at $v,w$,
the variable scalar on principal inertia of infinite image
avoids the finitely many eigenvalues, also for the dual
Tate twist. Thus generically $H^0,H^2$ vanish by local
duality and $H^1$ has dimension two. One can first specialize
at a sufficiently ramified character to see this in a
perfect model. Cancel unit entries over $\mathscr R_{(Y)}$.
For $C_K,P_v,P_w$ only free terms of rank two in degree one
remain. In particular exterior vectors specialize there and
the inverse determinant of $D_v$ is represented by $\Delta_{\rm loc}$,
since localization now occurs in degrees one and two of
the fibre. The base change of the integral inverse
determinants themselves is over all of $\Lambda$. Thus
the determinant just computed on the line agrees up to
$\Lambda^\times$ with $\Delta_{\rm loc}(X,0)$. This proves
\eqref{eq:charord}.

For the last assertion choose the oriented lattice of the
forward calculation with odd submodule and nonsplit residual
extension. It has no global invariants over $\mathbf Q$.
Both characters before restriction are unramified at $d$,
so neither can be $\delta$. A $G_K$-invariant would give
a trivial or $\delta$ subcharacter by the index-two action,
which is impossible. The minimal free model over $\mathscr R$
therefore starts in degree one. Degree two is the last term.
At every height-one DVR, Smith form multiplies the wedge of
a kernel basis by the product of the nonzero invariant
factors of the differential to give the inverse determinant
vector. Evaluation on any two integral functionals is integral
there. Normality proves the assertion. In particular no
integral freeness of the two-variable cohomology is required.
\end{proof}

\begin{corollary}\label{cor:charval}
For all characters $\psi$ of $\Gamma$ of sufficiently high
$p$-power order, with $x=\psi(\gamma)-1$, the values in
\eqref{eq:charord} are finite, nonzero and of the same
$p$-adic valuation.
\end{corollary}
\begin{proof}
For a bounded series over the finite coefficient DVR divide
out its common uniformizer power. In the remaining series
at $x$ the term at the first unit coefficient uniquely
dominates when $v_p(x)$ is sufficiently small and positive.
Apply this to numerators and denominators in $A^\times$.
The common powers cancel and the valuation is the signed
residual order times $v_p(x)$.
\end{proof}

\begin{corollary}\label{cor:twoval}
Let $U,U'$ denote the supported coordinates of $g$ and its
primitive twist by $\delta$ on the given branch. Suppose at
one sufficiently deep $x$ as above there are nonzero scalars
$M_0,E_0,C_0,I_0,R_0$ and a scalar $B_0$ of norm at most one,
with
\begin{align*}
 |M_0 U(x)U'(x)|&=|E_0 C_0 I_0|,\\
 |M_0 R_0|&=|\Delta_{\rm loc}(x,0) B_0 C_0 I_0|,\qquad
 |E_0 R_0|=|\mathcal A_S(x)|.
\end{align*}
Then both $U$ and $U'$ are units.
\end{corollary}
\begin{proof}
Elimination gives
$|E_0 R_0|=|\Delta_{\rm loc}(x,0)|\,|B_0|\,|U(x)|\,|U'(x)|$.
By Corollary~\ref{cor:charval} the last three factors have
product one. The good forward assertion of
Section~\ref{sec:openred} applies to both forms, since
$\delta$ is unramified at $p$. Each factor has norm at most
one, hence one. A power series in $\Lambda$ having such a
value in the open disc has unit constant coefficient.
\end{proof}

\section{The cyclotomic restriction at split auxiliary conductor}
\label{sec:Katzratio}

Continue with the field and notation of
Section~\ref{sec:charfibre}. Write $\mathbb N$ for the
\emph{ideal} norm, hence for $\epsilon|_{G_K}$ on the Galois
side. The adelic absolute value used in \cite[\S1]{Kriz}
takes the value $\mathbb N^{-1}$ on finite uniformizers.
Choose the CM type giving $w$ at $p$ and $\operatorname{Im}
\sqrt{-d}>0$. Our ideal convention on principal ideals for
indices $(a_1,a_2)$ is $z^{-a_1}\bar z^{-a_2}$, with the
finite character omitted. Thus in Gross's notation the type
is $(a_1+a_2,-a_2)$. The norm of scalars in the following
statements is $p$-adic.

Let $f$ be supported on split primes different from $p$,
and take a primitive character $\zeta$ of conductor $f$,
including $f=1$. On the component with this tame character
composed with the ideal norm use the standard measure
$\mathcal K_f$ of \cite[Theorem 5.1, (5.6a)]{HT}, at conductor
$f\mathcal O_K$, with $\sqrt{-d}/2$ as polarization parameter.
For the two periods use the same elliptic curve
$\mathbf C/\mathcal O_K$ and good differential for every $f$,
relative to $dz$ and the formal multiplicative differential
as in \cite[(4.4a,b)]{HT}. Use arithmetic ideal values.
For a Hecke character $\nu$ of exact tame conductor
$f\mathcal O_K$ unramified at $p$, with $a_2\le0$ and
$a_1+a_2>0$, this gives
\begin{equation}\label{eq:KatzHT}
 \begin{aligned}
 \mathcal K_f(\nu)&=
 (-1)^{a_1+a_2}(a_1-1)!
 \left(\frac{2\pi}{\sqrt d}\right)^{-a_2}
 \left(\frac{\Omega_p}{\Omega_\infty}\right)^{a_1-a_2}
 (1-\nu(v))(1-\check\nu(v)) L(0,\nu),\\
 \check\nu(\mathfrak a)&=\frac{1}{\nu(\bar{\mathfrak a})
                                      \mathbb N\mathfrak a}.
 \end{aligned}
\end{equation}
Only period-normalized quantities are transported into the
$p$-adic field. Indeed the split conductor has complementary
halves of the same exponents and no nonsplit part. The
polarization has trivial ideal since $\sqrt{-d}$ generates
the different, and the only units are $\{\pm1\}$.
In (5.6a) take $m_0=a_1+a_2$, $d_\sigma=-a_2$ and
$\operatorname{Im}(\sqrt{-d}/2)=\sqrt d/2$. The local term
for an unramified character is one and the deleted Euler
polynomials at primes of $f$ are one by ramification.
This is an integral measure over the completed unramified
integers, allowing a finite extension for our characters.
These are the hypotheses of that formula for a split odd
prime, in particular also for three.

Put $\mathcal K_{f,S}$ equal to this measure evaluated with
the additional factors
\[
           \prod_{\mathfrak l\mid\Sigma,\ \mathfrak l\nmid f}
                        (1-\nu(\mathfrak l)).
\]
Here the prime ideals of $K$ occur once. Only characters
unramified away from $fp$ occur in this notation.

\begin{lemma}\label{lem:Katzratio}
On the cyclotomic line let $u$ on $\mathbf Q$ have tame
prime-to-$p$ part $\zeta$ of conductor $f$ and let its
remaining factors be any fixed Teichm\"uller power, integral
power of $\epsilon$, and $\mathbf x^{-1}$. Assume that all
primes of $f$ are in $\Sigma$. For every sufficiently
ramified $\psi$ of $\Gamma$, at $x=\psi(\gamma)-1$,
\begin{equation}\label{eq:Katzgross}
 |\mathcal K_{f,S}(u|_{G_K})(x)|
 =
 |\mathcal B(u_o)\mathcal B(u_e^{-1}\epsilon^{-1})
                       E_\Sigma(u)E_\Sigma(u\delta)(x)|.
\end{equation}
On the right evaluation applies to the entire product.
Both sides are nonzero. In particular the product for
$u_1,u_2$ of \eqref{eq:fourD} has norm $|\mathcal A_S(x)|$.
\end{lemma}

\begin{proof}
First omit the extra factors and consider finite characters
$\eta$ over $\mathbf Q$ of tame conductor $f$ and high
$p$-power conductor, with the prescribed prime-to-$p$ part
$\zeta$. The characters $\eta_e,\eta_o$ are obtained by
possibly multiplying by $\delta$. Their restrictions to $K$
coincide. For $f=1$ use
\cite[Theorem 2.3, (2.4), Corollary 3.9]{Gross}.
The Gross measure and \eqref{eq:KatzHT} agree at conductor
one. Indeed the interpolation at every crystalline point
in the displayed cone is identical, including the factor
$w_K/2=1$ and the trivial local term. For the cyclotomic
component it suffices to compare with the critical points
specified below. The normalization (2.4) multiplies the
measure by $8/w_K$, a unit.

We give the comparison at $f>1$ explicitly because the
cyclotomic theorem for conductor one alone does not
suffice. Use \cite[Theorems 27 and 28]{Kriz}, in particular
the extension to split auxiliary conductor in Theorem 28.
Write $P_f(\nu)=L_p(\nu,0)$ in that reference at auxiliary
conductor $f\mathcal O_K$. For a character $\nu_0$ of
conductor one away from $p$ in the family below put
$\nu_f=\nu_0(\zeta\circ\mathbb N)$. We have the analytic
cross product identity
\begin{equation}\label{eq:crossK}
          \mathcal K_f(\nu_f) P_1(\nu_0)
              =\mathcal K_1(\nu_0) P_f(\nu_f).
\end{equation}
Indeed use the stated interpolation of Theorem 27 only
in the ratio of two characters with the \emph{same}
infinite type and the same periods, at $p$-unramified
points. Its two Euler polynomials are those of
\eqref{eq:KatzHT}, since the dual there uses the adelic
absolute value. The tame conductor is exact on both sides,
so every extra polynomial in the interpolation at a prime
of that conductor is one. The two local terms at $p$
are one. All constants and period powers in that theorem
cancel across the two conductors, leaving exactly the
same cross product as in \eqref{eq:KatzHT}. Thus no
identification of the period symbol defined relative to
$2\pi i\,dz$ in \cite[\S3.4]{Kriz} with one defined relative
to $dz$ is involved. For the $f=1$ comparison with Gross
itself use $dz$ throughout.

Here are the family and the density argument for both
comparisons. Let $\theta$ vary on the rank-one free pro-$p$
quotient unramified outside $w$, on which arithmetic ideal
values at crystalline weights come from a character
$\Theta$ with principal values $z^m$. Take
$\nu_0=\theta^c(\sigma|_{G_K})^{-1}$ for variable cyclotomic
$\sigma$ in the component of $\eta^{-1}\zeta$. The arguments
give analytic maps on open discs by the universal characters.
Take positive $m$ divisible by $p-1$ and sufficiently divisible
by $p$ to extend the $m$-power on the local principal units to
the free quotient. Explicitly those units have open image
by class field theory. If a generator maps to the $r$-th
power of the chosen generator, assign the latter the
corresponding principal power $(1+p)^{m/r}$ using the
generator $1+p$ and geometric reciprocity on units.
The resulting arithmetic ideal character has the indicated
principal values by reciprocity, and no finite ramification.
For $\sigma=\epsilon^s$ in the fixed component take
$m>s>m/2$. The indices are $(s,s-m)$. Both characters
are in the cone of \eqref{eq:KatzHT}. One can take $m$
tending $p$-adically to zero and arbitrarily large as an
integer and $s$ in the interval tending to any prescribed
$p$-adic integer in the principal weight coordinate, imposing
the fixed congruence modulo $p-1$ separately. Take
successive congruences modulo $p^n$ and $m$ of size
larger than $4(p-1)p^n$. By continuity the two comparisons
hold at $\theta=1$ for all these algebraic principal weights,
then on the whole cyclotomic disc by the one-variable
identity principle. This argument uses analyticity, without
a boundedness requirement on $P_f$. In particular it
covers the finite tests.

For $\eta_e$ the hypotheses of Theorem 28 hold since this is
an even character of $\operatorname{Gal}(K(\mu_{fp^\infty})
/\mathbf Q)$ of exact indicated auxiliary conductor on
restriction, which can ramify also at $d$ before restriction.
Take $s=0$ there. Its prefactor is a unit, since the local
Gauss sums of primitive characters at the split primes of
$f$ are units by the product formula with the inverse sum,
and $\sqrt{-d}$ is a unit at those primes. Thus
\begin{equation}\label{eq:Kriznorm}
 |P_f(\eta|_{G_K})|
       =|L_p(0,\eta_o\omega)L_p(1,\eta_e^{-1})|
       =|\mathcal B(\eta_o)\mathcal B(\eta_e^{-1}\epsilon^{-1})|.
\end{equation}
Here in the last equality use
\cite[Theorem 2.1 and (2.2)]{Gross}. Namely the Bernoulli
measure with odd argument is integration against the
Kubota--Leopoldt pseudomeasure with one extra norm power,
as is seen at finite arguments from $n=1$ in that theorem
and then by character determination after clearing a
denominator. This gives the stated value at one as well.
In the same way \eqref{eq:Kriznorm} at $f=1$ agrees in norm
with the Gross formula for $\mathcal K_1$ just established.
Use $\eta/\zeta$ for this reference, adjusting parity by
$\delta$ independently. Both reference factors are nonzero
for sufficiently high conductor. Indeed every Bernoulli
factor here is nonzero as a fraction of bounded series and
a unit at $(\varpi)$, by the even cases of
\cite[Theorem 7.4]{Wi} with suitable variable substitution,
as in Section~\ref{sec:charfibre}. Additional Euler
polynomials are nonzero there too. Consequently
\eqref{eq:crossK} transfers \eqref{eq:Kriznorm} to
$\mathcal K_f$ at the finite tests.

The extra Euler product for restriction is
$E_\Sigma(u) E_\Sigma(u\delta)$, by splitting at the
primes of $M$ and the single unramified character at $d$.
Finally pass from finite tests to $u$ as stated. On each
fixed component the Katz restriction is a bounded series
over a complete DVR by (5.6a), and the other side is a
fraction of bounded series. For a nonzero such fraction
the valuation at any argument with sufficiently small
positive valuation $r$ is of the form $a+br$ by the
first-coefficient comparison of Corollary~\ref{cor:charval}.
The finite tests give equality of both coefficients, since
they supply infinitely many distinct $r$ tending to zero.
Inserting the fixed integral power and inverting the principal
variable replaces $\psi(\gamma)$ by
$\gamma^j\psi(\gamma)^{-1}$ for some $j\in\mathbf Z$,
whose distance from one is unchanged for all large orders.
This proves the claim.
\end{proof}

\section{An integral comparison in the theta variable}
\label{sec:rankA}

We use two results of the ordinary CM calculation
\cite[(53.6), Corollaries 53.3 and 41.3]{Comp}, and the integral tame trace
\cite[Lemma~56.3]{Comp}. We recall only the inputs used in the present residual case.

Take the setup of Section~\ref{sec:charfibre}, with
$\Sigma$ the primes of $dM$. Use the coordinates of the
CM projection calculation. A character of $\Gamma_K$
is written
\[
       x_K=\theta^{-1}(\xi|_{G_K}),\qquad
       \xi(\gamma)=(1+X)(1+Y)^{r_0},\qquad
       \theta(u_w)=(1+Y)^{2r_0}.
\]
Here $\theta$ factors through the rank-one free quotient
unramified outside $w$, with the image of the inverse minus
generator as generator, and $u_w$ is the image of $1+p$
by geometric local reciprocity. Here $r_0$ is the local exponent of Part I, distinct from
the shift $r_{\rm res}$ of Section~\ref{sec:fixed}. It is nonzero and need not be a
unit. Indeed principal units at $v$ map isomorphically to
the cyclotomic quotient, so quotienting by their image gives
the free rank-one quotient at $w$. The two unit images
are conjugate and both project to $\gamma$ on the plus
side. Writing the image at $v$ as the plus generator times
the $r_0$-th power of the minus generator gives the formulas.
Set
\[
  \rho_\theta=\theta|_{\text{principal units at }w},\quad
  \kappa_1=\epsilon\rho_\theta,\quad
  \kappa_2=\epsilon^k,\quad
  \sigma=\epsilon\omega^b\xi .
\]
Use the identity on principal units for the cyclotomic
character, and extend $\rho_\theta$ trivially on the tame
units. In weights, $\epsilon$ is the identity character of
$\mathbf Z_p^\times$.

The crystalline theta members have $\rho_\theta=\epsilon^m$
for $m>0$ divisible by $p-1$, with unramified ideal character
$\Theta$ of principal values $z^m$ as in
Section~\ref{sec:Katzratio}. Write $h^\circ=h_m^\circ$
for the new theta series of weight $m+1$, level $d$ and
character $\delta$, and $h$ for its ordinary stabilization.
Its roots are
\[
  A=\Theta(v),\quad B=\Theta(w)=p^m/A,\qquad
  S_m=(1-B/A)(1-B/(pA)),
\]
with $A$ a unit. We use the unnormalized Petersson integral
on the effective group $\Gamma_1(d)$, conjugate linear
in the first slot. The normalized ordinary CM family gives
a generic idempotent $e_h$ in the cuspidal ordinary Hecke
algebra after extension to $\mathcal O[[Y]]$ and passage
to its fraction field. Let $L=L(Y)$ be a nonzero integral
series clearing its coordinates. This idempotent is regular
near zero. For every integral linear functional $a$ on this
cuspidal algebra over the weight ring one has
\begin{equation}\label{eq:HC}
 H(0)\ne0,\qquad |H(0)a(e_h)(0)|\le 1,\qquad
 \frac{H(Y)}{S_m\langle h^\circ,h^\circ\rangle_d}
  =\frac{w_K}{2d_K}\frac{(2\pi)^{2m}}{d^{m/2}}
       \left(\frac{\Omega_p}{\Omega_\infty}\right)^{2m},
\end{equation}
where the last equality is at the crystalline points with
$m\ge4$ in the period convention of \eqref{eq:KatzHT},
$w_K=2$, $d_K=\varphi(d)/2$. The multiplier $H$ is a bounded
integral series. In particular both $d_K$ and $2$ are units
here. The estimate applies coefficientwise to an extra
power series variable. This is the weight-one estimate of
\cite[Proposition~53.2]{Comp} for $p$ odd, split, $d>4$, $p\nmid d\varphi(d)$,
on the nontrivial weight-minus-two component $-1$.
It has no hypotheses on $g$ or its residual image.

For the two-variable Euler polynomial write
\begin{equation}\label{eq:Esig}
 E=\prod_{\mathfrak l\mid\Sigma}
 \det\left(1-\frac{\Phi_{\mathfrak l}
          [\Psi_K(\Phi_{\mathfrak l})]^{-1}}{\mathbb N\mathfrak l}
          \ \middle|\ (T_{I_{\mathfrak l}})_{\rm tf}
                                      \otimes\mathscr R\right)
\end{equation}
with arithmetic Frobenius and torsion-free coinvariants.

Let $G$ be the ordinary stabilization of $g$.
Denote by $\mathcal P_g$ the normalized Rankin projection
with first family $h$, second form $G$, character $\sigma$,
and common tame level $N_0=dM$, as in
\cite[Definitions 2.7--2.8]{Loe}. We give its construction
below. It is enough to specify the product $L\mathcal P_g$.

\begin{theorem}\label{th:rankA}
The series $L\mathcal P_g$ is bounded integral and interpolates
$L\,I(h,G,\sigma)$ at the crystalline theta weights $m\ge4$,
$L(Y)\ne0$, with $\sigma=\epsilon^j\chi$, $k\le j\le m$,
$\chi$ of finite $p$-power modulus. Here the character is on
the chosen component. The fraction $\mathcal P_g$ is regular
near $Y=0$ on the open bidisc. On $Y=0$, $H E\mathcal P_g$
is integral and for all sufficiently deep characters $\psi$
of $\Gamma$, at $x=\psi(\gamma)-1$,
\begin{equation}\label{eq:rankAnorm}
       |E(x,0)H(0)\mathcal P_g(x,0)|=|\mathcal A_S(x)|\ne0 .
\end{equation}
The tame nebentype may have a $p$-part.
\end{theorem}

\subsection{Projection and the Eisenstein congruence}

Let $E_{\xi_1,\xi_2}$ be the holomorphic Eisenstein series of
weight $k$ with positive coefficients at $n$ given by
$\sum_{uv=n}\xi_1(u)\xi_2(v)v^{k-1}$. Its character has the
required parity by \eqref{eq:chars2}. In the exceptional case
$k=2$, $\xi_1=\xi_2=1$, use the holomorphic combination
$E_2(z)-dE_2(dz)$ with first coefficient one, where $E_2$
has positive coefficients $\sum_{v\mid n}v$. This choice
leaves the $p$-recurrence unchanged. For a form $F$ write
$F^{[\Sigma]}$ for removal of all indices divisible by a
prime of $\Sigma$, including zero. This is a holomorphic
tame form at a sufficiently high level $N$ divisible by
$dM$ and supported on $\Sigma$, by the degeneracies
$1-V_\ell U_\ell$ after raising the level if necessary.
Use one such $N$ for both depleted inputs. The residual
traces and determinants at good primes give
\begin{equation}\label{eq:EFcong}
 [q^n]g^{[\Sigma]}\equiv
 [q^n]E_{\xi_1,\xi_2}^{[\Sigma]}\pmod\varpi
                      \qquad(p\nmid n).
\end{equation}
This uses the good recurrences, not congruence at any
bad prime.

For a tame level $R$ equal to $N_0$ or $N$, with input $F$,
use the expansion
\begin{equation}\label{eq:kernelRank}
 R^{\kappa_1+\kappa_2-2\sigma-2}F
 \sum_{\substack{n\ge1\\p\nmid n}}q^n
 \sum_{ab=n}a^{\sigma-\kappa_2}b^{\kappa_1-\sigma-1}
 \left(\zeta_R^a+(-1)^{\kappa_1-\kappa_2}\zeta_R^{-a}\right).
\end{equation}
Here exponents on units use character evaluation in additive
weight notation, $a,b$ in the summation are positive divisors,
and $\zeta_R$ corresponds to the positive complex exponential.
Apply the limit of $U_p^{n!}$ on expansions, take the integral
tame sum trace from $R$ to $d$, and evaluate the resulting
cuspidal Fourier functional at $e_h$. Denote this projection
by $\mathcal P_R(F)$. Take $F=G$ at $N_0$ and the two depleted
inputs at $N$. In the limit $G$ can be replaced by $g$ since
the subtracted $V_p$ term times the kernel vanishes under
one $U_p$. More generally after one $U_p$ only prime-to-$p$
indices of the second form contribute. Thus \eqref{eq:EFcong}
gives a coefficientwise congruence before trace and projection.

We justify that the limit and the divided difference of the
two depleted limits belong to the integral cuspidal Fourier
module. Use a finite coefficient DVR containing all the
fixed coefficients and roots of unity. The coefficients of
\eqref{eq:kernelRank} are integral power series. Compactness
gives a simultaneous coefficientwise convergent subsequence
of the iterates for the topology of the maximal ideal.
For the cuspidal input at every interpolation point in
Theorem~\ref{th:rankA}, the kernel is the holomorphic part
of a nearly holomorphic form of degree at most
$\min(m-j,j-k)$ by \cite[Lemma 2.6]{Loe}. Its product with
the input is cuspidal. Subtract successive positive
Maass--Shimura raises of the top degree terms to obtain
the holomorphic projection. No weight denominator vanishes
since the lowest weight is at least $k+1$. On the
holomorphic parts each positive raise contributes
$(q\,d/dq)^i F_i$ with $i>0$ and $F_i$ holomorphic of
lower weight with bounded $p$-denominators at the fixed
point. Indeed use algebraic Fourier bases at those finite
levels and the injectivity of the holomorphic-part map
from the polynomial transformation law. Finitely many
coefficients then solve for the decomposition. These
positive raises are killed in the limit by the factors
$p^{i n!}$. The holomorphic term gives the ordinary
projection. Its $p$-character is trivial, so it descends to
Iwahori level since higher newvectors with that character
have $U_p$ eigenvalue zero and $U_p$ lowers old translation
exponents.

For the Eisenstein input it suffices to work in the dense subrange
\begin{equation}\label{eq:rangeRank}
       \sigma=\epsilon^s,\qquad m>s>k,\qquad
       2s>m+2k+2,\qquad s\equiv1+b\bmod(p-1).
\end{equation}
We can and do take $m$ divisible by $4(p-1)$ and by the
index of the principal units in the free quotient.
The kernel is now the $p$-depletion of the $(m-s)$-fold
Maass--Shimura raise of the Eisenstein series of weight
$2s-m+1-k>2$ and label $1/R$ in
\cite[Definition 4.2.1]{LLZRS}. Its holomorphic part follows
by differentiating the divisor sum there, or by expanding
the defining lattice series in the second integer. We give
the formula below. Depletion is a linear combination of
translations and changes of level. In particular the
degree-zero term in $1/y$ has constant Fourier coefficient
zero at every cusp, since the number of raises is positive.
Multiplication by any of our holomorphic inputs preserves
this property. In the decomposition just used, still valid
for forms of moderate growth, the positive raises have the
same vanishing. The holomorphic projection is therefore
cuspidal. Its pairings with cusp forms equal those of the
original nearly holomorphic product by adjunction. The
cuspidal slot supplies the decay at every cusp.
The ordinary limit argument applies unchanged.

For more detail on passing from these specializations to
integral families, use the ordinary cuspidal Fourier duality
of \cite[Corollary~41.3]{Comp} at tame level $R\ge5$ and component $-1$.
Select finitely many Fourier coordinate functionals forming
a basis of the dual of the free module by Nakayama.
Reconstruct a vector using these coefficients of the limit.
At the points \eqref{eq:rangeRank} its expansion agrees
in every coefficient by ordinary control. This proves
equality over the power series ring. Indeed use the
independent coordinates $\theta,\xi$. The pairs of powers
on the indicated congruence classes are determining since
one can prescribe the integral exponent of the generator
of $\Gamma_w$ and $s$ to any given $p$-adic precision,
taking $m$ arbitrarily large in a compatible progression
and $s$ in the indicated growing interval. If the factor
$4(p-1)$ is imposed on $m$ it is prime to $p$.
The resulting sets of exponents contain a product of
accumulating sets in their closure. Use continuity and
the identity principle successively. The same reconstruction
applies to the difference divided by $\varpi$, since its
coefficients are integral after the first iterate and
classical membership can be checked over the field.
This proves independence of the subsequence and membership
also for the divided difference. At each classical point
for the cuspidal input the expansion recovers the ordinary
projection as claimed.

The unnormalized tame trace is integral on these families
by Lemma~56.3 of \cite{Comp}, since $d\mid R$
and $p\nmid R$. Evaluation at $L e_h$ gives bounded integral
series, with the specified classical interpolation for
$L\mathcal P_g=L\mathcal P_{N_0}(G)$. The coefficient
conjugate of $h^\circ$ is itself and the ordinary root
is unchanged in the functional of \cite[Definition 2.7]{Loe}
since $\delta(p)=1$. This functional kills the complementary
slopes. Regularity at the central line follows from that
of $e_h$ in \eqref{eq:HC}. Applying the estimate there to
the divided difference gives the congruence of \emph{series}
\begin{equation}\label{eq:HEcong}
       H(0)\mathcal P_N(g^{[\Sigma]})(X,0)
       \equiv H(0)\mathcal P_N(E_{\xi_1,\xi_2}^{[\Sigma]})(X,0)
                                                   \pmod\varpi .
\end{equation}
Both series are integral. The tame sum trace need not be
an average over a group of unit order. No such average
was used on integral families.

\subsection{The four stabilization factors}

Work at \eqref{eq:rangeRank} and set $l=m+1-k$, $t=m-s>0$.
Write $T_R$ temporarily for the nearly holomorphic series
\[
  E^{(l)}_{1/R}(z,-t)
   =\frac{\Gamma(l-t)\pi^{t}}{(-2\pi i)^l}
           y^{-t}\sum_{c,e\in\mathbf Z}
          (cz+e+1/R)^{-l}|cz+e+1/R|^{2t}.
\]
The convergence condition $l-2t>2$ holds. By
\cite[Proposition 4.2.2]{LLZRS} it is the $t$-fold raise from
weight $l-2t$. In the defining series there, at parameter zero,
sum over $e$ for $c>0$ by the Fourier expansion of the
derivative of the cotangent. This gives
$\sum_{a,c>0}a^{l-2t-1}\zeta_R^a q^{ac}$, plus the
corresponding $c<0$ sum with sign $(-1)^l$ and inverse root.
After applying $(q\,d/dq)^t$ the positive coefficients of the
holomorphic part are exactly those of the kernel in
\eqref{eq:kernelRank} without the condition $p\nmid n$.
Its constant coefficient is zero.

Let $\chi_F$ be the tame character of the unramified-at-$p$
second input $F$ in this calculation, equal to $g$ or to
one of the two depleted inputs. In the pairing with the
theta series we need only the tame diamond component
$\chi_T=\delta\chi_F^{-1}$ of $T_R$. Indeed the other
components vanish after the sum trace and the projection.
This is a characteristic-zero calculation. Write $T_*$ for
the holomorphic part of this component and write $U,V$ for
the coefficient operators $a_n\mapsto a_{pn}$ and
$F(q)\mapsto F(q^p)$ respectively. Since diamond $p$ takes
the label $1/R$ to $p/R$, the divisor sum gives
\[
 \begin{aligned}
  UT_*&=a_T T_*-b_T VT_*,
         &\{\alpha_T,\beta_T\}
                &=\{\chi_T(p)p^{s-k},p^{m-s}\},\\
  UF&=a_F F-b_F VF,
         &\{\alpha_F,\beta_F\}
                &=\text{the two roots of $F$ at $p$}.
 \end{aligned}
\]
In each row $a$ is the sum and $b$ the product of the roots.
For the first recurrence, partition $ab=pn$ by $p\mid a$
or $p\mid b$ and subtract their intersection.
For the second use the classical recurrence. Tame
degeneracies commute with it. In the Eisenstein case the
roots are $\xi_1(p),\xi_2(p)p^{k-1}$. In particular
$b_F b_T=p^{m-1}=AB/p$.

Write $\lambda$ for ordinary projection followed by tame
trace and coefficient on the normalized theta stabilization.
On the expansions in this calculation
$\lambda(UZ)=A\lambda(Z)$ and $\lambda(VZ)=A^{-1}\lambda(Z)$.
Indeed one can use the holomorphic parts throughout, by
the vanishing of positive raises under the ordinary limit
proved above. Their $U,V$ translates have the same
description by the finite changes of level at $p$.
Set
\[
  H_1=\lambda(FT_*),\quad Q_1=\lambda((VF)T_*),\quad
  R_1=\lambda(FVT_*).
\]
The rule $U((VC)D)=C\,UD$ gives
\[
       A Q_1=a_T H_1-b_T R_1,\qquad
       A R_1=a_F H_1-b_F Q_1,\qquad
       A\lambda(FV^2T_*)=a_F R_1-b_F A^{-1}H_1 .
\]
Thus, putting $T_*^\flat=(1-VU)T_*$, one obtains
\begin{equation}\label{eq:pstab}
 \lambda(FT_*^\flat)=
  \frac{\prod_{x'\in\{\alpha_F,\beta_F\}}
         (1-p^{s-1}/(A x'))(1-B x' p^{-s})}{1-B/(pA)}\ H_1.
\end{equation}
First substitute
$R_1=(A a_F-b_F a_T)H_1/(A^2-b_F b_T)$.
The numerator after clearing $1-b_F b_T/A^2$ is
$\prod_{x',y'}(1-x'y'/A)$ over the two root multisets.
Use $\delta(p)=1$ and
$\alpha_F\beta_F=\chi_F(p)p^{k-1}$ to obtain the display.
All identities are linear in $H_1$ and require no nonzero
pairing hypothesis.

For $H_1$ the product comes from tame level. At level $d$
the ordinary coefficient of the old vector $h^\circ$ in
$h=h^\circ-B Vh^\circ$ is $(1-B/A)^{-1}$ by decomposing
along $h^\circ-A Vh^\circ$. The original tame coefficient
is the Petersson pairing with $h^\circ$ divided by its
norm squared, since the tame trace is adjoint to inclusion
and $h^\circ$ is a newform of exact level $d$. The positive
raises pair to zero, so Kato's Proposition 7.1 applies to
this pairing with the full $T_R$, undoing the temporary
diamond projection. With first weight $m+1$, second $k$,
Eisenstein weight $l$, and parameter $s$, it gives
\[
 \frac{\Gamma(l-t)\pi^t}{(-2\pi i)^l}\,
       R^{l-2t}(4\pi)^{-s}\Gamma(s)\,D_R(h^\circ,F,s)
\]
for the pairing, where $D_R$ is the series of
\cite[\S7.2]{Ka}. Both inputs are nonzero Hecke eigenforms
outside $R$. The second may be holomorphic Eisenstein by
the actual hypothesis of Proposition 7.1. For the
exceptional weight two input the auxiliary level already
contains $d$. The pairing in Kato uses the effective
$\Gamma_1(R)$ integral with the first slot conjugated.
The theta coefficients are real by conjugation of ideals.

The power of $R$ cancels the prefactor in
\eqref{eq:kernelRank}. Consequently with $E_p(F)$ the
numerator in \eqref{eq:pstab},
\begin{equation}\label{eq:rankClass}
 \mathcal P_R(F)=
 \frac{E_p(F)}{S_m}
 \frac{(s-1)!(s-k)!\, i^{m+1-k}}
      {\pi^{2s+1-k}2^{2s+m+1-k}
                   \langle h^\circ,h^\circ\rangle_d}\,
                       D_R(h^\circ,F,s).
\end{equation}
This calculation has not applied a cuspidal interpolation
theorem to an Eisenstein input.

\subsection{Tame factors and period comparison}

For $F=g$, at a prime of $M$ the theta representation is
unramified, and the coefficients of $g$ at powers of the
prime are geometric, including the possibility that the
root is zero. At $d$ the roles are interchanged. Hence in
the series of \cite[\S7.2]{Ka} the bad-prime coefficient
sums are the primitive Euler factors. Explicitly, tensoring
an unramified parameter with a parameter of Euler degree
one gives the two unramified roots multiplied by the
degree-one root, by taking invariants. With degree zero
the factor is one. This agrees with the sum of products of
the local coefficients. The same assertion follows from
induction of $\Theta$, since at a split prime the two
characters give the two local factors, and at $d$ one
takes the ideal of residue degree one. Depletion replaces
all these local sums by one. At crystalline points
$\xi=\epsilon^{s-1}\omega^{-b}$, so that
\eqref{eq:Esig} is exactly the product of the inverse
Euler factors just described. Indeed the branch and the
factor $(\mathbb N\mathfrak l)^{-1}$ combine with
$\xi^{-1}$ to give $(\mathbb N\mathfrak l)^{-s}$, and
the remaining scalar is $\Theta(\mathfrak l)$.
Arithmetic coinvariants are dual to the geometric
invariants used for $g$. Thus by \eqref{eq:rankClass}
\begin{equation}\label{eq:grankdep}
      \mathcal P_N(g^{[\Sigma]})=E\,\mathcal P_g .
\end{equation}
This is an identity of fractions, proved after multiplying
by $L$ by the density of \eqref{eq:rangeRank}. This also
explains why a possibly nonunit tame factor must be
retained in the comparison.

For $i=1,2$ write $f_i$ for the conductor of $\xi_i$,
$j_i=(i-1)(k-1)$, and put
\[
          \nu_i=\theta^c\big(
          (\xi_i\epsilon^{j_i}\sigma^{-1})|_{G_K}\big).
\]
At the crystalline points these have ideal values
$\Theta^c(\xi_i\circ\mathbb N)\mathbb N^{j_i-s}$
in multiplicative notation, and indices
$(s-j_i,s-j_i-m)$. The first plus second index is
positive by \eqref{eq:rangeRank}. The identity of Euler
products, with both primes above each split prime deleted,
gives
\[
 D_N(h^\circ,E_{\xi_1,\xi_2}^{[\Sigma]},s)
             =\prod_{i=1,2} L^{(\Sigma)}(0,\nu_i).
\]
At a good prime the four roots are the pair of theta roots
times the two Eisenstein roots. This is the product of the
two induced factors by the definition of the theta series.
Conjugation of ideals interchanges $\Theta,\Theta^c$ without
changing the product. The equality holds first for the
Dirichlet series in absolute convergence and then by
continuation. The powers at bad primes have disappeared
by depletion. At $p$ the factors of \eqref{eq:KatzHT} are
\[
 (1-B\,\xi_i(p)p^{j_i-s})
       (1-A^{-1}\xi_i(p)^{-1}p^{s-j_i-1}).
\]
Their product is precisely $E_p(E_{\xi_1,\xi_2}^{[\Sigma]})$.

Combining \eqref{eq:HC}, \eqref{eq:rankClass} and
\eqref{eq:KatzHT} therefore gives
\begin{equation}\label{eq:KatzRank}
 H\,\mathcal P_N(E_{\xi_1,\xi_2}^{[\Sigma]})
     =J\prod_{i=1,2}\mathcal K_{f_i,S}(\nu_i),\qquad
 J=\frac{w_K}{2d_K}\,i^{m+1-k}\,2^{-m}
                       (\sqrt d)^{m-2s+k-1}
\end{equation}
at these points, with $i$ in the scalar the imaginary
unit. In detail the powers of the two periods are $2m$
on both sides. The two factorials are $(s-1)!,(s-k)!$.
The two signs in \eqref{eq:KatzHT} multiply to one.
Their archimedean factor is
$(2\pi/\sqrt d)^{2m-2s+k-1}$, giving exactly the scalar
shown. This keeps the class number cancellation already
performed in \eqref{eq:HC}.

On the chosen dense set $J$ is the specialization of an
integral power series unit. In fact $i^m=1$ and
$2^{-m}=\rho_\theta(2)^{-1}$, and the square-root power
is
\[
        (\sqrt d)^{k-1}\rho_\theta(d)^{1/2}\sigma(d)^{-1}
\]
using the square root of a principal group element and the
divisibility of $m$ by $2(p-1)$. Thus \eqref{eq:KatzRank}
is an analytic identity after clearing $L$, by the same
determining sets. At the central line one may cancel the
clearing series first as an identity of germs since $e_h$
is regular there. At $Y=0$ we have $\nu_i=u_i|_{G_K}$,
so Lemma~\ref{lem:Katzratio} gives the norm
$|\mathcal A_S(x)|$ for the Eisenstein side of
\eqref{eq:HEcong} at all sufficiently deep characters.
Its valuation tends to zero by
\eqref{eq:charord} and Corollary~\ref{cor:charval}.
In particular it is strictly less than $v_p(\varpi)$
for all sufficiently deep characters. By the integral
congruence \eqref{eq:HEcong} and \eqref{eq:grankdep}
the same norm holds for $H E\mathcal P_g$. This proves
Theorem~\ref{th:rankA}.
\hfill$\square$

\section{Local regulator comparison for an ordinary form}
\label{sec:mixed}

Use Sections~\ref{sec:charfibre} and~\ref{sec:rankA} throughout,
with $\Sigma$ exactly the primes of $dM$. Write
\[
 r=k-1,\quad \alpha=a_p(G),\quad \alpha\beta=p^r\chi_g(p),
 \qquad S_g=(1-\beta/\alpha)(1-\beta/(p\alpha)).
\]
The second factor is nonzero even for $r=1$ by purity.
Let $g'$ be the primitive twist by $\delta$.
Choose the oriented lattice $T$ of Theorem~\ref{th:charfibre},
and put $T_{\rm ar}=T\omega^b$. Thus $T_{\rm ar}$ is a
lattice in $V=V_1(g^*)(r)$. Transport the lattice to $g'$
by the quadratic twisting correspondence of
\cite[Lemma~64.2]{Comp}, using $T\delta$.
Here and below the results of \cite{Comp} concerning
individual good newforms will be used with $D=d$ and the
finite component $b$, with no translation of the principal
cyclotomic variable. We give the argument with these data
to avoid any requirement on the residual image in a
comparison sequence.

\subsection{The cyclotomic calculation}

Take algebraic primitive sign generators $\gamma^\pm$ for
$T_{\rm ar}(-r)$ on the two Betti lines. Such generators
can be chosen after finite extension by scaling on each
sign line. Write $\omega$ with a form subscript for its
normalized differential and set
\[
 C_B=[\gamma^+,\gamma^-]_W,\qquad
 [a,b']_W=\langle a,W_M b'\rangle_B,\qquad
 \operatorname{per}(\omega_{g^*})
    =(2\pi i)^r(P^+\gamma^+ +P^-\gamma^-).
\]
Use the cup product with the pure-power normalization and
the cohomological Fricke isogeny, as in
\cite[Lemma~64.1]{Comp}. The identification with
$V_1(g)^\vee$ sends $y$ to $x\mapsto\langle x,y\rangle$
with the Tate twist understood. On the crystalline space
take $e_\alpha$ to be the projection of the twisted
$\omega_{g^*}$ to the $\alpha^{-1}$ line, and choose any
nonzero $e_\beta$ in the $\beta^{-1}$ line. The first
projection is nonzero by the simple noncritical root
condition, as in \cite[Lemma~63.1]{Comp}.
Write $C_D=[e_\alpha,e_\beta]_{\rm dR}$ for the same
alternating pairing read on the crystalline determinant,
with the basis $\mathfrak t^{-r}e_r$ of the Tate target,
$\mathfrak t$ the crystalline period of the chosen roots.
Both $C_D$ and $C_B$ are nonzero.

In the coordinates of Section~\ref{sec:rankA} set
\[
   \kappa=\omega^b\xi,\quad \sigma=\epsilon\kappa,\quad
   x_K=\theta^{-1}\xi|_{G_K}.
\]
Write $\mathscr T$ for the open character disc of $\Gamma_w$, and $\Omega$ for the cyclotomic character component of finite part $\omega^b$. Thus $(\theta,\kappa)$ run over a product of open discs
$\mathscr T\times\Omega$, with respective weights
$\epsilon\rho_\theta$ for the theta family and $\kappa$
for the external variable before the shift by one.
In this calculation $\kappa$ denotes a character.
Use the full regulator on the local tower at $z=v,w$,
with argument $\omega^b x_K|_z$, and write
$\lambda_z,\mu_z$ for the $e_\alpha,e_\beta$ rows.
The local identifications at the two places are transported
by complex conjugation, using the same local roots of unity.
These are analytic rows on $H^1(P_z)$ with the full
unramified coefficients. Indeed the local image in
$\Gamma_K$ is open. A uniformizer at a split place has
infinite image in the unramified direction since a power
of its prime is principal and a generator has nontorsion
unit image at the other place. The two free local directions
therefore map isomorphically onto an open subgroup. Apply
\cite[Theorem 4.7]{LZloc} to $T_{\rm ar}$ on the full
cyclotomic and unramified tower, project to the finite
component and extend the pro-$p$ group ring by this finite
free inclusion. The weights are $0,r$ and there is no
Frobenius eigenvalue one. At $Y=0$ the unramified argument
is trivial, so both rows specialize on classes to their
cyclotomic counterparts.

Choose integral generators $w_C$, $w_P$, $w_0$, $w_1$ of the
inverse determinants of $C_K$, $P_v$, $C(T)$ and $C(T\delta)$,
respectively. Write $A_v$ and $A_w$ for the two localizations.
Use the exact representative $\Delta_{\rm loc}=\det A_v$ in the first
two bases. Define
\begin{equation}\label{eq:mixedM}
 M^\Sigma=(\lambda_v A_v\wedge\lambda_w A_w)(w_C),\qquad
 d_*=(\lambda_v\wedge\mu_v)(w_P).
\end{equation}
It suffices to work meromorphically on the open bidisc.
There is a common nonzero bounded series $D_{\rm den}$ with
$D_{\rm den}(X,0)\ne0$ such that $D_{\rm den}\Delta_{\rm loc}$ and $D_{\rm den} M^\Sigma$
are analytic everywhere. In fact cancel the acyclic
parts of the finite free models by minors invertible over
$\mathscr R_{(Y)}$ as in Theorem~\ref{th:charfibre}.
Keep their product and its necessary powers as denominator.
The remaining vectors can be represented by global cycles
after multiplying by these powers, hence their row
evaluations are analytic. We may enlarge $D_{\rm den}$ by further
bounded factors nonzero on the generic line whenever
needed. On the line, Shapiro and perfect base change give
\[
        w_C|_{Y=0}=u\, w_0\wedge w_1,\qquad u\in\Lambda^\times
\]
in generic degree one. The assertion about the unit uses
base change of the integral lines over all of $\Lambda$.
It does not require a two-term model for $C(T\delta)$
over the entire ring.

For a primitive character $\nu=\omega^b\psi$ of conductor
$p^n$, $n\ge2$, define
\begin{align}
   h_0&=(1-V_p)E_1(1,\delta),\qquad N_0=dM,\nonumber\\
   J_\nu&=N_0^{k-3}\nu^{-2}(N_0)
          \lambda_{G^c}\big(h_0\,\mathcal E_\nu\big),\label{eq:fixedJ}\\
   \mathcal E_\nu
     &=\sum_{\substack{l\ge1\\p\nmid l}}\nu(l)q^l
       \sum_{ab'=l}\nu^{-2}(a)a^{k-2}
        \big(\zeta_{N_0}^{b'}+(-1)^{k-1}\zeta_{N_0}^{-b'}\big).
                                                               \nonumber
\end{align}
Here $E_1(1,\delta)$ has positive coefficients
$\sum_{a\mid l}\delta(a)$, $G^c$ is the stabilization of
$g^*$ with root $\alpha/\chi_g(p)$, and its functional
includes the sum trace from $N_0$ to $M$.
Use the coordinates $U,U'$ of Corollary~\ref{cor:twoval}
in the chosen bases.

\begin{proposition}\label{prop:mixedcentre}
For every sufficiently deep $\psi$ with $x=\psi(1+p)-1$,
\[
     |M^\Sigma(x,0) U(x) U'(x)|
            =|E(x,0) C_B S_g J_\nu|\ne0.
\]
\end{proposition}
\begin{proof}
Use case (a) of \cite[Theorem~58.1]{Comp} with
the distinct roots $\alpha,\beta$. Its condition at common
tame primes is empty. It gives
\[
 S_g J_\nu=\nu(-1)\frac{2^{1-k} i^{k-1}}{(2\pi)^2}
       \frac{G(\nu)^2}{\alpha^{2n}}\,
       \frac{L(g,\nu^{-1},1)L(g',\nu^{-1},1)}
            {\langle g,g\rangle_M}.
\]
Here $G(\nu)$ denotes a Gauss sum. Both values are nonzero
for sufficiently deep characters by the nonvanishing in
that theorem (Rohrlich in weight two, and
\cite[Theorem 13.5]{Ka} in higher weight).
The $\lambda$ row on the primitive Kato class with the
specified sign input has value
\[
 Z_\nu=\frac{p^n L(g,\nu^{-1},1)}
                 {\alpha^n G(\nu^{-1})(2\pi i)P^\eta},
 \qquad \eta=(-1)^{k-2}\nu(-1).
\]
This is \cite[Lemma~63.1]{Comp}. The selected
sign is precisely $(-1)^{k+b}$ of Section~\ref{sec:transfer}.
Use primes for the analogous formula. The twist sends
the two sign generators to the opposite ones, and acts on
the differential by $d^{k-2}G(\delta)$, a $p$-unit.
Hence $P'^\eta/P^{-\eta}$ and
$C_B P^+P^-/\langle g,g\rangle_M$ are algebraic $p$-units
by \cite[Lemmas~64.2 and~64.1]{Comp}.
Together with the Gauss product these give
$|Z_\nu Z'_\nu|=|C_B S_g J_\nu|$ in algebraic period
ratios. In particular only the transported lattice is
used here.

The two localizations under Shapiro send $(z_0,z_1)$ to
$(L_0z_0+L_1z_1,L_0z_0-L_1z_1)$, where $L_i$ are the
rational localizations. This follows from the two vectors
$(1,1),(1,-1)$ for the coset action, with transport on $V$
at the second prime. The twisted projected differential
differs by the same $p$-unit in both entries. The resulting
determinant factor is $-2$ up to a unit. On the supported
classes the two scalar values acquire the rational tame
deletions of Section~\ref{sec:transfer}. Their product is
$E(X,0)$. At split primes the two factors agree, and at $d$
take coinvariants over $K$ first, then the two eigenspaces
of the remaining inertia quotient of order two. Frobenius
can be chosen in $G_K$ at $d$. This gives exactly the
rational factors, since over the field coinvariants are
dual to the invariants of the dual.

Combining with the integral determinant specialization
gives the assertion wherever the calculations on the
line specialize. Only nonzero bounded minors and denominators
on that line have to be avoided, including any needed to
represent the rational Kato classes. Every sufficiently deep
$x$ avoids them by the argument of Corollary~\ref{cor:charval}.
The same holds for the nonzero Euler product.
\end{proof}

\subsection{A common Beilinson--Flach class}

Take a small weight disc $\mathscr U$ through $u_0=\epsilon^k$
and a small disc $V_0\subset\mathscr T$ through a crystalline
theta point with $m_0>r$, $m_0\ge4$ and $L\ne0$, on which
the theta weight is a coordinate. There are accumulating
crystalline points there with $m>r$, $m\ge4$. For instance
one can start on the sheet through zero using multiples of
$p-1$ with $m/(2r_0)\in\mathbf Z_p$, and translate $m$ by
integers in sufficiently small congruence classes.
Use the normalized slope-zero families $\mathcal G$ and
$\mathcal H$ through $G$ and $h$ respectively. The latter
has the ordinary ideal expansion.

Here and in the fixed-degree calculation take the families
over fields. At the two centres both stabilizations are
noble since the roots are distinct and the slopes are
strictly below weight minus one. Apply
\cite[Theorem 4.6.4]{LZ}. For the simple projections,
including those for the tame conjugates, one can use
finite projective slope summands with a cut in $(0,1)$
avoiding the spectra at all the tame divisors. At the
centres small slope gives classicality by
\cite[Corollary 4.2]{Kass}. Multiplicity one and newvector
theory separate the tame new eigensystems from lower
levels, and the unit root gives a simple line within the
two stabilizations. The same separation holds from
Eisenstein systems when using the full space. In particular
a different $p$-new eigensystem of slope zero in weight two
does not meet this line in characteristic zero.
Use finitely many Hecke operators and shrink to retain these
separations by the spectral idempotents of the finite
projective summands. At sufficiently large integer weights
of unchanged tame component and trivial $p$-character,
a $p$-new form would have slope $(k_{\rm cl}-2)/2$ at weight $k_{\rm cl}$,
which is positive. Thus one has accumulating large good
weights with exactly the indicated tame levels on both
discs. The expansion of the ordinary theta family agrees
with the Coleman family by simplicity and the classical
expansions. No integral separation of eigenforms is involved.

We specify all normalizations of the analytic functions.
For either ordered pair $(F_1,F_2)$ of these families, with
respective tame levels $N_1,N_2$, take the class of
\cite[Theorem 5.4.2]{LZ} at common tame level $N_0$ with
auxiliary level and parameter one. Choose $c>1$ prime to
$6pMd$, congruent to one modulo $p\operatorname{cond}(\chi_g)$
and to minus one modulo $d$. This is possible by CRT.
Divide the class by the common smoothing factor of
\cite[\S9.1]{LZ} to give $B_{1,2}$. The factor is an analytic
unit, since the principal variable evaluations reduce to
one, the tame product at $c$ is $-1$ and $c\equiv1\bmod p$.
This works also for $p=3$.

On localization project the first dual module to its rank-one
quotient and lift the second to its positive submodule.
The lift exists by \cite[Theorem 7.1.2]{LZ}. In the
$\psi$-complex degree one consists of vectors fixed by
$\psi$, without boundaries, so zero in the double quotient
gives a unique such vector in the submodule. Here $\psi$
as an operator denotes the left inverse to Frobenius.
Remove the cyclotomic weight of the second line and use
the unramified rank-one regulator with the argument
translated back, denoting the result by $\mathscr L_{1,2}$.
Use the period functionals $\mathfrak n_F,\mathfrak w_F$ of
\cite[Proposition~73.1]{Comp}, respectively
on the first quotient and on the second positive line with
its weight removed. In particular, after stabilization
pushforward,
\[
 \lambda_{N_F}(F)\mathfrak n_F=\eta_F^{\alpha_F}/S_F,\qquad
 \mathfrak w_F=\omega_F|_{+}
\]
in the good-level convention there. Here $\lambda_{N_F}$
is the tame Fricke pseudo-eigenvalue, and $\eta_F^{\alpha_F}$
reads the quotient in the basis projected from the
conjugate differential. Put
\begin{align}
 \mathcal G_{1,2}
    &=-\kappa(-1)\lambda_{N_1}(F_1)
          (\mathfrak n_{F_1}\otimes\mathfrak w_{F_2})
                         \mathscr L_{1,2}(B_{1,2}),\label{eq:fixedgeom}\\
 \mathcal G_1&=\mathcal G_{\mathcal H,\mathcal G}|_{u=u_0},
   \qquad \mathcal G_2=\mathcal G_{\mathcal G,\mathcal H}.
                                                         \nonumber
\end{align}

Both orders in \eqref{eq:fixedgeom} are analytic by the
rank-one argument in the proof of \cite[Lemma~74.1]{Comp}:
at unequal good weights the parameter
$\alpha_1\beta_2/p^{a_2+1}=\alpha_1\chi_2(p)/\alpha_2$
is a unit outside $p^{\mathbf Z}$ by purity. Such weights
are dense in the product. This part of the argument uses neither
residual irreducibility nor a lower bound $k\ge5$.
The period functionals are analytic by
\cite[Proposition~73.1]{Comp}.

At $u=u_0$ and a crystalline theta point with $m>r$,
$m\ge4$, the classes agree up to interchange and sign on
$\Omega$. In fact the unequal Hodge weight differences
exclude twists, giving the vanishing of invariants in
\cite[Assumption 3.5.6 and Note 3.5.7]{LZ}.
For both orders the sum of slopes is zero. Compare the
moments in \cite[Theorems 3.5.9 and 5.4.2]{LZ} at every
level $p^n$, $n\ge1$, using just $j=0$. The multiplier
is $(\alpha A)^{-n}$ in both orders, the two binomials
being one. The factor exchange of
\cite[Proposition 5.2.3(1),(4)]{KLZ} changes the parameter
to its negative, that is action by $\sigma_{-1}$, with
at most the fixed sign from interchanging two degree-one
factors. The projections and traces are interchanged too.
These moments determine the bounded distribution class
by \cite[Proposition 2.3.3]{LZ} and the vanishing of
invariants. On $\Omega$ the action of $[-1]$ gives a
constant sign. Division by the common smoothing factor
preserves the equality. In this argument $j=0$ suffices
also when $k=2$.

\begin{theorem}\label{th:fixedmixed}
There is a function $s$ of the theta variable with $Ls$
integral, regular $s$ near zero and $|H(0)s(0)|\le1$,
and a unit $\mathcal V$ in the integral power series ring
of the entire bidisc, allowing completed unramified
coefficients and finite extensions, such that meromorphically
on $V_0\times\Omega$ one has
\begin{equation}\label{eq:fixedmixed}
       (M^\Sigma\mathcal G_1)^2
       =\big(\Delta_{\rm loc} C_B S_g\,s\,\mathcal G_2(u_0,\cdot)\big)^2
                     \mathcal V .
\end{equation}
\end{theorem}

\begin{proof}
First fix the local determinant normalization. With
$\ell=\ell_{[r]}(\kappa)=
 \prod_{j=0}^{r-1}(\log(\kappa(1+p))/\log(1+p)-j)$,
the full local lattice formula of
\cite[Theorem~71.1]{Comp} gives
\begin{equation}\label{eq:fixedD}
          d_*=\ell\, C_B u_D/C_D,\qquad u_D\ \text{an integral unit}.
\end{equation}
Apply that formula to $T_{\rm ar}$ before projecting to $b$
and extending to $\mathscr R$. Both operations preserve the
determinant isomorphism. The good crystalline hypothesis holds
and $\theta$ is unramified at $v$, so the inertia argument is
$\kappa$. The local lattice formula has no residual global
irreducibility hypothesis.

Take the two classical CM vectors $a_w,\ a_v=\tau a_w$,
with $\tau$ complex conjugation, of
\cite[Corollary~54.2, (72.2)]{Comp}.
Use full trace from generator to subgroup level followed
by the stabilization pushforward in each factor. At good
level these vectors give the inducing line and its conjugate.
For the two unramified twists
$\theta_v=\nu_v,\ \theta_w=\epsilon^m\nu_w$ one has
$\nu_v(\mathrm{Fr}_p)=A,\ \nu_w(\mathrm{Fr}_p)=A^{-1}$.
Take the corresponding crystalline frames $q_z a_z$
after removing the indicated twists. The $q_z$ are obtained
from the integral resolvent of the unramified tower with
augmentation one, evaluated with the inverse Frobenius
multiplier of $\nu_z$. The CM calculation gives
\[
 \mathfrak w_h(q_w a_w)=u_+,\qquad
 \mathfrak n_h(q_v\operatorname{pr}^- a_v)=s,\qquad
 \lambda_d(h_m^\circ)^2=\mathfrak d.
\]
Here $u_+,q_v,q_w,\mathfrak d$ are evaluations of integral
units on the whole theta disc. In fact the unit root is one
at weight one and hence can be used, as can its inverse,
in the integral resolvent. The function $s=\mathcal F_c(e_h)$
uses the fixed integral cuspidal functional of that calculation,
so $Ls$ is integral and the claimed regularity and estimate
follow from \eqref{eq:HC}. There is no division by $p-1$
in the generator trace. The transpose is pullback, which
accounts for precisely the same period on the pushed vector.

At the fixed pair take the class in the order
$(\mathcal G,\mathcal H)$ and apply Shapiro over the field
using these two vectors. This gives a class $z$ over $K$
with coefficient
\[
                  V|_{G_K}\otimes\theta\kappa^{-1}.
\]
This is exactly the specialization of $\mathbb T$ on the
given theta fibre. The class uses only the primes of $pMd$
and may be viewed in the analytic global cohomology by
\cite[Proposition 2.4.2, Corollary 2.4.3]{LZ}.
For this identification take the perfect cochain models
with inverse universal action. At fixed algebraic theta
value the substitution is integral over a finite extension.
On smaller closed cyclotomic discs the analytic scalar
extension is flat as in the proof of
\cite[Lemma~65.2]{Comp}. Where the selected
minors do not vanish, degree one and exterior vectors
therefore specialize. The exceptional theta fibres on
which a chosen minor vanishes identically are discrete,
by taking a nonzero coefficient in the other variable.
Work over the meromorphic functions of $\kappa$ on every
remaining crystalline fibre in the specified range.

Shapiro is restriction followed by first projection. At
$w$ it retains $a_w$ and at $v$ transport by $\tau$ gives
the other projection $a_v$, with at most the external
component sign. This follows from simultaneous conjugation
in group cohomology. The positive CM line is the former
and its unramified quotient is the latter. At $v$ the
double quotient vanishing kills the $g$ quotient of $A_vz$.
Thus the two mixed projections in the two orders use this
one class by the moment comparison above. Write $R_v$ for
the rank-one scalar on the positive $g$ line after removing
$r$ and translating back, and $R_w$ for that on the $g$
quotient at $\kappa\epsilon^{-m}$, in the above frames.
The split-prime comparison of
\cite[Lemma~70.1, Corollary~71.2]{Comp}
gives
\begin{equation}\label{eq:fixedrows}
 \lambda_v A_v z=0,\quad
 x_*:=\mu_v A_v z=\pm q_v\ell R_v,\qquad
 y_*:=\lambda_w A_w z=\pm q_w R_w .
\end{equation}
For its exclusions, $A\rho$ and $A^{-1}\rho$ for
$\rho=\alpha,\beta$ have valuations in $[0,r]$ and complex
absolute values with exponents $(r+m)/2$ and $(r-m)/2$
in base $p$. Neither is an integral power of $p$.
At $w$ the external $m$-twist changes the argument of the
regulator for $V\otimes\nu_w$. It does not give a second
logarithmic product. The original row coefficients are
$q_z$ times those in the twisted frames by unramified
base change.

On $e_\beta$ with weight removed, $\mathfrak w_g$ has
value $a_g C_D$ for a constant unit $a_g$.
Indeed $W_M\omega_{g^*}=c_g\omega_g$ with $|c_g|=1$ by
the Fricke calculation of \cite[Lemma~64.1]{Comp},
and $[e_\beta,\omega_{g^*}]_{\rm dR}=-C_D$ with twists
understood. On $e_\alpha$, $\lambda_M(g)\mathfrak n_g$
has value $1/S_g$. Thus
\[
 \mathcal G_1=\pm\lambda_d(h_m^\circ)s\,a_g C_D R_v,\qquad
 \mathcal G_2(u_0,\cdot)=\pm u_+ R_w/S_g .
\]
For the three rows $\lambda_v A_v,\mu_v A_v,\lambda_w A_w$
in dimension two, evaluate the alternating identity on
$z$. The vanishing in \eqref{eq:fixedrows} gives
\[
                M^\Sigma x_*=\Delta_{\rm loc} d_* y_* .
\]
Multiply through by the scalar taking $x_*$ to
$\ell\mathcal G_1$ and substitute \eqref{eq:fixedD}.
Cancel just the nonzero meromorphic function $\ell$.
Squaring gives \eqref{eq:fixedmixed} with
\[
           \mathcal V=\mathfrak d
                   \left(\frac{u_D a_g q_w}{q_v u_+}\right)^2 .
\]
This is an integral unit on the entire bidisc. Clearing
$D_{\rm den}$ and $L$ and using accumulating crystalline theta
fibres proves the identity on the small product.
The calculation does not require division by the class.
\end{proof}

\section{Continuation and the determinant unit}
\label{sec:reversefixed}

We compare the two analytic functions in
\eqref{eq:fixedmixed} with the two orders of the Rankin
projection. We use only positive fixed degrees in the
geometric calculation. The low weights will be reached
by analyticity in both modular weights.

\subsection{Rankin projections at fixed degree}

Use either order $F_1,F_2$ of the families in
\eqref{eq:fixedgeom}. Let $u_1,u_2$ denote their modular
weight characters. Use additive notation in exponents of
units, so an integer $s$ there represents $\epsilon^s$.
For each positive integer $t$ with
$u_1\epsilon^{-2-t}\in\Omega$ define
\begin{equation}\label{eq:fixedsp}
 \mathcal S_t^{(1,2)}=
 N_0^{-u_1+u_2+2t}
 \lambda_{F_1^c}\!\left(\Pi^{\rm oc}
   \left(F_2\,(q\,d/dq)^t E^{[p]}_{u_1-u_2-2t}\right)\right).
\end{equation}
Here $E^{[p]}$ has the divisor power on the same variable
as the additive character in \cite[Lemma 3.2]{Loe}.
Use the fixed-degree projection of \cite[\S4]{Loe} and the
first functional including the full tame trace. Its possible
denominator divides
\[
        D_t(u_1)=\prod_{i=2}^{2t}(\nabla_{u_1}-i),\qquad
        \nabla_{u_1}=\log(u_1(1+p))/\log(1+p).
\]

\begin{lemma}\label{lem:fixedsp}
On the small product of the two weight discs,
\[
      (\mathcal S_t^{(1,2)})^2
          =\mathcal G_{1,2}(u_1,u_2,u_1\epsilon^{-2-t})^2 .
\]
The poles of \eqref{eq:fixedsp} there are removable.
\end{lemma}
\begin{proof}
Take sufficiently large good classical weights $a+2,l+2$, with
$l>a$, $j=a-t\ge1$ and $a+2>2t$. The roots $\alpha,A$ of the
two ordinary stabilizations are units, so
$\alpha B/p^{l+1}\notin p^{\mathbf Z}$ by purity.
The class, full tame traces, smoothing factor and period
functionals in \eqref{eq:fixedgeom} are those of the classical
calculation of Part I, \cite[(76.1), Proposition~79.1, Theorem~80.1]{Comp},
with $k=a$, common level $N_0$ and $E_fE_f^*=S_{f_1}$.
For $p=3$ the ordinary restriction is justified in the
appendix of Part I. The calculation uses the good crystalline
hypotheses, not the residual representation: the mixed
regulator contributes
\[
 \frac{1}{(l-j)!\,S_{f_1}}
       \frac{1-p^j/(\alpha B)}{1-\alpha B/p^{j+1}}
\]
up to sign. The denominator cancels the matching stabilization
factor, and $j!(l-j)!\binom lj=l!$. With the notation for the
logarithm and the Euler product of that calculation this gives
$\mathcal G_{1,2}=\pm E_{12,j}L_j/(l!\binom aj S_{f_1})$.
The cited logarithm formula identifies this with
$\mathcal S_t^{(1,2)}$ up to sign since $a+l-2j=-a+l+2t$;
no division by $L_j$ is required.

The exact tame levels and simple good stabilizations on the
two discs were checked in Section~\ref{sec:mixed}. For each
sufficiently large $a$, the allowed $l$ contain an accumulating
sequence, and the allowed $a$ do as well. Clearing $D_t^2$,
apply the identity principle in the second and then the first
weight. The two squares agree and the poles are removable,
including when the first centre has weight two.
\end{proof}

\subsection{Restriction to a ramified character}

Fix $\nu=\omega^b\psi$ of conductor $p^n$, $n\ge2$.
Let $\kappa_h=\epsilon\rho_\theta$ and write
\[
 \mathcal D_\nu(u,\theta)=
 N_0^{u-\kappa_h-2\nu-2}
 \lambda_{\mathcal G^c(u)}\left(
         \mathcal H(\theta)\,\partial^\nu
                     F^{[p]}_{u-\kappa_h-2\nu}\right).
\]
Here $\partial^\nu$ is Fourier twist by $\nu$ and
$F^{[p]}$ is the second series of \cite[Lemma 3.2]{Loe}.
In this formula $u$ is a modular weight near $u_0$.
The notation $0$ for the theta parameter means $Y=0$,
that is, $\theta=1$.

We extend this expression to every $\theta\in\mathscr T$.
The normalized ordinary theta family is the same second-input
CM family as in \cite[Lemma~66.1]{Comp}, with the weight map
of Section~\ref{sec:rankA}. That lemma, which uses no residual
irreducibility, gives its local overconvergent realization
on the whole disc $\mathscr T$ and the fixed-degree projections
with denominators in the first weight alone.
At $\theta=1$ the ideal
sum has the coefficients of $h_0$ including the zero
constant term, by deleting ideals divisible by $w$.
The first projection near $u_0$ is the simple one of
Section~\ref{sec:mixed} with full tame trace.
Consequently the degree-zero construction of
\cite[\S4]{Loe} gives an analytic $\mathcal D_\nu$
and evaluation of the divisor sum gives
\[
                \mathcal D_\nu(u_0,1)=J_\nu.
\]
Indeed the weight of the kernel is $k-1-2\nu$ and its
divisor power is $a^{k-2}\nu^{-2}(a)$ before external
twist, exactly as in \eqref{eq:fixedJ}. Similarly
$D_t(u)\mathcal S_t^{(g,h)}$ is analytic on a neighbourhood
of $u_0$ times the whole theta disc. These constructions
are local on the second weight, using the finite flat
weight covering by the theta variable, and agree on
overlaps.

\begin{theorem}\label{th:fixedarc}
For every sufficiently deep $\psi$, at $x=\psi(1+p)-1$,
\begin{equation}\label{eq:fixedarc}
 |M^\Sigma(x,0)H(0)\mathcal P_g(x,0)|
   =|\Delta_{\rm loc}(x,0) C_B S_g H(0)s(0) J_\nu| .
\end{equation}
\end{theorem}
\begin{proof}
For positive $t$ with $-1-t\equiv b\bmod p-1$, put
$\kappa=\rho_\theta\epsilon^{-1-t}$. At the large crystalline
weights with $m-t\ge k$ and $m+1>2t$, the projection
\eqref{eq:fixedsp} in the order $(h,g)$ is $I(h,G,\epsilon^{m-t})$,
by \cite[Proposition 4.1]{Loe}: after interchanging divisor
variables, the exponents are $t,m-t-k$, the phase is
$\zeta_{N_0}^{b'}+(-1)^{m+1-k}\zeta_{N_0}^{-b'}$, and the
level multiplier is $N_0^{2t-(m+1)+k}$. The ordinary projector
leaves the first functional unchanged. Thus Lemma~\ref{lem:fixedsp}
and Theorem~\ref{th:rankA} give the first comparison required
in \cite[Proposition~66.2]{Comp}, with degree $t$ and component
$b$. Its first assertion yields
\[
              (L\mathcal P_g)^2=(L\mathcal G_1)^2
                     \quad\text{on }V_0\times\Omega .
\]
Put, on the entire bidisc,
\[
   P=D_{\rm den} M^\Sigma H(L\mathcal P_g),\qquad
   Q=(D_{\rm den}\Delta_{\rm loc}) C_B S_g H (Ls).
\]
Both are analytic, and \eqref{eq:fixedmixed} gives
\begin{equation}\label{eq:fixedprod}
             P^2=Q^2\mathcal V\,\mathcal G_2(u_0,\cdot)^2
                      \quad\text{on }V_0\times\Omega .
\end{equation}
For all positive $t$ with $k-2-t\equiv b\bmod p-1$,
Lemma~\ref{lem:fixedsp} gives the second comparison in that
proposition in the order $(g,h)$. The first projection, full
tame trace, weight map and degree-zero function are exactly
those specified above. The proof of its second assertion
applies unchanged with the analytic multiplier $Q^2\mathcal V$
in place of $Q^2$: it uses only multiplication and analyticity,
not a square root or division by that multiplier. Hence
\[
  P(\theta,\rho_\theta\nu)^2
    =Q(\theta,\rho_\theta\nu)^2\mathcal V(\theta,\rho_\theta\nu)
                        \mathcal D_\nu(u_0,\theta)^2
                 \qquad(\theta\in\mathscr T).
\]

Near $\theta=1$ the factors $\mathcal P_g$ and $s$
are regular. The nonzero series $L(Y)$ is still nonzero
as a germ on this curve, whose coordinate is $Y$.
Cancel $L^2$ there before evaluation. At $\theta=1$ the
point has $(X,Y)=(x,0)$. For all sufficiently deep $\psi$
we have $D_{\rm den}(x,0)\ne0$ by the choice of $D_{\rm den}$.
Cancel its square, take absolute values, and use
$|\mathcal V(x,0)|=1$. This gives \eqref{eq:fixedarc}.
\end{proof}

\subsection{Proof of reverse divisibility}

\begin{theorem}\label{th:goodfixed}
For the ordinary forms of Theorem~\ref{th:openred}
one has $U_{g,b}\in\Lambda^\times$ on every branch.
\end{theorem}
\begin{proof}
Choose any sufficiently deep finite $\psi$ in the principal
group, meeting the finitely many depth conditions in the
preceding results. Proposition~\ref{prop:mixedcentre}
gives the first equality of Corollary~\ref{cor:twoval} with
\[
       M_0=M^\Sigma(x,0),\quad E_0=E(x,0),\quad
       C_0=C_B S_g,\quad I_0=J_\nu.
\]
These numbers are nonzero. Take
$R_0=H(0)\mathcal P_g(x,0)$ and $B_0=H(0)s(0)$.
Theorem~\ref{th:rankA} gives $|E_0R_0|=|\mathcal A_S(x)|\ne0$.
Theorem~\ref{th:fixedarc} supplies the second equality of
the corollary and Theorem~\ref{th:fixedmixed} gives
$|B_0|\le1$. In particular
\[
     1=\frac{|\mathcal A_S(x)|}{|\Delta_{\rm loc}(x,0)|}
       =|H(0)s(0)|\,|U(x)|\,|U'(x)|.
\]
The first equality uses Corollary~\ref{cor:charval}.
All three factors are at most one. Thus the two supported
coordinates have unit constant coefficient, as asserted.
\end{proof}

\begin{theorem}\label{th:reducible}
Let $p$ be odd and let $f$ be a normalized cuspidal newform
of weight $\kappa\ge2$ with supercuspidal local component
at $p$. Suppose that its global residual semisimplification
over an algebraic closure of the residue field is reducible.
For every branch $b$, every stable lattice with its primitive
negative Betti input, and every common support as in
Section~\ref{sec:transfer},
\[
                z_{S,b}=U_{f,b}w,\qquad U_{f,b}\in\Lambda^\times .
\]
There is no restriction on rank, on the tame character, or
on the two characters at $p$.
\end{theorem}
\begin{proof}
After a finite coefficient extension the residual characters
are defined and have opposite parity. Theorem~\ref{th:forward}
gives integrality and the independence of the ideal from the
lattice and the extra deletions. If the coordinate fails to
be a unit, $\nu(f,b)>0$, allowing infinity. By
Theorem~\ref{th:openred} some ordinary form of exact level
at least five prime to $p$ in weights two through $p+1$
has the same positive order on a possibly shifted branch.
Theorem~\ref{th:goodfixed} gives order zero on that branch,
a contradiction.
\end{proof}

\section{The supported main conjecture at odd supercuspidal primes}
\label{sec:all}

Combining the two residual cases gives the following statement.
\begin{theorem}\label{th:all}
Let $p$ be odd and let $f$ be a normalized cuspidal newform of
weight $\kappa\ge2$ with supercuspidal component at $p$.
For every branch and stable lattice with the conventions of
Section~\ref{sec:lattice}, one has
\[
 z_{S,b}=U_{f,b}w_T,\qquad U_{f,b}\in\Lambda^\times .
\]
There is no hypothesis on the residual representation
or on the rank. For a lattice with
$H^0(\mathbf Q,T/\varpi)=0$ one also has
$z_{S,b}\in H^1(C_b)$ and
\begin{equation}\label{eq:allchar}
 \operatorname{char}_\Lambda\big(H^1(C_b)/\Lambda z_{S,b}\big)
       =\operatorname{char}_\Lambda H^2(C_b).
\end{equation}
Such a lattice exists on each branch after allowing finite
coefficient extension.
\end{theorem}

\begin{proof}
After extending the coefficient field there are two possibilities:
the residual representation is absolutely irreducible, or its
semisimplification has two characters of opposite signs.
The determinant unit statement follows, respectively, from
Theorem A of Part I \cite{Comp} and Theorem~\ref{th:reducible}.
The arithmetic index is $j=1$ in both cases; the primitive
input and Euler factors agree by the common convention.

The first case has no residual invariants. In the second the
oriented lattice of Theorem~\ref{th:forward} has no residual
fixed vector, including when the even constituent is trivial.
For every lattice with this vanishing, the height-one
determinant calculation there gives \eqref{eq:allchar}.
Finite coefficient extension carries the complexes, determinant
lines and primitive input to their counterparts; invertibility
descends by faithful flatness.
\end{proof}

\begin{corollary}\label{cor:lowdone}
For every system of Section~\ref{sec:finite}, including the
trivial even character, one has $[X^{j_0}]\det B\ne0$.
All lower coefficients vanish.
\end{corollary}
\begin{proof}
All the systems in $\mathcal G_{2,\theta}$ are supercuspidal
at $p$ with the prescribed reducible residual pair.
Theorem~\ref{th:reducible} gives order zero for each one.
Use both conclusions of Theorem~\ref{th:finite}, including
its convention for the empty determinant.
\end{proof}

\part{Central specialization and the p-adic BSD formula}
\section{The arithmetic specialization}\label{bsd:sec:main}

Use the central twist and local conventions of the introduction.
The integral input is Theorem~\ref{th:all}, transported to the
central branch in Section~\ref{bsd:sec:central}. We extend the
local construction of \cite[(2.11)--(2.13)]{Hex} to arbitrary
reduction in Sections~\ref{bsd:sec:jet}--\ref{bsd:sec:central};
we do not use its companion arithmetic assertion in \cite[\S8.2]{Hex}.
For elliptic curves and abelian varieties the finiteness theorem
\cite[Theorem 1.1]{Fin} identifies the rational Selmer groups
with the Mordell--Weil spaces. The passage from rational points
to Selmer groups in the polar height theorem uses this same
result \cite[\S3.1]{Pol}. The additional inputs for higher even
weights are specified in Sections~\ref{bsd:sec:mixed}--\ref{bsd:sec:polar},
and the comparison with the complex central order uses \cite{Order}.

\section{Specialization with a single local condition}\label{bsd:sec:integral}

We extend the integral descent of \cite[\S\S96--97]{Comp} to
arbitrary stable lattices. The two discrete global invariant groups
are retained throughout, and the regulator is taken on free quotients.

\subsection{Lattices and the finite quotient}

Let \(E/\Qp\) be the coefficient field with integers \(\cO\),
uniformizer \(\varpi\) and \(v(\varpi)=1\). Put \(v(0)=+\infty\). Write
\(\mathfrak f(M)=(\varpi^{\lambda(M)})\) for the initial Fitting ideal
of a finite \(\cO\)-module, where \(\lambda\) denotes length. We write
\(M_{\rm fr}\) for the quotient by torsion of a finitely generated
module. For a discrete torsion module \(M\) put
\(M^*=\operatorname{Hom}_{\cO}(M,E/\cO)\).
Thus dualizing a finite module preserves its length. Use
\[
 T^\dagger=\operatorname{Hom}_{\cO}(T,\cO(1)),\qquad
 V=T[1/p],\quad V^\dagger=T^\dagger[1/p],\qquad A=V/T,\quad A^\dagger=V^\dagger/T^\dagger .
\]
Here \(T\) is a free rank-two \(\cO\)-lattice with continuous
\(G_{\Q,S}\)-action. The finite set \(S\) contains \(p,\infty\)
and all ramified primes. Write \(S_0\) for its finite part.
Throughout this section assume
\begin{enumerate}
\item \(p\) is odd and \(H^0(\Q_q,V)=H^0(\Q_q,V^\dagger)=0\)
      at every finite \(q\).
\item At \(p\) the rational finite conditions on \(V,V^\dagger\)
      are mutually annihilating lines for local Tate duality.
      At \(q\ne p\) the rational local complexes are acyclic
      by the first assumption, duality and the local Euler formula.
\end{enumerate}
On compact lattices use the inverse images of the rational conditions,
and on discrete quotients use their images. Write \(\mathcal S(M)\)
for the kernel of localization from \(H^1(G_{\Q,S},M)\) to the
sum of the local quotients over \(S_0\). Outside \(S\) the unramified
condition on the discrete module is zero. Indeed Frobenius minus one
is invertible rationally and surjective on the divisible quotient
there.

Define
\begin{equation}\label{bsd:eq:sha}
 \mathcal X^\dagger=
 \mathcal S(A^\dagger)/\mathcal S(A^\dagger)_{\rm div}.
\end{equation}
This group is finite. More precisely, writing
\(\mathscr B=\mathcal S(A^\dagger)^*\), one has
\begin{equation}\label{bsd:eq:divdual}
 \mathscr B_{\rm tors}=(\mathcal X^\dagger)^*,\qquad
 \mathscr B_{\rm fr}=
 \operatorname{Hom}_{\cO}(\mathcal S(T^\dagger)_{\rm fr},\cO).
\end{equation}
To see this, take \(W=H^1(G_{\Q,S},V^\dagger)\) with lattice \(L\)
the image of integral cohomology. Let \(u\) be localization into the
rational singular quotient at \(p\), and \(L_p\) the image there
of local integral cohomology. The image of \(W/L\) in the discrete
cohomology has finite cokernel, contained in the torsion of
\(H^2(G_{\Q,S},T^\dagger)\). Its intersection with the Selmer group
is \(u^{-1}(L_p)/L\), by the local coefficient sequence. Modulo
\(\ker u/(L\cap\ker u)\) this is
\((u(W)\cap L_p)/u(L)\), a finite group since both lattices span
\(u(W)\). Thus the divisible subgroup is precisely
\(\mathcal S(V^\dagger)/\mathcal S(T^\dagger)_{\rm fr}\), with
the denominator viewed inside rational cohomology. This proves
\eqref{bsd:eq:divdual} without assuming finiteness of a motivic group.

\subsection{The local functional and its Bockstein}

Write \(\chi_{\rm cyc}=\omega\Psi\) for the arithmetic cyclotomic
character, with \(\omega\) Teichm\"uller. Use
\[
 \Gamma=1+p\Zp,\qquad \gamma=\exp(p),\qquad
 \Lambda=\cO[[\Gamma]],\qquad X=[\gamma]-1,\qquad R=E[[X]] .
\]
Thus $[1+p]=(1+X)^{\log(1+p)/p}$, so the change of coordinate is an integral automorphism. Here $R=E[[X]]$ denotes the
characteristic-zero completion, as in
\cite[\S96]{Comp}; the residual ring of Section~\ref{sec:lattice}
is denoted by $\bar\Lambda$ in this part. Set
\[
 \mathbb T=T\otimes_{\cO}\Lambda(\Psi^{-1}),\qquad
 C=R\Gamma(G_{\Q,S},\mathbb T),\qquad
 C_p=R\Gamma(\Qp,\mathbb T).
\]
The action on the second factor is multiplication by
\([\Psi(g)]^{-1}\). Assume that over \(\operatorname{Frac}\Lambda\)
the only cohomology of \(C\) is a line in degree one.
Write \(w=w_T\) for the generic image of a basis of
\(\det_\Lambda^{-1}C\), as in the introduction.
We use derived base change. In particular \(R\) is the completion
of \(\Lambda_{(X)}\), flat over \(\Lambda\). The perfect complexes
here admit finite free models in degrees zero through two. One
can reduce modulo \((\varpi,X)\) and lift a minimal complex, using
derived completeness, finiteness and cohomological dimension two
at odd \(p\). Base change for continuous cochains follows by taking
the successive coefficient quotients by \(X\) and \(\varpi\), which
admit continuous set-theoretic sections, and inverse limits.
Over \(R\) the local complex is free of rank two in degree one
up to quasi-isomorphism, by reduction at zero and the local Euler
formula. Denote its cohomology by \(\mathcal H\).

Take a nonzero linear form \(\ell\) on \(H^1(\Qp,V)\) with kernel
the finite line. For a generator \(y_0\) of
\(H^1_f(\Qp,T^\dagger)_{\rm fr}\) define \(d\in E^\times\) by
\begin{equation}\label{bsd:eq:scale}
  L_0(z)=\inv_p(z\cup y_0)=d\,\ell(z).
\end{equation}
In particular \(L_0\) identifies
\(J_*=H^1(\Qp,T)/H^1_f(\Qp,T)\) with \(\cO\).
Indeed integral local duality makes the free quotients unimodular
and the finite lattices are saturated. The duality used throughout is \(\cO\)-linear. A generator of the inverse different
followed by field trace identifies \(E/\cO\) with the
\(\Zp\)-dual of \(\cO\), as an \(\cO\)-module. Hence the finite
Tate and Poitou--Tate pairings give perfect pairings with the
indicated \(\cO\)-duals, by adjunction. Taking limits gives the
compact and discrete versions. On the two compact lattices the
universal coefficient sequence gives perfect duality on free
quotients, since the extra \(\operatorname{Ext}^1\) term is torsion.
This presentation introduces no different in \eqref{bsd:eq:scale}.

Let \(J:\mathcal H\to R\) be any \(R\)-linear lift of \(\ell\).
Use the fibre, meaning the cone shifted by \(-1\),
\[
 \mathcal P_J=\operatorname{Fib}
       \big(C\otimes_\Lambda R\xrightarrow{J\circ\loc_p}R[-1]\big).
\]
The two cohomology groups of its special fibre in degrees one and
two are \(\mathcal S(V)\) and \(\mathcal S(V^\dagger)^\vee\),
where \({}^\vee\) denotes \(E\)-linear dual. The identification in
degree two is the one from compact support proved below.
The connecting map for reduction modulo \(X^2\), identifying
\(X R/X^2R\) with \(E\) by \(X\mapsto1\), gives a pairing
\[
 \beta_J:\mathcal S(V^\dagger)\times\mathcal S(V)\longrightarrow E.
\]
Its determinant uses bases of the two integral Selmer lattices
modulo torsion. The determinant of the empty matrix is one.

\begin{theorem}[Integral coefficient]\label{bsd:th:integral}
The two Selmer ranks agree. Write \(r\) for their common value.
Then \(B_J=J(\loc_p w)\) is regular and belongs to \(X^r R\). One has
the equality of \(\cO\)-submodules of \(E\)
\begin{equation}\label{bsd:eq:integral}
 ([X^r]B_J)\cO =
 \frac{\det\beta_J}{d}\,
 \frac{\mathfrak f(\mathcal X^\dagger)
       \displaystyle\prod_{q\in S_0}\mathfrak f(H^0(\Q_q,A^\dagger))}
      {\mathfrak f(H^0(\Q,A))\,\mathfrak f(H^0(\Q,A^\dagger))}.
\end{equation}
This includes the case of two zero modules. In a free model over
\(R\) after splitting degree zero the coordinates of \(w\) lie in
\(X^{\max(0,r-1)}R\). In particular, this bound holds for \(\loc_p w\)
in \(\mathcal H\).
\end{theorem}

\begin{proof}
Put \(C_*=C\otimes_\Lambda^{\mathbf L}\cO\) at \(X=0\) and set
\[
 K_{\rm loc}=\bigoplus_{q\in S_0}R\Gamma(\Q_q,T),\qquad
 K_f=\bigoplus_{q\in S_0}H^1_f(\Q_q,T)[-1],\qquad
 K_s=\operatorname{Cone}(K_f\to K_{\rm loc}).
\]
The map is defined by truncation since local integral \(H^0\)
vanishes. The only cohomology of \(K_s\) is \(J_*\) in degree one
and \(D=\bigoplus_{q\in S_0}H^2(\Q_q,T)\) in degree two.
The module \(D\) is finite, of length
\(\sum_{q\in S_0}\tau_q^\dagger\), where
\[
 \tau_q^\dagger=\lambda H^0(\Q_q,A^\dagger),\qquad
 \tau^\dagger=\lambda H^0(\Q,A^\dagger),\qquad
 \tau=\lambda H^0(\Q,A).
\]
Indeed the invariants are finite by rational vanishing and the
coefficient sequence, and local duality computes the length.
Choose a retraction \(K_s\to J_*[-1]\) of the truncation inclusion.
It exists since \(\operatorname{Ext}^2_{\cO}(D,J_*)=0\) and is
unique rationally.

Let \(C_f,C_0\) be the fibres of the resulting maps from \(C_*\)
to \(K_s,J_*[-1]\), respectively. The compact support triangle
\[
 R\Gamma_c(G_{\Q,S},T)\longrightarrow C_f
              \longrightarrow K_f\longrightarrow
\]
and Poitou--Tate duality give \(H^2(C_f)=\mathscr B\) and
\(H^3(C_f)=H^0(\Q,A^\dagger)^*\).
In fact the map from \(H^1(K_f)\) to compactly supported \(H^2\)
is dual to localization against those finite subgroups. Their
annihilators are exactly the propagated discrete conditions.
To verify this last assertion, the image of the rational dual
finite space annihilates the compact finite lattice. The full
annihilator is the dual of the free singular quotient, so is
divisible. The rational pairing shows that the included divisible
subgroup has the same corank, proving equality. The real Tate
complex is acyclic for odd \(p\). These applications use
\cite[\S\S 5.1.4--5.1.6 and 5.4.1--5.4.5]{PT} on the finite
quotients, then inverse and direct limits. The inverse systems
of finite cohomology groups satisfy the Mittag--Leffler condition.

Now \(H^1(C_0)=\mathcal S(T)\), \(H^3(C_0)=0\), and the triangle
\(C_f\to C_0\to D[-2]\to\) gives, with \(N=H^2(C_0)\),
\begin{equation}\label{bsd:eq:N}
 0\longrightarrow\mathscr B\longrightarrow N\longrightarrow D
   \longrightarrow H^0(\Q,A^\dagger)^*\longrightarrow0.
\end{equation}
This proves the rational identifications used for \(\beta_J\),
since the central row is an isomorphism on the singular quotient.
In particular a compact support representative for a degree-two
class evaluates by the compact cup product. If
\(i=\lambda(N_{\rm fr}/\mathscr B_{\rm fr})\), then
\begin{equation}\label{bsd:eq:index}
 \lambda(N_{\rm tors})+i
 =\lambda(\mathcal X^\dagger)
       +\sum_{q\in S_0}\tau_q^\dagger-\tau^\dagger .
\end{equation}
Here the map on free parts is injective because the full map is
injective. Its index must be retained even after rationalization.

Use a free model for \(C\)
\[
 \Lambda^a\xrightarrow{d^0(X)}
 \Lambda^{a+n+1}\xrightarrow{A_0(X)}\Lambda^n .
\]
Constant integral changes of basis put \(d^0(0)\) in Smith form
with \(a\) nonzero pivots, by vanishing of \(H^0(\Q,T)\).
For its top square block \(D_*(X)\) one has
\begin{equation}\label{bsd:eq:degreezero}
 v(\det D_*(0))=\tau .
\end{equation}
Indeed the torsion in the cokernel of \(d^0(0)\) is precisely
the torsion in \(H^1(C_*)\), since the next target is free.
This torsion is \(H^0(\Q,A)\) by the coefficient sequence.
Split the degree-zero block over \(R\), using the last \(n+1\)
vectors as complement. Integrality of this splitting over
\(\Lambda\) is unnecessary.

Append to the remaining \(n\) rows the local row \(dJ\circ\loc_p\),
in the coordinate \(L_0\) at zero. Denote the square matrix by
\(P(X)\). The row can be chosen so that \(P(0)\) is integral
and uses the map defining \(C_0\). Indeed that integral map has a
chain representative since the domain is a bounded free complex.
Both central representatives kill the first \(a\) basis vectors
by the nonzero Smith pivots. On the complement the two maps
are rationally homotopic, so their difference is a combination
of the rows of \(A_0(0)\). Subtract that combination of the
corresponding rows over \(R\). This changes neither the determinant
nor the induced map. Consequently
\[
 \ker P(0)=\mathcal S(T)_{\rm fr},\qquad
 \operatorname{coker}P(0)=N .
\]
In particular the two ranks are equal by \eqref{bsd:eq:divdual}
and \eqref{bsd:eq:N}. Expansion along the last row gives
\begin{equation}\label{bsd:eq:minor}
 d B_J=u(X)\frac{\det P(X)}{\det D_*(X)},
       \qquad u(0)\in\cO^\times ,
\end{equation}
where \(u(X)\) comes from the integral choice of basis and signs.
Indeed the degree-zero block contributes its inverse determinant,
and the generic kernel vector of the remaining \(n\) rows has
coordinates their signed maximal minors. Their constant rank
is at most \(n+1-r\). This proves the bound on the coordinates
and regularity, since \(\det D_*(X)\) is a unit in \(R\).

Finally put \(P(0)\) in Smith form over \(\cO\). Its \(r\) zero
rows force order at least \(r\). Degree \(r\) uses all the
nonzero pivots and the determinant of \(P'(0)\) from the kernel
to the free cokernel. This map is the Bockstein, since a constant
lift of a kernel vector has differential \(XP'(0)\) on that vector
modulo \(X^2\). Scaling the target row by \(d\) transports the
fibre and its compact support identification together.
Expressing the Bockstein in \(N_{\rm fr}\) instead of the dual
Selmer lattice \(\mathscr B_{\rm fr}\) multiplies its determinant
by a scalar of valuation \(i\). Thus
\[
 v([X^r]B_J)=v(\det\beta_J)+\lambda(N_{\rm tors})+i-\tau-v(d).
\]
Apply \eqref{bsd:eq:index}. The determinant calculation also holds
when the derivative is singular.
\end{proof}

\section{The local first variation and the height}\label{bsd:sec:jet}

We retain the hypotheses of Section~\ref{bsd:sec:integral}. Assume in
addition that \(V\) is de Rham at \(p\), that
\[
 D_{\rm cris}(V)=D_{\rm cris}(V^\dagger)=0,\qquad
 \dim_E\Fil^0 D_{\rm dR}(V)=1,
\]
and use Bloch--Kato finite conditions. Put
\(D_V=D_{\rm dR}(V)\), \(H=\Fil^0D_V\), \(t_V=D_V/H\).
Fix a section \(\mathfrak s:t_V\to D_V\) and
\(0\ne\alpha\in H\). Take
\[
 \ell=\ell_\alpha=\exp^*/\alpha,\qquad d=d_\alpha
 \quad\text{in \eqref{bsd:eq:scale}.}
\]
The two finite lines are orthogonal complements, and the exponential
is an isomorphism from the tangent quotient onto the finite line,
by \cite[Theorems 1.14--1.15 and Corollary 1.16]{Nek}. Write
\(\log_V\) for its inverse. By exponential adjunction,
\begin{equation}\label{bsd:eq:dalpha}
 d_\alpha=\pm\langle\alpha,\log_{V^\dagger}y_0\rangle .
\end{equation}
We use the dual exponential with the logarithm of the cyclotomic
character, as in \cite[Proposition II.5]{Ber}. In particular
\eqref{bsd:eq:dalpha} involves no division by \(\log_p\gamma\).

\subsection{The two lifts}

For a local finite class \(y\) of \(V^\dagger\), let \(Y_y\) be its
extension of \(E\) by \(V^\dagger\). Write \(Y_y^\dagger=Y_y^\vee(1)\).
Finiteness gives a lift of \(1\) to \(D_{\rm cris}(Y_y)\), unique
and Frobenius fixed since \(D_{\rm cris}(V^\dagger)=0\). Its
annihilator in the dual realizes a section
\(a_y:D_V\to D_{\rm dR}(Y_y^\dagger)\). For \(x\in H^1_f(\Qp,V)\)
put
\begin{equation}\label{bsd:eq:lifts}
 s_y(x)=\exp_{Y_y^\dagger}
 \big(\operatorname{pr}a_y\mathfrak s\log_V(x)\big),
\end{equation}
where \(\operatorname{pr}\) passes to the tangent quotient.
The extension is de Rham, since the defining finite cocycle
splits over \(B_{\rm cris}\). The only crystalline part of
\(Y_y^\dagger\) comes from \(E(1)\), so the same exponential
isomorphism applies. Formula \eqref{bsd:eq:lifts} is the Hodge lift
in \cite[\S2]{Hex} and \cite[(1.1)]{Pol}.

Here are our cochain conventions. Write
\((x\cup y)(g,h)=x(g)(g y(h))\) for evaluation in \(E(1)\).
A lift of \(x\) to \(Y_y^\dagger\) has the form
\begin{equation}\label{bsd:eq:b}
 g\longmapsto\big(x(g),b(g)-x(g)(y(g))\big),
                 \qquad db=-x\cup y .
\end{equation}
Indeed \(g(u,z)=(gu,gz-(gu)(y(g)))\) in the splitting determined
by \(y\). Substitution gives \eqref{bsd:eq:b}. Write \(b_p^0(x,y)\)
for a central cochain giving \eqref{bsd:eq:lifts}.

For \(x\in\mathcal S(V)\) and \(y\in\mathcal S(V^\dagger)\),
there is a unique cohomology class \(\widetilde x\) lifting
\(x\) to \(Y_y^\dagger\) finite everywhere. For existence, the
global obstruction \(x\cup y\) vanishes by local orthogonality
and the injection of \(H^2(G_{\Q,S},E(1))\) into the sum of local
groups by reciprocity. Start with any global lift. At \(q\ne p\)
in \(S_0\) compare it to zero and at \(p\) to \eqref{bsd:eq:lifts}.
The differences are uniquely classes of \(H^1(\Q_q,E(1))\)
since \(H^0(\Q_q,V)=0\). In this last group the finite subgroup
is the kernel of the Kummer valuation. Its image is exactly the
intersection with the finite condition on \(Y_y^\dagger\).
At \(p\) this follows by \(D_{\rm cris}(V)=0\) after tensoring
the extension with \(B_{\rm cris}\). At \(q\ne p\) the local
class \(y_q\) is zero and the extension splits. Now
\[
 H^1(G_{\Q,S},E(1))=\Z[S_0^{-1}]^\times\otimes_{\Z} E
       \xrightarrow{\ (\operatorname{ord}_q)_q\ }E^{S_0}
\]
is an isomorphism by Kummer theory over \(\Q\).
Adjust all valuations at once. This also gives uniqueness.

For \(b\) representing this global lift put
\begin{equation}\label{bsd:eq:hodge}
 h_{\mathfrak s}(y,x)=
       \log_p\big[ b_p^0(x_p,y_p)-b|_p\big].
\end{equation}
This is the Hodge height with dual argument first and idelic
logarithm \(+\log_p\) at \(p\), \(\log_p p=0\), as in
\cite[(1.1)]{Pol}. In \eqref{bsd:eq:hodge} the difference is the
Kummer class of \(s_{y_p}(x_p)-\widetilde x_p\). Only that
difference, not an individual central cochain, is a cocycle in
general. The other local terms vanish for the chosen lift.

\subsection{Comparison of the relative sign}

The inverse action has expansion
\[
 [\Psi(g)]^{-1}=1+X\xi(g)\pmod{X^2},\qquad
                  \xi=-\frac{\log_p\chi_{\rm cyc}}p .
\]
A cocycle \(x+Xt\) modulo \(X^2\) thus satisfies \(dt=-\xi\cup x\).
For \(x\) finite at \(p\) prescribe the first variation of \(J\)
on this local cocycle by
\begin{equation}\label{bsd:eq:jet}
 J(x+Xt)\equiv
 \frac{X}{d_\alpha}\inv_p\big(\xi\cup b_p^0(x,y_0)+t\cup y_0\big)
               \pmod{X^2}.
\end{equation}
We call a lift of \(\ell_\alpha\) satisfying \eqref{bsd:eq:jet}
admissible. This is exactly the prescription of \cite[\S2]{Hex}.
The differential of the first summand is \(\xi\cup x\cup y_0\)
and that of the second is its negative. For \(x\mapsto x+de\)
one can take \(t\mapsto t+\xi\cup e\) modulo a coboundary and
\(b_p^0\mapsto b_p^0-e\cup y_0\). For \(y_0\mapsto y_0+de'\)
one can add \(x\cup e'\) to \(b_p^0\), changing the sum by
\(-d(t\cup e')\). These changes follow from \eqref{bsd:eq:b}.
Changing the representative of the lift over fixed \(x\) adds a
coboundary to \(b_p^0\), since \(H^0(\Qp,V)=0\).
Scaling \(y_0\) scales the expression in parentheses and
\(d_\alpha\) together by functoriality of the lift. The expression
is linear in \(x+Xt\), and on \(Xt\) it gives \(X\ell_\alpha(t)\).
Choosing an \(R\)-basis lifting a basis of the finite line and a
complement therefore gives admissible \(J\).

\begin{proposition}[Comparison of pairings]\label{bsd:prop:height}
For every admissible \(J\) one has, with a single orientation sign,
\[
            \beta_J(y,x)=\pm p^{-1}h_{\mathfrak s}(y,x).
\]
This holds also on classes with zero localization at \(p\).
\end{proposition}

\begin{proof}
Represent a fibre differential by
\((u,v)\mapsto(du,\operatorname{res}u-dv)\) for compact support
and use the same convention after composing with a local row.
At each \(q\in S_0\) choose \(t_q\) with
\(dt_q=-\xi\cup x_q\), possible since rational local \(H^2\)
vanishes. At \(p\) arrange
\[
               J(x_p+Xt_p)=0\pmod{X^2}
\]
by adding a local cocycle to \(t_p\), using surjectivity of
\(\ell_\alpha\). Then a compact support representative mapping to
the Bockstein of \(x\) is
\begin{equation}\label{bsd:eq:rep}
                (\xi\cup x,\ (-t_q)_{q\in S_0}).
\end{equation}
Indeed lift the global cocycle as a constant cochain modulo \(X^2\).
Its differential is \(X\xi\cup x\), and the row on that lift has
linear coefficient \(-\ell_\alpha(t_p)\). This calculation can
be made on cochains by extending the row on local cocycles modulo
\(X^2\), zero on boundaries, to degree-one cochains. Such an
extension exists since \(E[X]/(X^2)\) is self-injective
(the coefficient of \(X\) gives a perfect multiplication pairing).
It represents the given derived row since the local complex is
free in degree one up to quasi-isomorphism. The connecting class
thus has the asserted image from compact support.

Cup \eqref{bsd:eq:rep} with \(y\). The global component satisfies
\(\xi\cup x\cup y=d(\xi\cup b)\). Subtracting this coboundary
in the fibre, the compact trace becomes, up to its orientation,
\begin{equation}\label{bsd:eq:trace}
 \sum_{q\in S_0}\inv_q\big(-t_q\cup y_q-\xi\cup b|_q\big).
\end{equation}
For \(q\ne p\) write \(x_q=de\). Subtracting the coboundary
leaves \(t_q-\xi\cup e\) a cocycle and \(b|_q+e\cup y_q\)
the central cocycle of the lift over zero. The former is exact by
local acyclicity and the latter is zero in cohomology by the
finite condition. The two changes cancel in \eqref{bsd:eq:trace}.

At \(p\) the local finite line is spanned by \(y_0\).
Equation \eqref{bsd:eq:jet} and the zero row condition therefore give
\[
 \inv_p\big(\xi\cup b_p^0(x_p,y_p)+t_p\cup y_p\big)=0.
\]
This is valid for the zero multiple as well, by the split lift
and the coboundary calculation above. Adding this zero to the
term at \(p\) in \eqref{bsd:eq:trace} gives
\(\inv_p(\xi\cup(b_p^0-b|_p))\) for the surviving summand.
Local reciprocity evaluates the cup product with
\(\log_p\chi_{\rm cyc}\) on a Kummer class as its logarithm
up to the fixed reciprocity sign. Now use \eqref{bsd:eq:hodge} and
the definition of \(\xi\). In particular the factor \(p^{-1}\)
comes from the deformation variable.
\end{proof}

\section{The central branch and minimal interpolation}\label{bsd:sec:central}

Let \(f\) be a normalized cuspidal newform of even weight
\(\kappa=2c\ge2\) and arbitrary nebentype. Let \(p\) be any odd prime
at which the local component is supercuspidal. Fix embeddings into
\(\C\) and \(\overline{\Q}_p\), and a coefficient field \(E\) as
above, enlarged when needed. Write \(V_1(f)\) for the
cohomological realization and \(f^*\) for the conjugate newform.
Take
\begin{equation}\label{bsd:eq:central}
 a=c-1,\qquad T=T_{f,{\rm ar}}(1-c),\qquad
 V=V_1(f)^\vee(1-c)=V_1(f^*)(c),\qquad
 V^\dagger=V_1(f)(c),
\end{equation}
where \(T_{f,{\rm ar}}\subset V_1(f)^\vee\) is any stable lattice.
In the central coordinates write \(z^S\) for the transport of
\(z_{S,b}\) from the branch \(b=c-1\bmod(p-1)\).
The set \(S\) contains infinity, \(p\), the level and every ramified
prime. At \(q\ne p\) write
\[
 P_{f,q}(Z)=\det(1-Z\operatorname{Fr}_{q,{\rm geom}}
                           \mid V_1(f)^{I_q}).
\]
The identifications and local polynomials are those of
\cite[(14.10.1)--(14.10.5)]{Ka}. In particular the reciprocal roots
have absolute value \(q^{c-1/2}\) or \(q^{c-1}\) for both forms.
After twisting by \(c\), neither plane has local invariants.
At \(p\) local-global compatibility gives an absolutely irreducible
Weil representation. Its monodromy is zero and its inertia
invariants vanish, since otherwise it would be unramified and
geometrically reducible. This argument also applies to every
character twist. Thus \(D_{\rm cris}\) is zero for both planes
and the Euler factor at \(p\) is one. Their filtration jumps
are \(-c,c-1\) by modular de Rham comparison
\cite[\S\S9.2--9.4]{Ka}. This verifies the local hypotheses
of Sections~\ref{bsd:sec:integral} and~\ref{bsd:sec:jet}.

\subsection{Integral transport from arithmetic index one}

Put \(\Delta=\mu_{p-1}\) and \(\sigma=(-1)^a\). Choose an algebraic
primitive generator \(e^\sigma\) of the \(\sigma\)-line for \(f^*\)
in the Betti lattice transported from \(T(-c)\). The rational sign
line is one-dimensional by \cite[pp.~161--162]{Ka}. One may scale
an algebraic vector to the required valuation, since the algebraic
elements of a finite \(p\)-adic field are dense. Let \(z^{(p)}\)
be Kato's rational cyclotomic class on this vector, transported by
the Tate twist \(c\) and projected to the trivial tame branch
\cite[Theorem 12.5(1)]{Ka}. Only the factor at \(p\) is omitted.
For \(\langle q\rangle=q/\omega(q)\) put
\begin{equation}\label{bsd:eq:ES}
 E_S(X)=\prod_{\substack{q\in S_0\\q\ne p}}
       P_{f,q}\big(q^{-c}[\langle q\rangle]^{-1}\big),
 \qquad z^S=E_S(X)z^{(p)} .
\end{equation}

\begin{proposition}[Central transport]\label{bsd:prop:transport}
Use Theorem~\ref{th:all}.
The generic complex in Section~\ref{bsd:sec:integral} has only a line
in degree one and
\begin{equation}\label{bsd:eq:mc}
 z^S=U(X)w,\qquad U(X)\in\Lambda^\times .
\end{equation}
This holds in generic cohomology for every \(T\) in
\eqref{bsd:eq:central}, also if its reduction has fixed vectors.
\end{proposition}

\begin{proof}
Use the integral change of rings of \cite[\S96.1]{Comp}, whose
calculation does not use residual irreducibility. Take the branch
$b=a\bmod(p-1)$ and apply $[u]\mapsto u^a[u]$ on $\Lambda$.
The coefficient twist is $\omega^{-a}\Psi^{-a}=\chi_{\rm cyc}^{1-c}$,
so the transported representation is \eqref{bsd:eq:central}.
The Euler argument changes from
$q^{-1}\omega(q)^{-a}[\langle q\rangle]^{-1}$ to
$q^{-c}[\langle q\rangle]^{-1}$, giving \eqref{bsd:eq:ES}.
The original sign $(-1)^{\kappa+b}=\sigma$ corresponds to the
negative line after the Tate twist by $c$. Using the same compatible
roots of unity in the twist of \cite[Theorem 12.5(1)]{Ka} transports
the primitive generator, up to a unit, to $e^\sigma$. Thus the
class and inverse determinant basis in Theorem~\ref{th:all} are
transported together by the integral automorphism. This proves
\eqref{bsd:eq:mc} for the actual lattice, without using residual
fixed-vector vanishing or integrality of the unsupported class.
\end{proof}

\subsection{Critical values and nonvanishing of the local class}

Let \(\alpha\in S(f^*)\) be a nonzero algebraic de Rham vector,
used also in \(H=\Fil^0 D_V\), and normalize the period by
\begin{equation}\label{bsd:eq:period}
 \operatorname{per}_{f^*}(\alpha)^\sigma
      =(2\pi i)^{\kappa-1}\Omega^\sigma e^\sigma .
\end{equation}
Here \(i=\sqrt{-1}\) in complex period factors. For
\(1\le j< \kappa\) and \(\chi\) of \(p\)-power conductor \(p^n\)
with \(\chi|_\Delta=\omega^{j-c}\), use the nodes of
\cite[(2.5)--(2.7)]{Hex}
\begin{equation}\label{bsd:eq:nodes}
 X_{j,\chi}=\gamma^{j-c}\chi^{-1}(\gamma)-1,\qquad
 A_{j,\chi}=\frac{p^{nj}}{\tau(\chi)}
   \left[\frac{(j-1)!\,L^{(p)}(f,\chi,j)}
               {(2\pi i)^j\Omega^\sigma}\right]_p .
\end{equation}
The bracket uses the chosen \(p\)-adic embedding.
The Gauss sum \(\tau(\chi)\) is the \(p\)-adic image of
\(\sum_{u\bmod p^n}\chi(u)\exp(2\pi i u/p^n)\).
Use the actual conductor and \(p^n=\tau(1)=1\) at the trivial
character. The superscript omits the factor at \(p\).
Every sign \((-1)^{\kappa-j-1}\chi(-1)\) is \(\sigma\). Hence
\cite[Theorem 12.5(1)]{Ka} applied to \(f^*\) gives algebraicity,
since the complex power \((2\pi i)^{\kappa-j-1}\) there divided by
the period coefficient in \eqref{bsd:eq:period} gives
\((2\pi i)^{-j}/\Omega^\sigma\).

Since all \(P_{f,q}(q^{-c})\ne0\), define
\begin{equation}\label{bsd:eq:localz}
 z_p=\loc_p z^{(p)}=E_S(X)^{-1}\loc_p z^S\in\mathcal H .
\end{equation}
The inverse is taken over \(R\). In particular
\begin{equation}\label{bsd:eq:centre}
             A_{c,1}=a!\,\ell_\alpha(z_p\bmod X)
\end{equation}
by the same reciprocity law with the trivial character.

We prove nonvanishing at the central weight.
By \cite[Theorem 13.5(2)]{Ka} for the set \(\{p\}\),
infinitely many finite characters \(\chi\) trivial on \(\Delta\)
have \(L^{(p)}(f,\chi,c)\ne0\). At twist \(\kappa-c=c\), the sum
weighted by \(\chi\) in the reciprocity law selects the
\(\chi^{-1}\)-component of the transported class. Its input
sign is \((-1)^{c-1}\). Thus the local class before completion
has nonzero specialization at infinitely many
\([u]\mapsto\chi^{-1}(u)\). An annihilator in
\(\Lambda[1/p]\) would vanish at all these characters, impossible
for a nonzero element by Weierstrass preparation. The resulting
free cyclic submodule survives localization at \((X)\) and
flat completion. Hence \(z_p\ne0\). No evaluation of an arbitrary
formal series in \(R\) at a noncentral character is used.

\subsection{The prescribed interpolation for arbitrary reduction}

Write \(F(X)\) for Fan's critical interpolation
\cite[(11.5)--(11.7)]{Fan} at multiplicative coordinate
\(\gamma^a(1+X)\) and component \(\eta=\omega^a\), scaled to
\eqref{bsd:eq:period}. Indeed
\(x^{j-1}\chi^{-1}|_\Delta=\eta\) and
\((-1)^{j-1}\chi(-1)=\sigma\). Propositions 2.4 and 11.1 of
\cite{Fan} use one period of this sign. Its ratio to ours is
algebraic by comparing one nonzero central twist, so one scaling
works for all nodes. These propositions use a signed modular
symbol for a newform and do not require residual irreducibility.
They give a nonzero analytic function with the values
\eqref{bsd:eq:nodes} and growth
\(\|F\|_\rho=O((1-\rho)^{1-\kappa})\) on Gauss discs near the
boundary. The coefficients lie in a fixed finite extension by the
signed symbol construction. We may enlarge \(E\) throughout,
extending all lattices. Fitting ideals commute with that extension,
and equality of original ideals descends by faithful flatness.

Here is an equivalent way to recover this \(F\) using only
\eqref{bsd:eq:nodes}. For \(0\le i\le \kappa-2\) and \(\zeta\) of
\(p\)-power order let \(A_i(\zeta)=A_{i+1,\chi}\), with
\(\chi^{-1}(\gamma)=\zeta\) and the prescribed tame part. Put
\[
 \begin{aligned}
 S_{i,m}(Z)&=\frac1{p^m}\sum_{b=0}^{p^m-1}
       \sum_{\operatorname{ord}(\zeta)=p^m}
                    A_i(\zeta)\zeta^{-b} Z^b\qquad(m\ge1),\\
 H_m(Z)&=\frac{p^m\log_p Z}{Z^{p^m}-1},\qquad
 Y_i=\gamma^{a-i}(1+X),\qquad w_X=a+\log_p(1+X)/p .
 \end{aligned}
\]
Remove the removable singularities of \(H_m\). Then
\begin{equation}\label{bsd:eq:F}
 F(X)=\sum_{i=0}^{\kappa-2}
 \left(\prod_{\substack{0\le j\le \kappa-2\\j\ne i}}\frac{w_X-j}{i-j}\right)
 \left(A_i(1)H_0(Y_i)+\sum_{m\ge1}H_m(Y_i)S_{i,m}(Y_i)\right).
\end{equation}
In fact the polynomials of \cite[(11.2)--(11.4)]{Fan} have degree
less than \(p^m\), give \(A_i\) at primitive roots by the finite
character calculation and vanish on lower levels by the zero
fibre sums. Fourier inversion gives the displayed \(S_{i,m}\).
Their coefficients are uniformly bounded by the symbol estimate
there. Dividing \(S_{i,m}\) by \(Z^{p^{m-1}}-1\) preserves this
bound, since its coefficients are finite partial sums. The
remaining cyclotomic polynomial in the denominator of \(H_m S_{i,m}\)
has Gauss norm at least \(|p|_p\) on discs about \(1\). Thus the
terms converge uniformly to zero on strict closed discs, as in
\cite[Proposition 11.1]{Fan}. The actual conductor at \(\zeta=1\)
is handled separately by \(A_i(1)\).

Let \(m=\operatorname{ord}_X(z_p)\), \(\widetilde z=X^{-m}z_p\)
and \(\bar z=\widetilde z\bmod X\ne0\). For any admissible
\(J\) define
\begin{equation}\label{bsd:eq:C}
 (h,C_{\mathfrak s}(X))=
 \begin{cases}
 (m,\,a!X^m\ell_\alpha(\bar z)),&\ell_\alpha(\bar z)\ne0,\\
 (m+1,\,a!X^{m+1}[X]J(\widetilde z)),&\ell_\alpha(\bar z)=0 .
 \end{cases}
\end{equation}
As usual, \([X^j]\) denotes the coefficient of \(X^j\). In the
second line \eqref{bsd:eq:jet} fixes the coefficient, possibly zero.
This specification only uses the local class and section.
Set
\begin{equation}\label{bsd:eq:D}
 D_c(X)=\log_p(1+X)
 \prod_{\substack{1\le j<\kappa\\j\ne c}}
       \frac{\log_p(1+X)-(j-c)p}{(c-j)p}.
\end{equation}
The minimal interpolation in the sense of
\cite[(2.12)--(2.13)]{Hex} is
\begin{equation}\label{bsd:eq:minimal}
 \begin{aligned}
 Q_{\min}&=\left[(C_{\mathfrak s}-F)/D_c\right]_{<h},&
 F_{\min}&=F+D_c Q_{\min},\\
 L^{\min}_{p,\mathfrak s}(f,s)&=
 F_{\min}\big(\exp(p(s-c))-1\big).
 \end{aligned}
\end{equation}
Truncate at degrees strictly less than \(h\), taking zero for
\(h=0\). No rank or regulator occurs in this definition.

\begin{proposition}\label{bsd:prop:interpolation}
For any residual representation, \(F_{\min}\) is nonzero, has
the values and growth above and is the unique correction by
\(D_c\) times a polynomial of degree \(<h\) with Taylor expansion
\(C_{\mathfrak s}\) modulo \(X^{h+1}\). In the central completion
one has
\begin{equation}\label{bsd:eq:rows}
 \{a!J(z_p): J\text{ admissible}\}
      =C_{\mathfrak s}+X^{h+1}R,\qquad
                    F_{\min}\in C_{\mathfrak s}+X^{h+1}R .
\end{equation}
\end{proposition}

\begin{proof}
The zero set of \(D_c\) consists of the simple nodes
\eqref{bsd:eq:nodes} by the kernel of the logarithm. Also
\(D_c=X+O(X^2)\) and \(C_{\mathfrak s}(0)=F(0)\) by
\eqref{bsd:eq:centre}. Division gives the unique polynomial and
the central congruence. Each logarithmic factor has Gauss norm
\(O((1-\rho)^{-1})\), so the correction respects the growth.
Nonzero critical values ensure nonvanishing. This proves the
analytic assertion by the prescription in \cite[\S2.7]{Hex},
without applying a theorem restricted to irreducible reduction.

One inclusion in \eqref{bsd:eq:rows} follows from \eqref{bsd:eq:C}.
For the other, extend \(\widetilde z\) to a basis of \(\mathcal H\).
Changing \(J(\widetilde z)\) by any element of \(X^{h+1-m}R\)
realizes every desired tail since \(a!\) is invertible in \(E\).
When \(h=m+1\) this preserves the entire first variation.
When \(h=m\) take the other basis vector to lift the finite line
and leave its value fixed. In that case the change on an element
reducing to the finite line is divisible by \(X^2\) as well.
Thus all the changes are admissible.
\end{proof}

\section{Forward divisibility and the finite criterion}\label{bsd:sec:forward}

For the converse it is useful to retain the forward divisibility
alone, for globally reducible residual semisimplification. The
following calculation uses Theorems~\ref{th:forward} and~\ref{th:test},
not the unit assertion of Theorem~\ref{th:all}. We give the argument on the central
branch, so that both the loss in the leading ideal and a finite
test for its absence can be read in the coordinates of the formula.

Use \eqref{bsd:eq:central} and \eqref{bsd:eq:ES}. For each \(T\) use a
primitive input of sign \((-1)^{c-1}\) on \(T(-c)\). This is the
negative line of the Betti lattice after the twist. Write
\(C(T)=C\) as in Section~\ref{bsd:sec:integral}. Enlarge the residue
field \(\mathbf k\) to split the two constituents if necessary
and put \(\bar\Lambda=\mathbf k[[X]]\).

\begin{proposition}\label{bsd:prop:forward}
The generic cohomology is a line in degree one and
\begin{equation}\label{bsd:eq:integralityonly}
             z^S=U(X) w,\qquad 0\ne U(X)\in\Lambda .
\end{equation}
The ideal \((U)\) is independent of the stable lattice with its
primitive input and of extra Euler deletions.
There is a stable lattice \(T_*\) whose reduction \(M\) is a
nonsplit extension of the even character by the odd character.
For this lattice let
\[
 \begin{gathered}
 d_*=\operatorname{length}_{\bar\Lambda}
            H^2(G_{\Q,S},M\otimes_{\mathbf k}\bar\Lambda(\Psi^{-1})),\\
 z_{*,n}\in H^1(G_{\Q,S},M\otimes_{\mathbf k}
                      (\bar\Lambda/X^n)(\Psi^{-1}))
 \end{gathered}
\]
be the residual length and the reduction of its supported class.
The length is finite and the reduction is defined. One has
\begin{equation}\label{bsd:eq:finite}
                 U\in\Lambda^\times
           \quad\Longleftrightarrow\quad z_{*,d_*+1}\ne0 .
\end{equation}
\end{proposition}

\begin{proof}
Apply the integral change of rings of Proposition~\ref{bsd:prop:transport}
without invoking its unit conclusion. Theorem~\ref{th:forward} on
the branch $b=c-1\bmod(p-1)$ gives the generic line, integrality of
the determinant coordinate, lattice independence and the oriented
lattice. Its proof gives the same statements after Tate transport.
The coordinate $[\exp(p)]-1$ differs from $[1+p]-1$ by a change of
parameter with unit linear coefficient; the exponent of $X$ in the
residual cokernel is unchanged. The shorter test in
Theorem~\ref{th:test} gives \eqref{bsd:eq:finite}, including the finite
procedure for computing $d_*$.
\end{proof}

\section{The central coefficient and the Kato class}\label{bsd:sec:coefficient}

Take the notation of Section~\ref{bsd:sec:central}. For \(q\ne p\)
and arithmetic Frobenius \(F_q\) define the local ideals
\begin{equation}\label{bsd:eq:tam}
 \begin{aligned}
 \mathfrak c_q(T^\dagger)
   &=\mathfrak f\big((H^1(I_q,T^\dagger)_{\rm tors})^{F_q=1}\big),\\
 \mathfrak c_p(T^\dagger,\alpha)
   &=d_\alpha^{-1}\mathfrak f(H^0(\Qp,A^\dagger)).
 \end{aligned}
\end{equation}
The second ideal uses the specified de Rham basis. At \(q\ne p\)
the torsion group before taking invariants is finite. Indeed the
coefficient sequence identifies it with the quotient of
\((A^\dagger)^{I_q}\) by \((V^\dagger)^{I_q}/(T^\dagger)^{I_q}\).
For finiteness, take finitely many inertia elements cutting out
the invariant vector space, and consider the map with components
\(g-1\) on a complement. It is injective, so the vectors with
all these differences integral are contained in a lattice.
Modulo the projection of the original lattice this leaves only
a finite group. At a prime where \(T^\dagger\) is unramified
the quotient is zero.

\begin{lemma}\label{bsd:lem:tame}
For \(q\ne p\) one has
\[
 \mathfrak f(H^0(\Q_q,A^\dagger))
          =P_{f,q}(q^{-c})\,\mathfrak c_q(T^\dagger).
\]
\end{lemma}
\begin{proof}
On \((V^\dagger)^{I_q}\) the map \(1-F_q\) is invertible.
It is therefore surjective on the divisible quotient by
\((T^\dagger)^{I_q}\), with kernel of Fitting ideal
\(\det(1-F_q)\cO\) by Smith form. Taking invariants in the
preceding coefficient sequence is consequently exact on the right.
Replacing \(F_q\) by its inverse in this determinant changes it
by a unit because it preserves the lattice in both directions.
Geometric Frobenius on \(V_1(f)(c)\) contributes the factor
\(q^{-c}\), giving the result.
\end{proof}

Define a fractional ideal and a height matrix by
\begin{gather}
 \mathfrak A_\alpha(T)
  =
 \frac{\mathfrak f(\mathcal X^\dagger)\,
              \mathfrak c_p(T^\dagger,\alpha)
              \prod_{q\ne p}\mathfrak c_q(T^\dagger)}
      {\mathfrak f(H^0(\Q,A))\,\mathfrak f(H^0(\Q,A^\dagger))},
       \label{bsd:eq:arith}\\
 B_{\mathfrak s}
  =\big(h_{\mathfrak s}(y_i,x_j)\big)_{1\le i,j\le r},
 \qquad R_{\mathfrak s,\log}(T)=\det B_{\mathfrak s}.
 \label{bsd:eq:reg}
\end{gather}
Here \(x_j,y_i\) are respectively bases of the free quotients
of \(\mathcal S(T),\mathcal S(T^\dagger)\). Use these same bases
for every section. The ideal \(\mathfrak A_\alpha(T)\) is nonzero.

\begin{theorem}[Selmer coefficient formula]\label{bsd:th:coefficient}
Use the supported determinant input of Proposition~\ref{bsd:prop:transport}.
For every section \(\mathfrak s\) and any stable lattice,
\begin{equation}\label{bsd:eq:general}
 \begin{aligned}
 \ord_{s=c}L^{\min}_{p,\mathfrak s}(f,s)&\ge r,\\
 \frac{(L^{\min}_{p,\mathfrak s})^{(r)}(f,c)}{r!}\,\cO
   &=(c-1)!R_{\mathfrak s,\log}(T)\,
                        \mathfrak A_\alpha(T).
 \end{aligned}
\end{equation}
In particular the order is exactly \(r\) if and only if the height
is perfect. In weight two take the inertia-polar section. Using
\cite[Theorem 1.1]{Pol}, the order is then exactly \(r\) for all
the forms under consideration.
\end{theorem}

\begin{proof}
Choose an admissible row realizing the Taylor expansion of \(F_{\min}\)
in \eqref{bsd:eq:rows}. Equations \eqref{bsd:eq:mc} and \eqref{bsd:eq:localz}
then give
\begin{equation}\label{bsd:eq:factor}
 F_{\min}(X)=a!\frac{U(X)}{E_S(X)} B_J(X)
             \quad\text{in }R .
\end{equation}
By Theorem~\ref{bsd:th:integral} the coefficients below \(r\) vanish.
By Proposition~\ref{bsd:prop:height},
\[ \det\beta_J=(\pm1)^r p^{-r}\det B_{\mathfrak s}. \]
On changing variables one has
\[
 [ (s-c)^r ] L^{\min}_{p,\mathfrak s}(f,s)
                 =p^r[X^r]F_{\min}(X).
\]
The two powers of \(p\) cancel. The value \(U(0)\) is an integral
unit. Lemma~\ref{bsd:lem:tame} cancels precisely \(E_S(0)\) in
\eqref{bsd:eq:integral} after division in \(E\). Treating the individual
Euler factors as integral units could change the result.
The remaining \(p\)-term is \(d_\alpha^{-1}\mathfrak f(H^0(\Qp,A^\dagger))\).
This proves \eqref{bsd:eq:general}, retaining \(a!=(c-1)!\) even when
\(p\mid a!\).

The polar choice uses the reduced set of fixed lines
of nonidentity projective inertia elements, transported to the
de Rham plane over a splitting field. If \(H\) is outside this
set, average the sections with these images, once per line.
If \(H\) belongs to the set, take the other common fixed line
of its stabilizer. This descends by \cite[Theorem 1.1(a)]{Pol}.
For \(c=1\) our representation is continuous, odd, unramified
outside a finite set, and de Rham of supercuspidal type with
jumps \(-1,0\). Oddness follows also from
\cite[(14.10.2)]{Ka} and the even parity of the nebentype.
The rational conditions defining \(\mathcal S\) are exactly those
in \cite{Pol}, including the unramified conditions away from \(p\).
Its Theorem 1.1(b) therefore gives perfection of \eqref{bsd:eq:hodge}.
It imposes no hypothesis on the residual image. Its proof for the
full Selmer spaces uses \cite[Theorem 1.1]{Fin}, as explained in
\cite[\S\S1.6 and 3.1]{Pol}. In particular the coefficient formula
\eqref{bsd:eq:general} for an arbitrary section does not require
this finiteness input, whereas deducing weight-two perfection
by \cite[Theorem 1.1(b)]{Pol} does. For \(c>1\) that assertion
is not used.
\end{proof}

\subsection{Vanishing of the central coefficient}

In all weights \(h\ge r\). Indeed \(m\ge\max(0,r-1)\) by
Theorem~\ref{bsd:th:integral} and \eqref{bsd:eq:mc} and \eqref{bsd:eq:localz}
with the unit at the central point understood over \(E\).
If \(h=m<r\), the first line of \eqref{bsd:eq:C} gives a nonzero
coefficient below \(r\), a contradiction. If one height is perfect
then \(h=r\), since \(F_{\min}\equiv C_{\mathfrak s}\bmod X^{h+1}\)
has order \(r\) for that section and \(h\) is independent of the
section. For any perfect height the coefficient in
\eqref{bsd:eq:C} is nonzero.

More generally, if \(C_{\mathfrak s}\ne0\), the first nonzero
coefficient in the analytic variable is
\(p^h[X^h]C_{\mathfrak s}\) in degree \(h\).
If \(C_{\mathfrak s}=0\), put \(b_j=[X^j](F/D_c)\). Then
\begin{equation}\label{bsd:eq:fallback}
 n=1+\min\{j\ge h:b_j\ne0\},\qquad
 [ (s-c)^n ]L^{\min}_{p,\mathfrak s}(f,s)=p^n b_{n-1}.
\end{equation}
In fact \(F(0)=0\) here. At zero \eqref{bsd:eq:minimal} gives
\(F_{\min}=D_c\sum_{j\ge h}b_jX^j\). The minimum exists by
nonvanishing, and \(D_c\) starts with \(X\). This also explains
the distinction between the degree-\(r\) assertion and an exact
order assertion for a general section.

\section{A simultaneous formula for the global class}\label{bsd:sec:vector}

The last row of the determinant gives more information than the
ideal of a scalar coefficient. In particular one can distinguish
vanishing of the global leading class from vanishing of its
localization.

For \(r>0\) put
\begin{equation}\label{bsd:eq:leadingclass}
 Z_{r-1}=\operatorname{sp}_{X=0}\big(X^{1-r}z^{(p)}\big),\qquad
 \mathbf L^\dagger_i=\langle\alpha,
                   \log_{V^\dagger}(\loc_p y_i)\rangle .
\end{equation}
Here the division is in the completed global cohomology and
\(\mathbf L^\dagger\) denotes the resulting column. Use
\(\mathbf Z_{r-1}\) for the coordinates of \(Z_{r-1}\) in the
basis \(x_j\).

\begin{theorem}[Cofactor formula]\label{bsd:th:vector}
Under the hypotheses of Theorem~\ref{bsd:th:coefficient}, fix all
bases and the primitive input. There is a generator
\(\eta\) of \(\mathfrak A_\alpha(T)\) independent of the section,
such that for every \(\mathfrak s\)
\begin{equation}\label{bsd:eq:uniform}
       [ (s-c)^r ]L^{\min}_{p,\mathfrak s}(f,s)
             =a!\,\eta\,\det B_{\mathfrak s}.
\end{equation}
For \(r>0\) the class in \eqref{bsd:eq:leadingclass} is defined,
belongs to \(\mathcal S(V)\), and satisfies
\begin{equation}\label{bsd:eq:vector}
      p^{r-1}\mathbf Z_{r-1}
        =\pm\eta\,\operatorname{adj}(B_{\mathfrak s})
                              \mathbf L^\dagger .
\end{equation}
The sign is fixed by conventions. The adjugate of a one-by-one
matrix is \((1)\), even for a zero entry.
\end{theorem}

\begin{proof}
Over \(R\), split degree zero as in Theorem~\ref{bsd:th:integral}.
In this model \(H^1\) is the kernel in a free module. It embeds
in generic cohomology and is saturated over \(R\), since its
quotient is a submodule of a free module. The bound on the
maximal minors and \eqref{bsd:eq:mc} give the required divisibility
of \(z^{(p)}\) in this kernel. The specialization of the divided
class is in the kernel at zero. Its image under
\(\ell_\alpha\circ\loc_p\) vanishes because
\(J(z_p)\in X^r R\) for every admissible row by
Theorem~\ref{bsd:th:integral}. This proves the Selmer condition.

Fix the free model, bases, degree-zero splitting, and a single
integral representative of the central map to \(J_*[-1]\) in the
coordinate \(L_0\). As in the proof of \eqref{bsd:eq:minor}, all
normalized rows \(d_\alpha J\circ\loc_p\) can be represented on
the complement with this same constant row. Call the row \(M(X)\).
For a constant linear form \(L\) on the degree-one complement,
replace it by
\[
                   M(X)+tX L,\qquad t\in E .
\]
Denote by \(\beta_t\) the connecting matrix for this square
presentation with the original identification of its special fibre.
There is a scalar \(\kappa_0\in E^\times\), independent of the
chosen admissible row, \(L\) and \(t\), such that
\begin{equation}\label{bsd:eq:perturb}
 [X^r]\big(d_\alpha J(z_p)+tX L(z^{(p)})\big)
     =\kappa_0\det\beta_t,\qquad
 \kappa_0\cO=d_\alpha\mathfrak A_\alpha(T).
\end{equation}
Here \(L\) is applied to the vector of coordinates in the fixed
model. To check the uniformity, expand the determinant in the
new last row. The cofactor vector still represents \(w\) with
the same factor \(u(X)/\det D_*(X)\) in \eqref{bsd:eq:minor}.
Multiply by \(U(X)/E_S(X)\) to obtain \(z^{(p)}\).
In degree \(r\) all those factors contribute only their constants
since the constant matrix, still of corank \(r\), is unchanged.
Fix Smith bases for that matrix once. The product of its nonzero
pivots, both determinants of basis changes, and the comparison
of its free cokernel with the dual Selmer lattice are now fixed.
Only the derivative from kernel to free cokernel depends on the
new row. These observations give the scalar in \eqref{bsd:eq:perturb},
whose ideal follows from \eqref{bsd:eq:index}, \eqref{bsd:eq:degreezero}
and Lemma~\ref{bsd:lem:tame}. This argument never divides by a
height determinant.

Write \(\epsilon=\pm1\) for the sign in
Proposition~\ref{bsd:prop:height}. At \(t=0\) the connecting matrix
is \(\epsilon B_{\mathfrak s}/p\). Scaling the row by
\(d_\alpha\) leaves this matrix unchanged under the compact
support identification. Using \eqref{bsd:eq:rows} and changing the
variable gives \eqref{bsd:eq:uniform} with
\(\eta=\epsilon^r\kappa_0/d_\alpha\). This works also in rank zero.

For \(r>0\), the class of the last target basis vector in the
rational cokernel pairs with \(y_i\) as
\(\pm\mathbf L^\dagger_i/d_\alpha\), with a common sign.
Indeed take a local cocycle \(v_p\) with \(L_0(v_p)=1\).
The compact support class with global component zero and local
component \(v_p\) at \(p\), zero elsewhere, maps to that target
class. Its pairing is, up to sign, \(\inv_p(v_p\cup\loc_p y_i)\).
The latter is the coefficient of \(\loc_p y_i\) in the line
spanned by \(y_0\), which gives the stated value by
\eqref{bsd:eq:dalpha} and adjunction. Consequently, for
\(l^{\rm t}=(L(x_1),\ldots,L(x_r))\),
\[
 \beta_t=\epsilon p^{-1}B_{\mathfrak s}
                \ \pm\ t\,d_\alpha^{-1}\mathbf L^\dagger l^{\rm t}.
\]
For any square \(B\) one has
\(\det(B+tuv^{\rm t})=\det B+t v^{\rm t}\operatorname{adj}(B)u\)
by multilinearity. Comparing the coefficients of \(t\) in
\eqref{bsd:eq:perturb} now gives
\[
 L(Z_{r-1})=\pm p^{1-r}\eta\,
           l^{\rm t}\operatorname{adj}(B_{\mathfrak s})
                             \mathbf L^\dagger .
\]
All linear forms on the Selmer space extend to this complement.
This proves \eqref{bsd:eq:vector}.
\end{proof}

In particular, if the height is perfect and the localization on
the dual Selmer group is nonzero, the global class has order exactly
\(r-1\) in the completed cohomology. Indeed the column in
\eqref{bsd:eq:leadingclass} is nonzero by exponential comparison.
Its product with the invertible adjugate is nonzero, and reduction
of a kernel vector modulo \(X\) is injective on the quotient
of that kernel by \(X\) by saturation. The assertion does not
require the localization of \(Z_{r-1}\) itself to be nonzero.

\part{Arithmetic formulas and their converse}
\section{The N\'eron normalization and elliptic BSD}\label{bsd:sec:curves}

Let \(E/\Q\) be an elliptic curve at an odd prime \(p\) of
supercuspidal type. Use its weight-two newform by modularity.
Take \(T=T_p E\), with \(T^\dagger=T\) by the principal
polarization, and take a N\'eron differential \(\alpha\). Use the finiteness result cited in Section~\ref{bsd:sec:main}
to identify the Selmer lattices with Mordell--Weil completions.

\subsection{Betti and de Rham coordinates}

Let \(a^+\) be a primitive generator of
\(H_1(E(\C),\Z)^+\) with \(\Omega_0=\int_{a^+}\alpha>0\).
Use the dual generator on the plus cohomology line.
It is primitive at \(p\), since the projections onto the two
signs are integral for odd \(p\). Transport all realizations
by the same rational modular parametrization. More explicitly,
pullback identifies \(H^1(E)\) rationally with the newform
constituent and passage to the newform quotient is an isomorphism
on this constituent. Use the image of \(T_pE\) under this comparison
after the Tate twist, the image of its Betti generator, and the
image of \(\alpha\) under the de Rham comparison. In weight two
the period map is integration of the differential
\cite[\S4.10 and \S9.2]{Ka}. Functoriality gives
\[
       (2\pi i)\Omega^+=\Omega_0,\qquad
 A_{1,\chi}=\frac{p^n}{\tau(\chi)}
                \left[\frac{L(E,\chi,1)}{\Omega_0}\right]_p
                  \quad(\chi|_\Delta=1).
\]
This is the normalization of \cite[\S3.1]{Hex}. A rational
rescaling of the comparison acts on both vectors. The transported
lattice need not be the lattice cut out by integral modular curve
cohomology. Proposition~\ref{bsd:prop:transport} applies to this very
lattice, so no condition on the Manin constant is used.
The full real period is \( \#\pi_0(E(\R))\,\Omega_0\),
with multiplier one or two.

The data may here be taken over \(\Qp\). For the Fourier series
this follows also from \eqref{bsd:eq:F}. Use the parametrization
from \(X_0(N)\) for \(N\) the conductor of \(E\).
Differences of cusps have torsion image on \(E\). Indeed for
a prime \(v\equiv1\bmod N\), \(T_v\) acts by \(v+1\) on cusps.
Its representatives of determinant \(v\) reduce modulo \(N\)
to upper unipotents, and making an image column primitive can
only divide it by \(v\). This preserves the cusp by the description
of cusps by primitive columns modulo \(N\) up to the upper triangular
action and sign. On the newform quotient \(T_v\) acts by
\(a_v\), and \(v+1-a_v=\#E(\mathbf F_v)>0\). Thus multiplication
on \(E\) by this integer makes each image path closed.
Pullback by multiplication scales the differential by the same
integer. Adding the conjugate path projects twice to the plus
part, so the plus modular symbols divided by \(\Omega_0\) are
rational. Hence the finite character values are Fourier
sums of rational numbers by \cite[(2.12)--(2.14)]{Fan}, and
inverse Fourier transformation gives coefficients in \(\Qp\).
The local class, row prescription, and polar section are defined
over \(\Qp\).

\subsection{The Selmer groups and their torsion}

For \(A=E[p^\infty]\) the discrete Selmer group is the usual
\(p^\infty\)-Selmer group. At \(p\) the finite rational subspace
is the Kummer space, and its logarithm is the usual elliptic
logarithm by \cite[Example 3.11, (3.11.1)--(3.11.2)]{BK}.
On compact cohomology the Kummer subgroup is saturated, since
its quotient is a Tate module. Its discrete counterpart is the
image of the rational subspace by the Kummer maps. At \(q\ne p\)
one has \(E(\Q_q)\otimes\Qp/\Zp=0\) because there is an open
pro-\(q\) subgroup of finite index. The whole compact group is
finite in degree one there, hence equals its saturated Kummer
subgroup. The real condition is vacuous. Outside \(S\) a discrete
class with these conditions is unramified, as required for
\(G_{\Q,S}\).
The Kummer sequences now give
\[
 \begin{gathered}
 0\to E(\Q)\otimes\Qp/\Zp\to\mathcal S(A)
       \to\Sha(E/\Q)[p^\infty]\to0,\\
 0\to E(\Q)\otimes\Zp\to\mathcal S(T)
       \to T_p\Sha(E/\Q)\to0 .
 \end{gathered}
\]
For the second sequence take the inverse limit of the finite
Kummer sequences. The groups of local Kummer images form
surjective systems, the finite-level global groups satisfy
Mittag--Leffler and the compact local conditions are exactly the
limits just described. Finiteness gives
\[
 \mathcal X^\dagger=\Sha(E/\Q)[p^\infty],\qquad
 \mathcal S(T)=E(\Q)\otimes\Zp,\qquad
 H^0(\Q,A)=E(\Q)[p^\infty].
\]
Thus \(r=\operatorname{rank}E(\Q)\), and integrally the two
global denominators together give \(\# E(\Q)_{\rm tors}^2\)
up to a \(p\)-unit.

\subsection{All finite places}

Let \(c_q(E)=[E(\Q_q):E_0(\Q_q)]\), with \(E_0\) the points
reducing to the identity component of the N\'eron model.
For \(q\ne p\), the kernel of reduction is pro-\(q\) and the
connected smooth special fibre has \(qP_{f,q}(q^{-1})\)
rational points. This count follows from \(q+1-a_q\) at good
reduction, \(q-1\) or \(q+1\) for a split or nonsplit torus,
and \(q\) for the additive group. Hence
\[
 v_p(\#E(\Q_q)[p^\infty])
         =v_p(c_q(E)P_{f,q}(q^{-1})).
\]
Lemma~\ref{bsd:lem:tame} shows that \(\mathfrak c_q(T)=c_q(E)\Zp\).

At \(p\) put \(\log_\alpha E(\Qp)=p^l\Zp\). By
\eqref{bsd:eq:dalpha} and Kummer comparison,
\(d_\alpha\Zp=p^l\Zp\). The measure of \(E(\Qp)\) for
\(|\alpha|_p\), normalized by \(\operatorname{vol}(\Zp)=1\),
can be computed in two ways. The connected fibre is additive
because the representation is supercuspidal, so it has \(p\)
rational points. Each residue tube has measure \(p^{-1}\)
in a smooth coordinate, and there are \(c_p(E)\) cosets
of \(E_0(\Qp)\). On the other hand the logarithm preserves
measure on a sufficiently small open subgroup, has image
\(p^l\Zp\) on the whole group, and has kernel the torsion
subgroup. Comparison yields
\begin{equation}\label{bsd:eq:volume}
           c_p(E)=\# E(\Qp)_{\rm tors}\,p^{-l},
 \qquad \mathfrak c_p(T,\alpha)=c_p(E)\Zp .
\end{equation}
In the ideal equality, only the \(p\)-primary part of the torsion
contributes. The calculation applies at \(3\) even if the
logarithm lattice differs from \(p\Zp\).

\begin{corollary}[Elliptic leading term]\label{bsd:cor:ell}
Under the conventions of Section~\ref{bsd:sec:main}, put
\[
        \mathcal A_E=
        \frac{\#\Sha(E/\Q)[p^\infty]\prod_{q<\infty}c_q(E)}
             {\#E(\Q)_{\rm tors}^2}.
\]
Let \(P_1,\ldots,P_r\) be a basis of \(E(\Q)\) modulo torsion and
\(B=(h_{\rm pol}(P_i,P_j))_{i,j}\) and
\(R_{\rm pol,\log}(E)=\det B\). Then
\begin{equation}\label{bsd:eq:ell}
 \ord_{s=1}L^{\min}_{p,{\rm pol}}(E,s)=r,\qquad
 \frac{(L^{\min}_{p,{\rm pol}})^{(r)}(E,1)}{r!}
              \ \sim_p\ \mathcal A_E\det B .
\end{equation}
Here \(\sim_p\) denotes equality up to \(\Zp^\times\).
For \(r=0\), the left coefficient is
\([L(E,1)/\Omega_0]_p\) and the regulator is one.
\end{corollary}

\begin{proof}
The calculations above give
\(\mathfrak A_\alpha(T)=\mathcal A_E\Zp\).
Theorem~\ref{bsd:th:coefficient} with \(a=0\) gives both assertions.
For \(r=0\) use \eqref{bsd:eq:centre} and \eqref{bsd:eq:minimal}.
\end{proof}

\subsection{Orders of the localized class}

For \(r>0\) let
\(\mathbf l=(\log_\alpha P_i)_{1\le i\le r}\) be a column.
It is nonzero since the local logarithm kills only torsion and
\(E(\Q)\hookrightarrow E(\Qp)\) is injective.
Equation \eqref{bsd:eq:vector} and the polarization give, for some
\(u\in\Zp^\times\),
\begin{equation}\label{bsd:eq:globalE}
 p^{r-1} Z_{r-1}
      =u\,\mathcal A_E\sum_{i=1}^r
                  \big(\operatorname{adj}(B)\mathbf l\big)_i P_i
             \quad\text{in } E(\Q)\otimes\Qp .
\end{equation}
Here a possible sign in the identification of the dual logarithm
is absorbed by \(u\). Since \(B\) is invertible this is nonzero.
Thus the global order is \(r-1\). Localizing and taking the
logarithm gives the criterion
\begin{equation}\label{bsd:eq:dichotomy}
 \ord_X z_p=
 \begin{cases}
  r-1,&\mathbf l^{\rm t}B^{-1}\mathbf l\ne0,\\
  r,&\mathbf l^{\rm t}B^{-1}\mathbf l=0 .
 \end{cases}
\end{equation}
Indeed the localized coefficient is finite, so the logarithm
detects it. In the second case the local order is at least \(r\)
and at most \(r\) by \eqref{bsd:eq:rows} and \eqref{bsd:eq:ell}.
The stronger period inputs used in Theorem~\ref{bsd:th:even} will rule
out the second alternative. The present calculation does not assume
those inputs and proves the dichotomy without a nonvanishing assumption on
the localization of the divided class.

\section{Higher leading coefficients and derived heights}\label{bsd:sec:higher}

Here we give a determinant description of the actual leading
term even if the height is singular. The dependence on higher
Taylor data will be explicit. Keep the hypotheses and the
determinant input of Theorem~\ref{bsd:th:coefficient}. No perfection or
finiteness theorem for abelian varieties is needed in this section.

\subsection{Successive connecting maps}

Use \(P=P(X)\) from the proof of Theorem~\ref{bsd:th:integral} for an
admissible row \(J\), with source \(\mathcal U\) and target
\(\mathcal W\) free over \(R\). A subscript zero on one of these
modules denotes its reduction modulo \(X\). For \(j\ge1\) define
\begin{align*}
 U_j&=\{v(0):v\in\mathcal U,\ Pv\in X^j\mathcal W\},\\
 D_j&=\{(X^{1-j}Pv)(0):v\in\mathcal U,\ Pv\in X^{j-1}\mathcal W\},
 &W_j&=\mathcal W_0/D_j .
\end{align*}
In particular \(U_1=\ker P(0)\) and \(W_1=\operatorname{coker}P(0)\)
over \(E\). Give them the lattices \(\mathcal S(T)_{\rm fr}\)
and \(\mathscr B_{\rm fr}\) under the compact support identification.
The second lattice can be smaller than \(N_{\rm fr}\).
Take intersection lattices in subspaces and image lattices in
quotients thereafter.

Define the \(j\)-th Bockstein by
\[
 \partial_j:U_j\longrightarrow W_j,\qquad
 v(0)\longmapsto (X^{-j}Pv)(0)\bmod D_j
                    \quad(Pv\in X^j\mathcal W).
\]
Replacing \(v\) by another permissible lift changes \(v\) by
\(Xv'\) with \(Pv'\in X^{j-1}\mathcal W\), giving the same class.
One has \(D_j\subset D_{j+1}\) by multiplying the lift by \(X\).
The image of \(\partial_j\) is \(D_{j+1}/D_j\), and the kernel
is \(U_{j+1}\), since a zero class allows subtraction of such
an \(Xv'\) to gain one order. Thus there is an isomorphism
\[
 \bar\partial_j: U_j/U_{j+1}
           \xrightarrow{\ \sim\ }\ker(W_j\to W_{j+1}).
\]
Its determinant in the indicated lattices is defined up to an
integral unit. At \(j=1\), before passing to these subquotients,
the matrix of \(\partial_1\) in the Selmer coordinates is
\(\pm B_{\mathfrak s}/p\).

If \(J(z_p)\ne0\), the determinant of \(P\) is nonzero by
\eqref{bsd:eq:minor}, \eqref{bsd:eq:mc} and \eqref{bsd:eq:localz}.
The sequence then terminates with \(U_j=W_j=0\) for all large
\(j\). Indeed \(P^{-1}\) has bounded pole order, forcing
\(v(0)=0\) for large \(j\), and the two spaces have the same
dimension at each step. Put
\begin{equation}\label{bsd:eq:deriveddef}
 t_j=\dim_E(U_j/U_{j+1}),\quad
 n_J=\sum_{j\ge1}j t_j,\qquad
 \mathfrak R_J=\prod_{j\ge1}
           \left(p^{j t_j}\det\bar\partial_j\right)\cO .
\end{equation}
These are the order and the regulator ideal for the specified row.
The factors of \(p\) implement the coordinate \(s-c\).
If the height is perfect then only the first map contributes
and \(\mathfrak R_J=(\det B_{\mathfrak s})\cO\).

\begin{theorem}[Higher coefficient]\label{bsd:th:higher}
For any admissible \(J\) with \(J(z_p)\ne0\), the series
\(G_J(s)=a!J(z_p)|_{X=\exp(p(s-c))-1}\), regarded formally, satisfies
\begin{equation}\label{bsd:eq:derived}
 \begin{aligned}
 \ord_{s=c}G_J
   &=n_J=\sum_{j\ge1}\dim_E U_j
       \ \ge\ r+\dim_E\ker B_{\mathfrak s},\\
 \big([ (s-c)^{n_J}]G_J\big)\cO
   &=a!\,\mathfrak R_J\,\mathfrak A_\alpha(T).
 \end{aligned}
\end{equation}
If \(C_{\mathfrak s}\ne0\), this computes the leading term of
\(L^{\min}_{p,\mathfrak s}\) using \emph{any} admissible row, and
\(n_J=h\). For arbitrary \(C_{\mathfrak s}\) it applies to
\(L^{\min}_{p,\mathfrak s}\) with any row realizing its expansion
as in \eqref{bsd:eq:rows}.
\end{theorem}

\begin{proof}
Use constant integral Smith bases for \(P(0)\) and keep its nonzero
pivot block. In \(U_1\) choose an integral basis adapted to the
descending \(U_j\), possible by saturation. For each group of
\(t_j\) basis vectors lift its members to \(v(X)\) with
\(Pv\in X^j\mathcal W\). Together with the fixed complement of
the kernel these form a basis over \(R\), with determinant at zero
an integral unit in the Smith coordinates. Factor \(X^j\) from
the corresponding image columns. At zero the resulting columns
project to the images under \(\bar\partial_j\) modulo \(D_j\).
The pivot columns span \(D_1\) and the successive columns form
bases on the graded pieces \(D_{j+1}/D_j\). Thus the remaining
determinant has nonzero constant term. Its valuation is
\begin{equation}\label{bsd:eq:graded}
 \lambda(N_{\rm tors})+
 \lambda(N_{\rm fr}/\mathscr B_{\rm fr})+
       \sum_{j\ge1} v(\det\bar\partial_j).
\end{equation}
Indeed the first summand comes from the pivots. On the quotient
by \(D_1\), a basis of \(\mathscr B_{\rm fr}\) adapted to the
filtration \(D_j/D_1\) contributes the second summand when
expressed in \(N_{\rm fr}\). The successive graded lattices of
this filtration are exactly the kernel lattices used in
\eqref{bsd:eq:deriveddef}. The remaining block triangular determinant
gives the last sum. In particular the free index is counted once.

We have proved \(\ord_X\det P=\sum j t_j\), which equals
\(\sum\dim U_j\) by telescoping. The first two dimensions
are \(r,\dim\ker B_{\mathfrak s}\). Substitute \eqref{bsd:eq:graded}
in \eqref{bsd:eq:minor} and use \eqref{bsd:eq:index} and
\eqref{bsd:eq:degreezero}. The constant multiplier
\(U(0)/E_S(0)\) and Lemma~\ref{bsd:lem:tame} restore all deletions
as in Theorem~\ref{bsd:th:coefficient}. Changing variables contributes
\(p^{n_J}=\prod_j p^{j t_j}\). This proves \eqref{bsd:eq:derived}.
If \(C_{\mathfrak s}\ne0\), every admissible row has the same
nonzero first coefficient in degree \(h\) by \eqref{bsd:eq:rows}.
The other assertion follows by existence in that equation.
\end{proof}

\begin{remark}\label{bsd:rem:limits}
The ideal in \eqref{bsd:eq:derived} is independent of the free
presentation by the equality itself. In the zero-prescription
case the first variation alone cannot pick a higher regulator.
Indeed \eqref{bsd:eq:rows} permits every tail in \(X^{h+1}R\).
For the minimal choice one must also use the Fourier data of
\eqref{bsd:eq:fallback}. In particular a row chosen to realize that
tail does not supply an independent arithmetic prediction of it.
The lower bound
\(\ord_{s=c} L^{\min}_{p,\mathfrak s}\ge r+\dim\ker B_{\mathfrak s}\)
is independent of any such choice.
\end{remark}

\section{Dependence on the arithmetic hypotheses and interpolation}
\label{bsd:sec:dependence}

\subsection{A version before finiteness and perfection}

Keep the supported determinant theorem. For this subsection do
not use either the finiteness theorem or the assertion of perfectness
for the polar height. Write
\[
 \begin{gathered}
 r_{\rm MW}=\operatorname{rank}E(\Q),\qquad
 \mathcal D=\Sha(E/\Q)[p^\infty],\qquad
 e=\operatorname{corank}_{\Zp}\mathcal D,\\
 r=r_{\rm MW}+e,\quad \mathcal D_{\rm red}=\mathcal D/\mathcal D_{\rm div}.
 \end{gathered}
\]
For an arbitrary section, let \(B_{\mathfrak s}^{\rm Sel}\) be its
height matrix on a basis of \(\mathcal S(T_pE)_{\rm fr}\), in
both variables under the polarization.

\begin{proposition}\label{bsd:prop:before}
For \(L=L^{\min}_{p,\mathfrak s}(E,s)\) one has
\begin{equation}\label{bsd:eq:before}
 \begin{aligned}
 \ord_{s=1}L&\ge r+\dim_{\Qp}\ker B_{\mathfrak s}^{\rm Sel},\\
 \big([ (s-1)^r ]L\big)\Zp
  &=\det B_{\mathfrak s}^{\rm Sel}\,
    \frac{\#\mathcal D_{\rm red}\prod_{q<\infty}c_q(E)}
         {\#E(\Q)_{\rm tors}^2}\Zp .
 \end{aligned}
\end{equation}
In particular \(\ord_{s=1}L=r_{\rm MW}\) is equivalent to finiteness of
\(\mathcal D\) and nondegeneracy of the height on
\(E(\Q)\otimes\Qp\) together.
\end{proposition}

\begin{proof}
Use the two Kummer sequences in Section~\ref{bsd:sec:curves} before
applying finiteness. Their discrete group \(\mathcal S(A)\)
is cofinitely generated by \eqref{bsd:eq:divdual} and the compact
support sequence, hence so is \(\mathcal D\). The kernel
\(E(\Q)\otimes\Qp/\Zp\) is divisible, hence injective as a
\(\Zp\)-module. The first sequence splits as modules. Passage to
the quotient by maximal divisible subgroups therefore gives
\(\mathcal X^\dagger=\mathcal D_{\rm red}\), a finite group.
The rank of \(T_p\mathcal D\) is \(e\), so the compact rank
is \(r\). The local computations did not use finiteness.
Apply \eqref{bsd:eq:general} for the coefficient and
Theorem~\ref{bsd:th:higher} for the order bound. If the order equals
\(r_{\rm MW}\), both \(e\) and the nullity must be zero. A cofinitely
generated \(p\)-primary group of corank zero is finite. The compact
sequence now identifies the height space with the Mordell--Weil
space. Conversely these two properties give a nonzero coefficient
in degree \(r=r_{\rm MW}\).
\end{proof}

\subsection{Variation of the section}

Return to the inputs of Corollary~\ref{bsd:cor:ell} and suppose \(r>0\).
For elliptic curves write \(\mathbf l\) and \(B\) as in
Section~\ref{bsd:sec:curves}. Parameterize sections affinely with the
polar section at \(t=0\). After a fixed nonzero scaling of \(t\),
\begin{equation}\label{bsd:eq:section}
 B_t=B+t\mathbf l\mathbf l^{\rm t},\qquad
 \frac{[(s-1)^r]L^{\min}_{p,t}}{[(s-1)^r]L^{\min}_{p,0}}
             =1+t\mathbf l^{\rm t}B^{-1}\mathbf l .
\end{equation}
Indeed a change \(\delta:t_V\to H\) of the section changes
\eqref{bsd:eq:hodge} by
\(\pm\langle\delta\log_V(x_p),\log_{V^\dagger}(y_p)\rangle\).
To see this choose a filtered lift of \(1\) in \(D_{\rm dR}(Y_y)\).
Its difference from the Frobenius-fixed lift represents the
Bloch--Kato logarithm of \(y_p\) in the tangent quotient, up to
the orientation sign. This follows directly from the exponential
sequence in \cite[Theorem 1.15]{Nek}, since the crystalline lift
is fixed and hence has zero Frobenius defect. The lift by \(a_y\)
of \(\delta\log_V(x_p)\) vanishes on the fixed lift and pairs
with the filtered lift by evaluation on their difference.
Its tangent class in the Tate line gives exactly the indicated
logarithm by \eqref{bsd:eq:lifts}. Both tangent spaces are lines, so
the scalar multiplying the product of the two logarithms identifies
\(\operatorname{Hom}(t_V,H)\) with \(\Qp\). This proves the
matrix identity, as in \cite[\S1.5]{Pol}. The determinant identity
and \eqref{bsd:eq:uniform} then give the exact ratio.

Thus if \(\mathbf l^{\rm t}B^{-1}\mathbf l=0\), every section
has the same nonzero coefficient, and the minimal functions
coincide by \eqref{bsd:eq:minimal} since \(h=r\). Otherwise one
section has a zero degree-\(r\) coefficient and order at least
\(r+1\). In the latter case \eqref{bsd:eq:dichotomy} places the
local class in the second line of \eqref{bsd:eq:C}. In particular the
first variation is indispensable there.

\subsection{Interpolations satisfying the BSD formula}

In weight two put \(D_1(X)=\log_p(1+X)\). Every analytic
interpolation over \(\Qp\) of the same twisted values with growth
\(O((1-\rho)^{-1})\) has the form
\[
                   F+D_1 Q,\qquad Q\in\Zp[[X]][1/p].
\]
Indeed division by the simple zeros of \(D_1\) gives an analytic
quotient on the open disc. The Gauss norm of \(D_1\) equals
\(\sup_{j\ge0}p^j\rho^{p^j}\asymp(1-\rho)^{-1}\)
near the boundary. For the lower bound take a power of \(p\)
between \(1/(p(1-\rho))\) and \(1/(1-\rho)\), and for the
upper bound maximize \(t\rho^t\). Multiplicativity gives bounded
coefficients of the quotient. The converse is immediate from
the same estimate.

For the polar section set \(b=[X^r]F_{\min}\ne0\).
When \(r=0\), \(Q_{\min}=0\) and all these interpolations give
the same central value. For \(r>0\), exact order and the same
leading ideal as in \eqref{bsd:eq:ell} hold precisely for
\begin{equation}\label{bsd:eq:Q}
 Q=Q_{\min}+(u-1)bX^{r-1}+X^rW,\qquad
         u\in\Zp^\times,\quad W\in\Zp[[X]][1/p].
\end{equation}
To prove this, the difference from \(F_{\min}\) equals
\(D_1(Q-Q_{\min})\), with \(D_1=X+O(X^2)\). The coefficients
below \(r\) vanish exactly if \(X^{r-1}\) divides the difference
of multipliers. The new coefficient in degree \(r\) is then
\(b+[X^{r-1}](Q-Q_{\min})\). In the analytic variable it is
multiplied by \(p^r\), giving \eqref{bsd:eq:Q}.

For an explicit formula in terms of twists set
\(A_\zeta=A_{1,\chi}\) with \(\chi|_\Delta=1\) and
\(\chi^{-1}(\gamma)=\zeta\), and put
\[
 \mathscr C_j=\sum_{m\ge1}\ \sum_{\operatorname{ord}(\zeta)=p^m}
                    \frac{\zeta A_\zeta}{(\zeta-1)^j}\quad(j\ge1).
\]
The order of summation is by complete conductor layers. Indeed
for \(m\ge1\) the proper rational function
\(p^m S_{0,m}(Y)/(Y^{p^m}-1)\) has partial fractions
\(\sum_{\operatorname{ord}(\zeta)=p^m}\zeta A_\zeta/(Y-\zeta)\)
by its residues and vanishing at infinity. The analytic convergence
of \eqref{bsd:eq:F} implies coefficientwise convergence after removing
the constant and dividing by \(D_1\), since \(D_1/X\) is a unit
at zero. Hence
\[
 \frac{F(X)}{D_1(X)}
     =\frac{A_1}{X}-\sum_{j\ge1}\mathscr C_j X^{j-1}.
\]
For \(r>0\) one has \(A_1=0\) and \(C_{\rm pol}=bX^r\), so
\begin{equation}\label{bsd:eq:Qmin}
 Q_{\min}=\sum_{j=1}^{r-1}\mathscr C_jX^{j-1}
                     +(\mathscr C_r+b)X^{r-1}.
\end{equation}
In particular the uncorrected Fourier series \(F\) gives
\eqref{bsd:eq:ell} exactly when all \(\mathscr C_j\) for \(1\le j<r\)
vanish and \(-\mathscr C_r/b\) is a unit. This recovers the
comparison of \cite[\S8.2]{Hex} in the present scope.
The value \(b\) in the definition is computed from the local
class \eqref{bsd:eq:C}. The ideal in \eqref{bsd:eq:ell} by itself does
not select a particular generator for \eqref{bsd:eq:Qmin}.

\section{Converse to the leading-term formula}\label{bsd:sec:converse}

Keep the globally reducible hypothesis of
Proposition~\ref{bsd:prop:forward}. Do not assume that \(U\) is a
unit. Put
\[
 \nu=\ord_X U,\qquad u_\nu=[X^\nu]U\in\cO\setminus\{0\},\qquad
 L=L^{\min}_{p,\mathfrak s}(f,s).
\]
Here \(\nu\) is the order in characteristic zero at the centre.
The unit condition is for the whole integral algebra \(\Lambda\).

\begin{theorem}[Order and leading ideal before the reverse divisibility]
\label{bsd:th:converse}
For any section and any stable lattice one has
\begin{equation}\label{bsd:eq:loss}
 \begin{aligned}
 \ord_{s=c} L&\ge \nu+r+\dim_E\ker B_{\mathfrak s},\\
 \big([ (s-c)^{r+\nu} ]L\big)\cO
     &=p^\nu u_\nu (c-1)!\det B_{\mathfrak s}\,
                      \mathfrak A_\alpha(T).
 \end{aligned}
\end{equation}
Consequently, exact order \(r\) and the ideal in
\eqref{bsd:eq:general} together are equivalent to both perfection
of the height and the supported main conjecture on the branch
\(b=c-1\bmod p-1\) at arithmetic index one. The latter unit
condition is equivalent to the nonvanishing test in \eqref{bsd:eq:finite}.
\end{theorem}

\begin{proof}
The following calculation uses only forward integrality.
The ring automorphism in the proof of
Proposition~\ref{bsd:prop:transport} identifies the two coordinates
up to an integral unit, whether or not either is a unit. Only
\eqref{bsd:eq:integralityonly} is needed to make the central class
regular. Indeed the minor calculation of
Theorem~\ref{bsd:th:integral} gives a regular vector for \(w\),
and \(E_S(0)\ne0\). The identity \eqref{bsd:eq:centre} and infinitely
many nonzero local specializations use only Kato's reciprocity
and nonvanishing at central twists. The construction of \(F\)
by signed symbols and the proof of \eqref{bsd:eq:rows} then work
unchanged. Neither step divides by \(U\).

Choose a row as in \eqref{bsd:eq:rows} realizing \(F_{\min}\).
In \(R\) one has
\[
 F_{\min}=a!\,X^\nu\frac{X^{-\nu}U}{E_S}\,
                   J(\loc_p w),\qquad
       \left.\frac{X^{-\nu}U}{E_S}\right|_{X=0}
                         =\frac{u_\nu}{E_S(0)}\ne0.
\]
Apply the integral calculation \eqref{bsd:eq:integral} to \(w\)
itself. The factor \(p^{r+\nu}\) in changing variables cancels
\(p^{-r}\) from Proposition~\ref{bsd:prop:height}, leaving \(p^\nu\).
Lemma~\ref{bsd:lem:tame} cancels \(E_S(0)\), giving the coefficient
in \eqref{bsd:eq:loss}. For the stronger lower bound use \(P(X)\)
from \eqref{bsd:eq:minor}. It has nonzero determinant because
\(F_{\min}\ne0\). In the filtration of Section~\ref{bsd:sec:higher},
\(\dim U_1=r\) and \(\dim U_2=\dim\ker B_{\mathfrak s}\).
Factoring the columns of \(P\) gives
\(\ord_X\det P=\sum_{j\ge1}\dim U_j\) independently of any
zeta element. This proves the bound. More precisely the same
calculation \eqref{bsd:eq:graded} gives
\begin{equation}\label{bsd:eq:lossderived}
 \begin{aligned}
 \ord_{s=c}L&=n_J+\nu,\\
 \big([ (s-c)^{n_J+\nu} ]L\big)\cO
          &=p^\nu u_\nu\,a!\,\mathfrak R_J\mathfrak A_\alpha(T).
 \end{aligned}
\end{equation}
The dependence on the chosen higher data is as in
Remark~\ref{bsd:rem:limits}.

Exact order \(r\) forces \(\nu=0\) and \(\det B_{\mathfrak s}\ne0\).
The nonzero fractional ideal on the right of \eqref{bsd:eq:general}
can now be cancelled. Its equality with the actual ideal says
\(U(0)\in\cO^\times\), equivalent to \(U\in\Lambda^\times\)
by the constant term criterion. Conversely a unit coordinate
and perfect height give the two assertions by \eqref{bsd:eq:loss}.
The integral change of variable preserves units, so this is
exactly the indicated branch, with no inference about the other
branches from a single central value.
\end{proof}

\begin{corollary}[Elliptic converse]\label{bsd:cor:converse}
Let \(E/\Q\) have supercuspidal type at the odd prime \(p\),
with \(E[p]\) globally reducible over \(\overline{\mathbf F}_p\).
Use the N\'eron normalization and an arbitrary section.
Use \(r_{\rm MW},\mathcal D,\mathcal D_{\rm red},r\) as in
Section~\ref{bsd:sec:dependence}, and write
\(\operatorname{Reg}_{\mathfrak s}^{\rm MW}\) for the determinant
on a basis of \(E(\Q)\) modulo torsion. The two assertions
\begin{equation}\label{bsd:eq:ellconverse}
 \begin{aligned}
 \ord_{s=1}L &= r_{\rm MW},\\
 \frac{L^{(r_{\rm MW})}(1)}{r_{\rm MW}!}
     &\sim_p \operatorname{Reg}_{\mathfrak s}^{\rm MW}
           \frac{\#\mathcal D_{\rm red}\prod_{q<\infty}c_q(E)}
                {\#E(\Q)_{\rm tors}^2}
 \end{aligned}
\end{equation}
hold together if and only if the following three statements hold.
\begin{enumerate}
 \item \(\mathcal D\) is finite.
 \item The height on \(E(\Q)\otimes\Qp\) is nondegenerate.
 \item \(z_{*,d_*+1}\ne0\) on the trivial branch.
\end{enumerate}
The last condition is equivalent to the supported determinant
equality for \(T_pE\) on that branch.
\end{corollary}

\begin{proof}
The Kummer and local volume calculations in Sections~\ref{bsd:sec:curves}
and~\ref{bsd:sec:dependence} give the compact rank \(r\) and
\[
 \mathfrak A_\alpha(T_p E)=
        \frac{\#\mathcal D_{\rm red}\prod_{q<\infty}c_q(E)}
             {\#E(\Q)_{\rm tors}^2}\Zp
\]
before using any determinant equality, finiteness or perfection.
In particular \eqref{bsd:eq:loss} gives
\[
 \ord_{s=1}L-r_{\rm MW}
       \ \ge\ \nu+\operatorname{corank}_{\Zp}\mathcal D
                         +\dim_{\Qp}\ker B_{\mathfrak s}^{\rm Sel}.
\]
All three terms are nonnegative. Equality of the order to
\(r_{\rm MW}\) forces their vanishing. The discrete group is cofinitely
generated, hence finite in corank zero, and the compact lattice
then identifies with Mordell--Weil after \(p\)-adic completion.
The coefficient equality is now equivalent to the unit test by
Theorem~\ref{bsd:th:converse}. Conversely the three statements give
\(r=r_{\rm MW}\), a perfect Selmer height and a unit coordinate,
which prove \eqref{bsd:eq:ellconverse}. For \(p\) odd the two
characters in this elliptic case are defined over \(\mathbf F_p\)
already, since the stable line over the algebraic closure is an
eigenline of complex conjugation with distinct signs.
\end{proof}

In particular, given the finiteness and polar height inputs,
the elliptic formula is equivalent in the globally reducible case
to one finite nonvanishing statement. This equivalence does not
itself prove that nonvanishing. The deduction in Corollary~\ref{bsd:cor:ell}
uses the reverse divisibility of Theorem~\ref{th:all}.

\section{The product formula for modular abelian varieties}
\label{bsd:sec:variety}

The scalar formula in weight two also has an arithmetic version
on an unsplit integral lattice. This requires two determinants
of change of basis. An isogeny used to decompose the rational
representation can have degree divisible by \(p\).

\subsection{The normalized product}

Let \(A/\Q\) be an abelian variety of dimension \(g\) in the
\(\Q\)-isogeny class of a product of modular abelian varieties
attached to weight-two newforms, all supercuspidal at the odd
prime \(p\). Here and below \(A\) denotes the variety.
Use the usual rational newform decomposition in Betti, de Rham
and \'etale cohomology, compatibly with the comparison maps.
More precisely, over a splitting field the data used are
\begin{equation}\label{bsd:eq:splitA}
 H^1(A)=\bigoplus_{i=1}^g V_1(f_i^*),\qquad
 V_p A^\vee=H^1_{\rm et}(A_{\overline{\Q}},\Qp)(1)
                 =\bigoplus_{i=1}^g V_i,\quad V_i=V_1(f_i^*)(1).
\end{equation}
Each orbit of embeddings of a coefficient field occurs in full,
with its given multiplicity. Indeed for the modular quotient one
pulls back differentials to the conjugate newform spaces. These
and their complex conjugates give its first cohomology by Hodge
decomposition. The corresponding rational Hecke summand gives
the same decomposition in the other realizations, by functoriality
of the correspondences and comparison. The passage from a
newform summand to its newform quotient in \cite{Ka} is an
isomorphism rationally. Products and pullback by the chosen
isogeny give \eqref{bsd:eq:splitA}. We need no assertion about
integral Hecke projectors. The \(L\)-function is
\(\prod_i L(f_i,s)\), since the collection is invariant under
conjugation.

Let \(\omega_1,\ldots,\omega_g\) be a rational basis of invariant
differentials on \(A\) integral and generating on its N\'eron
model at \(p\). Let \(\delta_1,\ldots,\delta_g\) be an integral
basis of the plus part of \(H_1(A(\C),\Z)\). Write \(e_j\)
for the dual basis of plus cohomology, integral at \(p\) since
\(2\) is invertible. Put
\[
 \mathcal P=(\textstyle\int_{\delta_j}\omega_k)_{j,k},\qquad
 \Omega_A^+=\det\mathcal P.
\]
Up to sign this is the volume of \(A(\R)^0\) for the chosen
differentials. Indeed the real Lie algebra modulo the fixed
period lattice uniformizes this component. The number of
components is a power of two since \(2A(\R)\) lies in the
identity component by the norm from \(A(\C)\).

On each summand choose a nonzero algebraic plus vector \(b_i\)
and a nonzero algebraic Hodge vector \(\alpha_i\). Write \(M_B\)
and \(M_D\) for the matrices with these columns in the \(e\)
and \(\omega\) bases, respectively. Then
\[
 \mathcal P M_D=M_B\,\operatorname{diag}(2\pi\mathrm i\,\Omega_i^+)
\]
by \eqref{bsd:eq:period}. With the polar sections of the individual
planes, define the following product of minimal interpolations
\begin{equation}\label{bsd:eq:product}
 \mathcal L_p(A,s)=
   \left[\frac{\det M_D}{\det M_B}\right]_p
               \prod_{i=1}^g L^{\min}_{p,{\rm pol}}(f_i,s;b_i,\alpha_i).
\end{equation}
The notation allows nonprimitive \(b_i\). Scaling \(b_i,\alpha_i\)
by \(u,v\) multiplies the associated series by \(u/v\).
Indeed the zeta class is linear in \(b_i\), the normalized dual
exponential and first variation scale by \(1/v\), and the
Fourier values scale by \(u/v\). The order \(h\) is unchanged,
so \eqref{bsd:eq:minimal} scales as asserted. Hence the determinants
in \eqref{bsd:eq:product} cancel all these choices. This also shows
that for each copy one can use the same fixed generators before
applying its embeddings. The product is unchanged by reordering
the summands. In the variable \(X\), at
\(X=\chi^{-1}(\gamma)-1\) for \(\chi|_\Delta=1\) its value is
\[
     \left(\frac{p^n}{\tau(\chi)}\right)^g
            \left[\frac{L(A,\chi,1)}{\Omega_A^+}\right]_p .
\]
The product is defined by this normalization, not by the
interpolation values alone.

In fact the series has coefficients in \(\Qp\). Use fixed
generators over each newform field and their conjugates.
Automorphisms over \(\Qp\) permute the embeddings above the same
coefficient place. Both determinants acquire the same permutation
sign. At this place the classes are scalar extensions of Kato's
map on the form over its completed coefficient field. Thus the
local prescriptions commute with the permutation, by naturality
of the polar section and the lifts. For the Fourier series one
can also see the covariance directly in \cite[Theorem 12.5(1)]{Ka}.
In our coordinates the algebraic ratio inside the bracket of
\eqref{bsd:eq:nodes} is a sum
\(\sum_v\chi(v)\sigma_v(t)\), with \(t\) the dual exponential
coefficient in the tensor of the form field with the cyclotomic
field and \(\sigma_v\) acting on the latter. An automorphism
sending the chosen root of unity to its \(u\)-th power gives
the sum for the conjugated data times
\((\chi^{\rm new})(u)^{-1}\) by reindexing. The same factor
occurs in the transformed Gauss sum. Thus \eqref{bsd:eq:F}
has the required covariance, and so does \eqref{bsd:eq:minimal}.
This proves descent.

\subsection{The determinant on the actual Tate lattice}

Use \(T_A=T_p A^\vee\), with dual \(T_p A\). Define the polar
height on \(A(\Q)\times A^\vee(\Q)\) by the sum of the dual
pairings in \eqref{bsd:eq:splitA} under Kummer, taking the dual
decomposition in the first variable. Equivalently use the
direct sum of the Hodge sections in \eqref{bsd:eq:hodge}. Indeed a
pair from different summands has a lift in the summand of the
second argument, globally and locally, so gives zero. This
height descends by the same naturality, and is perfect over
\(\Qp\) by \cite[Theorem 1.1]{Pol} and
\cite[Theorem 1.1]{Fin} for both varieties. Write
\(R_{\rm pol,\log}(A)\) for its determinant on
integral bases modulo torsion.

\begin{theorem}[Product formula]\label{bsd:th:product}
Under the conventions of Section~\ref{bsd:sec:main}, write
\(r_A=\operatorname{rank} A(\Q)\). Then
\begin{equation}\label{bsd:eq:bsdA}
 \begin{aligned}
 \ord_{s=1}\mathcal L_p(A,s)&=r_A,\\
 \frac{\mathcal L_p^{(r_A)}(A,1)}{r_A!}
  &\sim_p R_{\rm pol,\log}(A)
       \frac{\#\Sha(A/\Q)[p^\infty]\prod_{q<\infty}c_q(A)}
       {\#A(\Q)_{\rm tors}\,\# A^\vee(\Q)_{\rm tors}} .
 \end{aligned}
\end{equation}
Here \(c_q(A)=[A(\Q_q):A^0(\Q_q)]\) uses the identity
component of the N\'eron model. The formula has no condition on
the splitting of \(T_A\) over the coefficient integers, the
degree of a polarization or the residual representations.
\end{theorem}

\begin{proof}
Extend coefficients to the integers \(\cO\) of a sufficiently
large finite extension \(E/\Qp\), suppressing scalar extensions.
For \(T_i=T_A\cap V_i\) put \(T_\oplus=\bigoplus_i T_i\).
Choose the \(b_i\) primitive on the respective sign lines.
They then give a basis of the negative part of \(T_\oplus\)
after twisting. Thus for \(D=T_A/T_\oplus\),
\[
                 v(\det M_B)=\lambda(D^-).
\]
The exterior product of determinant generators for the \(T_i\)
is a generator for \(T_\oplus\). Its index relative to the
determinant for \(T_A\) is precisely \((\det M_B)\).
Indeed outside \((\varpi)\) the lattices agree, and at \((\varpi)\)
the alternating length for \(C(D)\) is \(\lambda(D^-)\)
by the global Euler formula, as in the lattice comparison in
Theorem~\ref{th:forward}. This computation applies in every
dimension and uses no residual hypothesis. Normality gives the
assertion for the two determinant lines.
Let \(w_A\) denote the generic image of an inverse determinant
basis for \(T_A\). With a common support \(S\), put
\(E_{S,A}=\prod_i E_{S,i}\) using \eqref{bsd:eq:ES}. Applying the
supported input to each \(T_i\) yields
\[
 \bigwedge_i z_i^{(p)}
      =u(X)\frac{\det M_B}{E_{S,A}(X)}\,w_A,
          \qquad u(X)\in\Lambda^\times .
\]

Choose rows \(J_i\) realizing the minimal expansions by
\eqref{bsd:eq:rows}. In N\'eron coordinates the map with \(g\)
outputs is \(J_A=M_D\bigoplus_i J_i\), with constant term the
dual exponential in the \(\omega\) basis. Write
\(B_A=(\bigwedge^g J_A)(\loc_p w_A)\), using exterior
localization. Taking determinants cancels both change of basis
factors in \eqref{bsd:eq:product}. The resulting equality in \(E[[s-1]]\) is
\[
             \mathcal L_p(A,s)=
         \left.\frac{u(X)B_A(X)}{E_{S,A}(X)}
                      \right|_{X=\exp(p(s-1))-1},
\]
where the right side is interpreted by formal substitution.
The Bockstein pairing is the direct sum of those for the \(J_i\)
under the rational identifications. Changing all output
coordinates by \(M_D\) transports the fibre identification with
it. Thus it is the polar height divided by \(p\), up to a fixed
sign, by Proposition~\ref{bsd:prop:height}.

We give the integral computation for \(B_A\) to specify exactly
which arithmetic lattice is used. The Kummer arguments of
Section~\ref{bsd:sec:curves} apply to both varieties by
\cite[Example 3.11]{BK}. At \(q\ne p\) there is an open pro-\(q\)
subgroup of finite index. At \(p\) the tangent spaces and the
finite spaces have dimension \(g\). The local pairing on free
parts identifies the singular lattice with the dual of the
finite lattice for \(T_p A\). Write \(l\) for the \(p\)-adic
valuation of a basis determinant of \(\log_A A(\Qp)\) in the
Lie basis dual to \(\omega\). By exponential adjunction the
constant row in differential coordinates maps the singular
lattice onto the dual of this logarithm lattice. Its determinant
valuation relative to integral singular coordinates is \(-l\).

Put \(\tau_B=v_p(\#B(\Q)_{\rm tors})\) for either variety \(B\),
\(\tau_q=v_p(\#A(\Q_q)[p^\infty])\) and
\(t=v_p(\#\Sha(A/\Q)[p^\infty])\).
Use \(v_p\) also on \(E\), with \(v_p(p)=1\).
The compact support sequence \eqref{bsd:eq:N} holds verbatim with
the rank-\(g\) singular lattice and
\(\mathscr B=\operatorname{Sel}_{p^\infty}(A/\Q)^*\)
after extension of coefficients. Indeed the same local
annihilator argument works for mutually dual \(g\)-dimensional
finite spaces, and the retraction exists by the same
\(\operatorname{Ext}^2\) vanishing. The free lattice of
\(\mathscr B\) is dual to
the completion of \(A(\Q)\) modulo torsion. The torsion length
of \(N\) plus the free index in \eqref{bsd:eq:index}, measured in
\(p\)-valuation units, is \(t+\sum_{q\in S_0}\tau_q-\tau_A\).
Degree zero contributes \(-\tau_{A^\vee}\).

Explicitly the free model has ranks \(a,a+n+g,n\) by generic
concentration on each plane. After splitting degree zero append
the \(g\) singular rows to the remaining \(n\) rows. As in
\eqref{bsd:eq:minor} their determinant divided by the degree-zero
minor gives the evaluation in integral singular coordinates.
This follows by expansion in the last \(g\) rows. Its constant
square matrix has kernel the free completion of \(A^\vee(\Q)\),
of rank \(r_A\) since \(A^\vee\) is isogenous to \(A\).
Taking the first derivative on this kernel and using the free
index as in Theorem~\ref{bsd:th:integral} proves vanishing below
\(r_A\) and gives
\[
 v_p([X^{r_A}]B_A)=
    v_p(R_{\rm pol,\log}(A))-r_A
     +t-\tau_A-\tau_{A^\vee}+\sum_{q\in S_0}\tau_q-l .
\]

Finally the connected special fibre has
\(q^g L_q(A,1)^{-1}\) rational points by the local factor
formula on its abelian, toric and unipotent parts. At \(q\ne p\)
the formal kernel is pro-\(q\), so
\(\tau_q=v_p(c_q(A)L_q(A,1)^{-1})\). At \(p\) the local factor
is one on every summand. The N\'eron volume is \(c_p(A)\),
since there are \(p^g\) residue tubes on the identity component
of volume \(p^{-g}\) each. Computing it by the logarithm gives
\(\#A(\Qp)_{\rm tors}p^{-l}\), hence
\(\tau_p-l=v_p(c_p(A))\). Division by \(E_{S,A}(0)\) cancels
the factors away from \(p\), and changing variables adds
\(r_A\) to the valuation. The remaining determinant is nonzero.
This proves \eqref{bsd:eq:bsdA}, descending the ideal to \(\Zp\).
\end{proof}

\section{Cyclotomic twists and all tame branches}\label{bsd:sec:twist}

The central formula of a single newform tests one branch.
We now identify the other branches using twists at \(p\).
This comparison does not use a determinant unit or either
arithmetic input on heights or finiteness.

Let \(f\) be as in Section~\ref{bsd:sec:central}. Let \(\theta\)
be any finite character of \(\Zp^\times\), regarded also as
a Dirichlet character and a Galois character via the arithmetic
cyclotomic character. Put
\[
  g=f\otimes\theta,\qquad
  \theta|_\Delta=\omega^{a-b},\qquad
  \mathcal T_\theta([u])=u^a\theta(u)^{-1}[u]\quad(u\in\Gamma).
\]
Here \(g\) is the primitive newform, and \(a=c-1\).
Both forms are supercuspidal at \(p\), since the Weil plane
remains irreducible on twisting. Extend the coefficients for
both forms and the character. The substitution
\[
       X\longmapsto\gamma^a\theta(\gamma)^{-1}(1+X)-1
\]
defines an integral automorphism, with inverse given by the
reciprocal multiplier. The constant of the substitution belongs
to the maximal ideal since \(\theta(\gamma)\) has \(p\)-power
order. This substitution is made in \(\Lambda\), before
completing at the central height-one prime.

Write \(U_{f,b}\) for the supported determinant coordinate
at arithmetic index one on branch \(b\), as defined in
Section~\ref{sec:lattice}, and \(U_g\) for the central coordinate of \(g\).
These coordinates are initially in the fraction field.
The generic line and nonvanishing needed for this definition
follow from \cite[Theorems 12.4 and 12.5(1)--(2)]{Ka} and the
support calculation of Section~\ref{bsd:sec:forward}, which does
not require residual reducibility.

\begin{theorem}[Transport of the integral normalization]\label{bsd:th:twist}
Use the transported stable lattice and the corresponding
primitive sign inputs. Then
\begin{equation}\label{bsd:eq:twist}
             U_g\,\Lambda
                   =\mathcal T_\theta(U_{f,b})\,\Lambda .
\end{equation}
This holds for arbitrary residual image, odd as well as even
characters \(\theta\), and arbitrary conductor at \(p\).
In particular the central unit tests of the \(p-1\) twists by
the characters of \(\Delta\) together test all the tame
branches of \(f\).
\end{theorem}

\begin{proof}
For the trivial character this is the change of variables in
Section~\ref{bsd:sec:central}, without its unit input.
Suppose \(\theta\) has conductor \(m=p^d>1\).

\smallskip
\noindent\emph{A correspondence at the ramified prime.}
We adapt the marked-point construction in
\cite[\S5.2]{Comp}.
Here the conductor need not be coprime to the old level.
Let \(N,N'\) be the levels of \(f,g\) and take a common multiple
\(M\). The levels are at least \(p^2\). Use \(Y_1(L)=Y(1,L)\)
and the weight coefficient system of \cite[\S\S2.1 and 8.3]{Ka}.
On an elliptic curve with marked point \(P\) of order \(Mm^2\)
put \(P_2=MP\), \(P_1=mP_2\). Fix
\(\xi=e_m(\tau/m,1/m)\) in the uniformization
\(\C/(\Z\tau+\Z)\), where \(e_m\) is the Weil pairing.
Choose \(Q\) in the \(m\)-torsion with \(e_m(Q,P_1)=\xi\).
For \(u\in(\Z/m)^\times\) set
\[
                 C_u=\langle P_1,Q+uP_2\rangle .
\]
Changing \(Q\) adds a multiple of \(P_1\) and does not change
\(C_u\). The second generator has order \(m\) modulo
\(\langle P_1\rangle\), since its \(m\)-multiple is \(uP_1\)
and if a multiple lies in \(\langle P_1\rangle\) its
coefficient of \(Q\) vanishes modulo \(m\). Indeed
\(\langle P\rangle\) meets the \(m\)-torsion in
\(\langle P_1\rangle\) and \(Q,P_1\) form a basis. The same
argument gives \(C_u\cap\langle P\rangle=\langle P_1\rangle\).
Thus \(C_u\) has order \(m^2\). On the quotient mark
\(m(M/N)\) times the image of \(P\), of order \(N\).
This defines a map to \(Y_1(N)\) over \(\Q(\mu_m)\).

Let \(t_u^*\) denote pullback, including the isogeny on the
coefficient system. For \(P=1/(Mm^2)\) the isogeny is \(z\mapsto mz\)
with target parameter \(\tau+u/m\) and marked point \(1/N\).
For geometric conjugation \(\sigma\) with cyclotomic value
\(v\bmod m\), the choice of \(Q\) is replaced by \(vQ\)
modulo \(P_1\), giving
\[
                 {}^\sigma t_u^*=t_{u v^{-1}}^* .
\]
Form \(\Phi\) from \(\sum_u\theta(u)t_u^*\) by restricting to
the \(f^*\) summand, taking trace down to \(Y_1(N')\) along
the usual change of marking, and projecting to \(g^*\).
The projectors are the rational newform projectors after
coefficient extension, using multiplicity one at exact level.
We keep the coefficient field fixed under geometric conjugation.
Thus
\begin{equation}\label{bsd:eq:Phi}
      {}^\sigma\Phi=\theta(v)\Phi,\qquad
      \Phi:V_1(f^*)\otimes\theta\xrightarrow{\ \sim\ } V_1(g^*).
\end{equation}
For the isomorphism, on the holomorphic line the pullback is
translation by \(u/m\) times \(m^{\kappa-2}\) from the isogeny on
the fibres. Finite Fourier transformation therefore gives a
nonzero multiple of the pullback of \(g^*\). Its coefficients
away from \(p\) are \(\theta^{-1}(n)a_n(f^*)\), and those at
multiples of \(p\) vanish on both sides since the local factors
are one. The trace of a pullback multiplies by the nonzero
degree. Thus \(\Phi\) is nonzero in Betti and \'etale cohomology
by comparison. Absolute irreducibility in characteristic zero
at \(p\) proves the isomorphism. In particular no unit is
asserted for the trace degree, the Gauss sum or \(m^{\kappa-2}\).

\smallskip
\noindent\emph{The period and the Kato class.}
Take a primitive source Betti vector \(e\) of sign
\((-1)^b=(-1)^a\theta(-1)\) before Tate transport. Give the
target the image of the twisted lattice. By \eqref{bsd:eq:Phi},
\(e'=\Phi_B e\) is primitive of sign \((-1)^a\). For the
period maps one has
\[
       \operatorname{per}_{g^*}\Phi_{\rm dR}
                       =\Phi_B\operatorname{per}_{f^*}
\]
after the chosen complex embedding by comparison for the same
correspondence. In particular the scalar on the Hodge line is
retained together with the scalar on the Betti line.

At cyclotomic level \(p^n\), \(n\ge d\), transport the class
for \(e\) by \(c\), tensor with the character generator and
apply \(\Phi\). These maps commute with the traces at all such
levels, since the character is trivial on the absolute Galois
group of that level. Write \(t_n\) for the local dual exponential
of the class before applying \(\Phi\), in the Hodge line tensored
with the cyclotomic field as in \cite[Theorem 12.5(1)]{Ka}.
The new dual exponential is \(\Phi_{\rm dR}t_n\) by functoriality
over that field. For \(\chi\) trivial on \(\Delta\), conjugation
on the cyclotomic field gives
\[
 \sum_\sigma\chi(\sigma)\sigma(\Phi_{\rm dR}t_n)
       =\Phi_{\rm dR}\sum_\sigma
                     (\chi\theta)(\sigma)\sigma(t_n).
\]
Apply the target signed period map. By the period identity and
Kato's reciprocity at \(j=c\), this gives
\[
     (2\pi i)^{c-1}L^{(p)}(f,\chi\theta,c)e'
       =(2\pi i)^{c-1}L^{(p)}(g,\chi,c)e' .
\]
The source projection has precisely the sign of \(e\), also for
odd \(\theta\). The target period map on the Hodge line with
this sign is injective. Thus the transported and the target
Kato classes have equal dual exponentials on these characters.
This proves equality in the generic target line. Indeed
degree one over \(\Lambda[1/p]\) is free of rank one by
\cite[Theorem 12.4]{Ka} and support comparison. A nonzero
difference in the trivial component and the target class would
be nonzero multiples of a common generator. Away from the
finitely many zeros of the multipliers, the equality of their
respective character tests to zero and to a nonzero value
would be impossible. Infinitely many nonzero target values
are supplied by \cite[Theorem 13.5(2)]{Ka}. This argument only
evaluates classes before central completion.

\smallskip
\noindent\emph{The integral coordinates.}
Starting at arithmetic index one, the extra Tate exponent is
\(-a\). Tensoring with \(\theta\) shifts the original tame
exponent \(b\) to \(b-a+(a-b)=0\). A principal group translate
is transported with multiplier \(u^a\theta(u)^{-1}\), since
the extra action on the coefficient vector is
\(u^{-a}\theta(u)\). This gives \(\mathcal T_\theta\) on both
the class and the cochains. At \(q\ne p\) the old argument in
the Euler polynomial becomes
\[
 q^{-1}\omega(q)^{-b}\langle q\rangle^{-a}
       \theta(\langle q\rangle)[\langle q\rangle]^{-1}
        =q^{-c}\theta(q)[\langle q\rangle]^{-1},
\]
as required for \(g\). The prime \(p\) contributes nothing.
Thus the supported classes correspond. The transported lattice
is carried isomorphically onto the chosen target lattice by
definition, so the determinant bases correspond up to an
integral unit. This proves \eqref{bsd:eq:twist}. The construction
also realizes the comparison for the compatible Betti and
de Rham character twist. Indeed the character line is the
\(\theta\)-line in \(H^0(\operatorname{Spec}\Q(\mu_m))\),
and \eqref{bsd:eq:Phi} amounts to descending the map from that
line tensored with \(V_1(f^*)\), by the displayed geometric
conjugation rule.
\end{proof}

In particular, for globally reducible residual semisimplification
and \(\kappa=2\), take the inertia-polar section on every twist.
With \cite[Theorem 1.1]{Pol}, the supported main conjecture for
all branches of \(f\) is equivalent to the expected orders and
ideals in \eqref{bsd:eq:general} on the \(p-1\) twists by characters
of \(\Delta\), by Theorem~\ref{bsd:th:converse}. In any even weight
the same equivalence holds if perfection on every twist is
included on the main conjecture side.

\section{BSD over cyclotomic fields and the all-branch criterion}\label{bsd:sec:cyclo}

Take an elliptic curve \(E/\Q\) as in Section~\ref{bsd:sec:main}.
In this section \(F\) is a finite subfield of
\(\Q(\mu_{p^\infty})\), \(d=[F:\Q]\) and
\(\Theta=\operatorname{Hom}(\operatorname{Gal}(F/\Q),
\overline\Q_p^\times)\). Use the same \(\Q\)-cyclotomic variable
\(X=\exp(p(s-1))-1\) at every level. We will obtain a test for
\emph{all} branches already for \(F=\Q(\mu_p)\).

\subsection{The function, the height and the period}

Put \(A_F=\operatorname{Res}_{F/\Q}E_F\), where \(E_F\) is
base change. Over the algebraic closure \(A_F\) is a product
indexed by embeddings of \(F\), with its product principal
polarization defined over \(\Q\). In all three rational
realizations,
\[
 H^1(A_F)=H^1(E)\otimes H^0(\operatorname{Spec}F).
\]
Indeed the pullbacks from the factors identify the two sides
over a splitting field with the same permutation action.
The character decomposition and \eqref{bsd:eq:Phi} give the system
\eqref{bsd:eq:splitA} for \(f_\theta=f_E\otimes\theta\),
\(\theta\in\Theta\), with \(f_E\) the newform of \(E\).
For a character factoring through \(\operatorname{Gal}(F/\Q)\)
its line in the full cyclotomic field is already in
\(H^0(\operatorname{Spec}F)\). These compatible realizations are
all that is needed in the proof of Theorem~\ref{bsd:th:product}.
In particular there is no integral decomposition assumption
when \(p\mid d\).

Define \(L_F(s)=\mathcal L_p(A_F,s)\) by the normalized product
\eqref{bsd:eq:product}. Define \(h_F\) on \(E(F)=A_F(\Q)\) using
the polar height of Section~\ref{bsd:sec:variety} and the product
polarization. Thus the section is chosen on the induced
representation over \(\Q\). No separate choice of a Hodge
complement over \(F\) is intended. We use
\(\operatorname{Reg}^{\rm MW}_F\) for its determinant modulo
torsion. The product uses the characters of \(\Q\) in its
interpolation rule. At the nodes \(\chi^{-1}(\gamma)-1\),
\(\chi|_\Delta=1\), it has values
\begin{equation}\label{bsd:eq:cyclonode}
 \left(\frac{p^n}{\tau(\chi)}\right)^d
       \left[\frac{L(E/F,\chi|_{G_F},1)}{\Omega_F^+}\right]_p ,
 \qquad \Omega_F^+=\Omega_{A_F}^+ .
\end{equation}
This follows from induction of the restricted character,
which gives the sum of \(\chi\theta\) over \(\Theta\), and
Artin formalism. The conductor in the prefactor is that of
\(\chi\) over \(\Q\). In particular no descent of that
prefactor to restricted characters is claimed.

Here are explicit comparisons at all places, including
ramification at \(p\). One has
\begin{equation}\label{bsd:eq:weil}
 \Sha(A_F/\Q)=\Sha(E/F),\qquad
 c_q(A_F)=\prod_{w\mid q}c_w(E_F).
\end{equation}
The first equality follows by Shapiro globally and locally,
including the archimedean places. For the second, the local
N\'eron model is the product of the restrictions of the local
N\'eron models along the integer rings. Indeed Weil restriction
along these finite free maps is smooth here, and satisfies the
mapping property by base change of smooth test schemes.
Reduction of the restricted model maps onto the restriction of
the special fibre along the residue fields. The kernel is
geometrically connected. To see this, filter the ring
\(\mathcal O_{F_w}/q\mathcal O_{F_w}\) by the powers of its
maximal ideal. Smooth lifting across successive square-zero
thickenings has vector group kernels given by the Lie algebra
tensored with the successive ideals. Restriction along the
separable residue extension preserves these connected kernels.
Thus membership in the identity component is exactly the
corresponding condition over each \(F_w\). Taking indices proves
\eqref{bsd:eq:weil}.

Choose a differential \(\alpha_F\) over \(F\) generating at all
\(w\mid p\), by weak approximation. If \((\beta_j)\) is a basis
of the inverse different trace-dual to an integral basis of
\(\mathcal O_F\), the differentials
\(\operatorname{Tr}_{F/\Q}(\beta_j\alpha_F)\) form a N\'eron
basis at \(p\) on \(A_F\). Indeed the Lie algebra of the
restricted model is obtained by restriction of scalars, so
evaluation is the trace pairing. Write \(D_F\) for the field
discriminant. Up to a rational \(p\)-unit the period is
\begin{equation}\label{bsd:eq:fieldperiod}
 |\Omega_F^+|=
 |D_F|^{-1/2}
  \prod_{w\ {\rm real}}\int_{E(F_w)^0}|\alpha_{F,w}|
  \prod_{w\ {\rm complex}}\int_{E(F_w)}
         |\alpha_{F,w}\wedge\overline{\alpha_{F,w}}| .
\end{equation}
For the displayed trace basis this is exact. On taking the
exterior product, the embedding matrix of the \(\beta_j\)
has absolute determinant \(|D_F|^{-1/2}\), and the two
conjugate embeddings give the indicated density at a complex
place. The real domains compute the volume of the identity
component. Thus changing to a basis integral at \(p\) by a
rational matrix invertible over \(\Zp\) changes this period only
by the stated unit.

\subsection{The formula and its converse}

Put \(r_F=\operatorname{rank} E(F)\),
\(\mathcal D_F=\Sha(E/F)[p^\infty]\),
\(e_F=\operatorname{corank}_{\Zp}\mathcal D_F\) and
\(r_F^{\rm Sel}=r_F+e_F\). Define
\[
  \mathcal A_F^{\rm red}=
  \frac{\#(\mathcal D_F/(\mathcal D_F)_{\rm div})
                    \prod_{w\nmid\infty}c_w(E_F)}
       {\#E(F)_{\rm tors}^2} .
\]
Let \(B_F^{\rm Sel}\) be the matrix of the same height on the
free compact Selmer lattice of \(A_F\) with the polarization.
Existence and the rank of this lattice follow as in
Proposition~\ref{bsd:prop:before} by Kummer theory and \eqref{bsd:eq:weil}.

\begin{theorem}\label{bsd:th:field}
Under the conventions of Section~\ref{bsd:sec:main}, for every
such \(F\) and without a residual hypothesis,
\begin{equation}\label{bsd:eq:field}
 \begin{aligned}
             \ord_{s=1}L_F(s)&=r_F,\\
 \frac{L_F^{(r_F)}(1)}{r_F!}
   &\sim_p \operatorname{Reg}^{\rm MW}_F\,
       \frac{\#\Sha(E/F)[p^\infty]\prod_{w\nmid\infty}c_w(E_F)}
            {\#E(F)_{\rm tors}^2} .
 \end{aligned}
\end{equation}

Now suppose \(E[p]\) is globally reducible. With none of the
three conclusions on the determinant unit, finiteness or
perfection assumed, use \(\mathcal A_F^{\rm red}\) in place of
the arithmetic fraction in \eqref{bsd:eq:field}. The resulting pair
of assertions is equivalent to the conjunction of
\begin{enumerate}
 \item finiteness of \(\mathcal D_F\),
 \item nondegeneracy of \(h_F\) on \(E(F)\otimes\Qp\),
 \item the supported main conjecture for \(E\) on every branch
       \(b_\theta\) with
       \(\theta|_\Delta=\omega^{-b_\theta}\), \(\theta\in\Theta\).
\end{enumerate}
Whenever \(F\) contains \(\Q(\mu_p)\), the third condition covers
every branch. With the finiteness and height inputs retained,
the single formula including its order for \(F=\Q(\mu_p)\)
is therefore equivalent to the full supported main conjecture
for \(E\) at \(p\).
\end{theorem}

\begin{proof}
The direct assertion follows from the proof of
Theorem~\ref{bsd:th:product}, the polarization, and \eqref{bsd:eq:weil}.
For the converse begin afresh with the forward coordinate.
Write \(U_b=U_{f_E,b}\) over \(\Zp[[X]]\). In a common
coefficient extension with integers \(\cO\) put
\begin{equation}\label{bsd:eq:UF}
 \begin{gathered}
 U_F(X)=\prod_{\theta\in\Theta}
   U_{b_\theta}\big(\theta(\gamma)^{-1}(1+X)-1\big),\\
 \nu_F=\ord_X U_F,\qquad u_F=[X^{\nu_F}]U_F.
 \end{gathered}
\end{equation}
Every twist has globally reducible residual semisimplification.
By Proposition~\ref{bsd:prop:forward} on these twists and
Theorem~\ref{bsd:th:twist} with \(a=0\), all factors are nonzero
and integral. This also proves integrality of the \(U_b\)
by taking all tame twists and descending coefficients.

The product determinant calculation of Section~\ref{bsd:sec:variety}
now gives \[u(X)U_F(X) B_{A_F}(X)/E_{S,A_F}(X)\] for the
formal series, with \(u\in\Lambda^\times\). Indeed in the
exterior class identity each individual zeta class contributes
its full coordinate by \eqref{bsd:eq:twist}. The index of the
Betti lattice, the transformation of the output rows, and
the cancellation of the two basis determinants are unchanged.
The rows exist by the argument of Theorem~\ref{bsd:th:converse}
before the reverse divisibility. Before finiteness, the
free ranks in the integral specialization are \(r_F^{\rm Sel}\) and
the torsion of the discrete dual has length given by the reduced
quotient, by the splitting in Proposition~\ref{bsd:prop:before}.
Factoring the vanishing columns of the square matrix as in
\eqref{bsd:eq:loss} gives
\begin{equation}\label{bsd:eq:fieldloss}
 \begin{aligned}
 \ord_{s=1}L_F&\ge
     \nu_F+r_F^{\rm Sel}+\dim_{\Qp}\ker B_F^{\rm Sel},\\
 \big([ (s-1)^{r_F^{\rm Sel}+\nu_F} ]L_F\big)\cO
   &=p^{\nu_F} u_F\,\det B_F^{\rm Sel}\,
                    \mathcal A_F^{\rm red}\cO .
 \end{aligned}
\end{equation}
In detail the first connecting matrix is the height divided
by \(p\) up to sign. The substitution contributes
\(p^{r_F^{\rm Sel}+\nu_F}\), leaving \(p^{\nu_F}\).
The local comparisons in \eqref{bsd:eq:weil} do not use finiteness.

Order \(r_F\) forces \(e_F=\nu_F=0\) and zero nullity.
Cofinite generation then gives finiteness and identifies the
free lattice with Mordell--Weil. Equality of the leading ideals
says \(U_F(0)\) is a unit. Since all factors are integral, this
holds exactly when each is a unit. Every substitution in
\eqref{bsd:eq:UF} is a local automorphism, so the condition is
\(U_{b_\theta}\in\Zp[[X]]^\times\) for every \(\theta\).
The implications reverse by \eqref{bsd:eq:fieldloss}. The tame
characters all occur when \(F\supseteq\Q(\mu_p)\).
\end{proof}

\section{Variation up the cyclotomic tower}\label{bsd:sec:growth}

There is also a numerical version of the all-branch test.
It gives the exact change in the valuation of the leading
quotient at every sufficiently high layer. Throughout this
section take \(E[p]\) globally reducible. The numerical criterion
below assumes forward integrality and perfection of the induced
polar height on the full rational Selmer spaces; it makes no
separate finiteness assumption on \(\Sha\). One may obtain
perfection on each summand from \cite[Theorem 1.1(b)]{Pol},
whose proof of that statement uses \cite[Theorem 1.1]{Fin}.

For \(m\ge0\) let \(F_m=\Q(\mu_{p^{m+1}})\), and put
\(N_m=\ord_{s=1}L_{F_m}\). For any nonzero analytic function
\(G\) near \(1\) write
\[
       G^*(1)=[(s-1)^{\ord_{s=1}G}]G(s).
\]
Use the actual leading coefficient to define
\begin{equation}\label{bsd:eq:dm}
 D_m=v_p\left(\frac{L_{F_m}^*(1)}
   {\det B_{F_m}^{\rm Sel}\,\mathcal A_{F_m}^{\rm red}}\right).
\end{equation}
These numbers use only the interpolations and the arithmetic
invariants. With the finiteness result of \cite{Fin}, the denominators are precisely
the arithmetic right sides of \eqref{bsd:eq:field}.

For each tame branch \(b\), let \(\mu_b,\lambda_b\) be the
Weierstrass invariants of the nonzero integral coordinate
\(U_b\) of \(E\). Thus
\(\mu_b=\min_j v_p([X^j]U_b)\) and \(\lambda_b\) is the least
index at which the minimum is attained. These invariants use
coefficients in \(\Zp\) and are independent of determinant units.

\begin{theorem}\label{bsd:th:growth}
The differences \(N_m-r_{F_m}^{\rm Sel}\) are nonnegative, nondecreasing
and eventually constant. The \(D_m\) are nonnegative nondecreasing
integers and for all sufficiently large \(m\) one has
\begin{equation}\label{bsd:eq:growth}
       D_m-D_{m-1}
           =\varphi(p^m)\sum_{b\bmod p-1}\mu_b
                       +\sum_{b\bmod p-1}\lambda_b .
\end{equation}
The supported main conjecture on all branches of \(E\) is
equivalent to boundedness of \(D_m\) even along an arbitrary
infinite subsequence. It is also equivalent to \(D_0=0\).
\end{theorem}

\begin{proof}
The character group at layer \(m\) has one character for
each pair \((b,\zeta)\), with \(\theta|_\Delta=\omega^{-b}\)
and \(\theta(\gamma)^{-1}=\zeta\), \(\zeta^{p^m}=1\).
Put
\[
 n_{b,\zeta}=\ord_{X=0} U_b(\zeta(1+X)-1),\qquad
 v_{b,\zeta}=v_p\left([X^{n_{b,\zeta}}]
                         U_b(\zeta(1+X)-1)\right).
\]
These numbers are nonnegative by integrality and the local
substitution. They do not depend on the choice of integral
unit multiplying \(U_b\). Perfectness and \eqref{bsd:eq:fieldloss}
give exact equalities
\[
 \begin{aligned}
 N_m-r_{F_m}^{\rm Sel}
      &=\sum_b\sum_{\zeta^{p^m}=1} n_{b,\zeta},\\
 D_m&=\sum_b\sum_{\zeta^{p^m}=1}
                        (n_{b,\zeta}+v_{b,\zeta}).
 \end{aligned}
\]
The extra \(n_{b,\zeta}\) in the second sum is the contribution
from the change to the variable \(s\). Integrality of \(D_m\)
also follows from \eqref{bsd:eq:dm} over \(\Qp\).
A nonzero series \(U_b\) has finitely many zeros in the open
disc by preparation, so the first sum stabilizes.

For \(\zeta\) of exact order \(p^m\), \(m\ge1\), write
\(e=\varphi(p^m)\). Then \(v_p(\zeta-1)=1/e\). If
\(e>\max_b\lambda_b\), the coefficient of degree \(\lambda_b\)
in \(U_b\) gives the unique term of minimum valuation in
\(U_b(\zeta-1)\). Earlier coefficients have valuation at least
\(\mu_b+1\), while later terms gain strictly more than
\(\lambda_b/e\) from evaluation. Hence \(n_{b,\zeta}=0\)
and \(v_{b,\zeta}=\mu_b+\lambda_b/e\). There are \(e\) such
roots, proving \eqref{bsd:eq:growth} with this explicit threshold.

If the valuations are bounded along any infinite subsequence,
both sums of nonnegative invariants must vanish. Each
\(\mu_b=\lambda_b=0\), which is exactly the simultaneous unit
condition. Conversely units give \(D_m=0\) at every layer.
At \(m=0\) only \(\zeta=1\) occurs and every branch occurs once.
Vanishing of the second sum then forces all the constant terms
to be units. This proves the last assertion.
\end{proof}

Applying Theorem~\ref{th:all} with the arithmetic inputs of
Section~\ref{bsd:sec:main} gives \(D_m=0\) and
\(N_m=r_{F_m}\) at every level. The criterion
\eqref{bsd:eq:growth} itself uses no reverse divisibility.

\part{Polar heights and higher-weight leading terms}
\section{Mixed extensions at the centre}\label{bsd:sec:mixed}

To establish exact central order in all even weights, we use the
simultaneous systems and period theorem of \cite{ATC}. The
localization result \cite[Proposition 50.5]{ATC} for nonnegative
weights does not apply directly to the central plane of weight
\(-1\). We establish the necessary statement below.

\subsection{Realization of both Selmer spaces}

Keep the planes of \eqref{bsd:eq:central}, put
\(k_0=\overline{\Q}\subset\Omega=\overline{\Q}_p\) and choose
also the complex embedding of \(k_0\). We only use rational
cohomology in this section. No unit statement for a Kato class
is needed. The two Selmer dimensions are equal, say \(r\), by
Theorem~\ref{bsd:th:integral}; its rank calculation only uses
the generic cohomology and duality, not the determinant unit.

Fix an admissible Euclidean tensor price, which exists by
\cite[Theorem 2.2]{Curve}. We use Definition 9.1 and Theorems
9.2 and 42.3 of \cite{ATC} over \(\Q\). In their neutral
Tannakian category of simultaneous systems, write \(D\) for
the de Rham fibre, \(B\) for the Betti fibre and
\(\mathcal T=\mathbf 1(1)\) for the Tate object. The filtrations
are strict, the pure grades are semisimple and the filtered
de Rham fibre realizes the usual one. The \(p\)-adic realization
after scalar extension is an equivalence with geometric
representations. The space \(E_f(P)\) of extensions of
\(\mathbf 1\) by \(P\) finite everywhere realizes the full
Bloch--Kato space, also for mixed \(P\).

Use coefficients in \(k_0\). Concretely, a finite diagram
in the scalar extension is defined over some number field,
by its finitely many matrix coefficients and arrows. Restrict
scalars to \(\Q\), then take the summand for the chosen
embedding. This description works for subquotients and
filtrations. For extensions one uses additivity in the coefficient
and the same projector. The local tests commute with it, as in
the image and intersection calculation of
\cite[proof of Theorem 42.3]{ATC}. In particular the comparison
with \(H^1_f\) is functorial for maps of mixed coefficients.
On the \(p\)-adic side a scalar extension to \(\Omega\) here
means taking finite coefficient extensions and then their union.

There is a simple pure plane \(M\) over \(k_0\) realizing
\(V_\Omega\). Indeed a stable line locally would be de Rham
and give a Weil--Deligne subobject, contrary to supercuspidality.
Thus \(V\) is absolutely simple. It is geometric and, by
\cite[Theorems 9.2 and 23.1]{ATC}, occurs in a pure system
with number field operators. Equivalently one can embed after
restriction of scalars into the realization of a rational system,
pass to a weight grade by simplicity, and split this semisimple
grade over \(k_0\). Its simple factors stay simple over \(\Omega\)
by semisimplicity in characteristic zero and scalar extension
of endomorphisms. Put \(M'=M^\vee(1)\). Thus
\begin{equation}\label{bsd:eq:finitebases}
 E_f(M)\otimes_{k_0}\Omega=\mathcal S(V)\otimes_E\Omega,\qquad
 E_f(M')\otimes_{k_0}\Omega=\mathcal S(V^\dagger)\otimes_E\Omega .
\end{equation}
These identifications will be used to test nonvanishing. They
are not identifications of integral bases.

\begin{lemma}\label{bsd:lem:alternating}
If \(M\simeq M'\), a self-duality of \(M\) is alternating.
\end{lemma}
\begin{proof}
By simplicity a perfect pairing with values in \(\mathcal T\)
is either symmetric or alternating, since its transpose is a
scalar multiple of it. Suppose it is symmetric. Put
\(\varepsilon=\det M\otimes\mathcal T^{-1}\). Its square
is trivial. If \(\varepsilon\) were trivial, the determinant
pairing would already give a nonzero alternating self-duality,
contradicting simplicity. Thus \(\varepsilon\) is nontrivial.
Its \(p\)-adic realization is an even quadratic character by
oddness of \(V\). It is the corresponding Artin object, by
the Artin comparison for finite schemes in \cite[Theorem 9.2]{ATC}
and full faithfulness after scalar extension. Indeed the Hom
space between the two lines is nonzero after extension, hence
before extension.

Combining the symmetric pairing with the exterior product
gives an isomorphism \(M\to M\otimes\varepsilon\), using
\(\varepsilon^2=\mathbf 1\). Its trace is a morphism
\(\mathbf 1\to\varepsilon\), hence zero. On the complex Betti
fibre choose a generator of the Artin line. The resulting
invertible endomorphism preserves the Hodge types and commutes
with the linear Betti involution at infinity, since the Artin
type is \((0,0)\) and the character is even. There are two
distinct type lines. Indeed \(M\) is pure and its filtration
jumps are \(-c,c-1\). The linear involution exchanges the types
\((u,v)\) and \((v,u)\) by the real comparison in
\cite[Definition 9.1]{ATC}. This remains true on the coefficient
summand since the involution, extended linearly, commutes with
its projector. It must exchange the two lines, since two distinct
diagonal types cannot have the same weight. The endomorphism
therefore acts by the same scalar on both lines, contradicting
its trace and invertibility.
\end{proof}

\subsection{Simultaneous mixed extensions}

Take bases \(x_j,y_i\) over \(k_0\) on the left of
\eqref{bsd:eq:finitebases}. In the self-dual case take
\(y_i=\lambda_*x_i\) via an isomorphism \(\lambda:M\to M'\).
Let \(X_j,Y_i\) be the corresponding extensions. There are
objects \(Z_{ij}\) fitting into
\begin{equation}\label{bsd:eq:blended}
 0\longrightarrow Y_i^\dagger\longrightarrow Z_{ij}
   \longrightarrow\mathbf 1\longrightarrow0,\qquad
 Y_i^\dagger=Y_i^\vee(1),\qquad Z_{ij}/\mathcal T\simeq X_j ,
\end{equation}
with the displayed extension finite everywhere. In fact
\(E_f(Y_i^\dagger)\to E_f(M)\) is an isomorphism. After
realization this is precisely the existence and uniqueness
argument preceding \eqref{bsd:eq:hodge}, applied to the fixed \(y_i\)
and every \(x\). Its proof uses reciprocity, local orthogonality
and the isomorphism on \(S\)-unit valuations over \(\Q\).
Now use \eqref{bsd:eq:finitebases} and its mixed-coefficient version
and descend the isomorphism by faithful scalar extension.
The identifications of the quotients in \eqref{bsd:eq:blended}
respect the specified endpoints.

Let \(G\) be the group of tensor automorphisms of \(D\) on
a full finite tensor stage containing these systems, the
Tate line and all their constituents. Work over \(k_0\).
One can take the stage generated by the underlying rational
systems, then extend scalars. Allow any further finite
enlargement. Put \(U=R_uG\), the unipotent radical. It acts
trivially on every simple and hence on every semisimple object.
A basis \(d_{\mathcal T}\) of \(D(\mathcal T)\) converts
Tate entries into scalars.

\begin{lemma}[Translations in the Tate line]\label{bsd:lem:blocks}
On \(D(X_j),D(Y_i)\) the translations of \(U\) have columns
\(a_j\in D(M)\), \(b_i\in D(M')\). If \(M\not\simeq M'\)
all these columns are independent and arbitrary. If \(M\simeq M'\)
the \(a_j\) are arbitrary and \(b_i=D(\lambda)a_i\).

There are elements of \(U\) fixing all these first extensions
and acting on every \(D(Z_{ij})\) by
\[
                 v\longmapsto v+C_{ij}\pi_{ij}(v)d_{\mathcal T},
\]
where \(\pi_{ij}\) is the projection to the unit. One can
prescribe any matrix \(C\) in the first case and any symmetric
matrix in the second.
\end{lemma}

\begin{proof}
The image in the first columns is a linear subspace stable
under \(G/U\). Indeed the map is additive with conjugation
action on the columns through the indicated simple planes,
and algebraic subgroups of vector groups are linear in
characteristic zero. If the image is proper in the sum of
the independent copies, semisimplicity and Schur's lemma give
a nonzero linear combination of extensions by one simple on
which \(U\) acts trivially. This combination factors through
the reductive quotient and splits, contrary to independence.
For isomorphic planes use just the \(X_j\) and functoriality
under \(\lambda\). This is the first-extension argument in
the proof of \cite[Proposition 50.5]{ATC}.

In a vector space splitting ordered as
\(D(\mathcal T),D(M),k_0\), a Lie algebra element of \(U\)
acts on \(D(Z_{ij})\) by a strictly upper triangular block
matrix with adjacent blocks \(-b_i,a_j\). The minus sign is
from the dual of \(Y_i\). All indicated first columns occur
also on the Lie algebra, by smoothness in characteristic zero.
For two such elements their bracket has only the corner block
\begin{equation}\label{bsd:eq:bracket}
                -b_i(a'_j)+b'_i(a_j).
\end{equation}
Compare the commutator calculation on division points in
\cite[p.~23]{Pol}. For different simples one may support \(b\)
in row \(i\) and \(a'\) in column \(j\), with \(a=b'=0\).
This gives each matrix unit. In the self-dual case use
Lemma~\ref{bsd:lem:alternating}. With \(a\) supported at \(i\)
and \(a'\) at \(j\), \eqref{bsd:eq:bracket} gives a nonzero
multiple of \(E_{ij}+E_{ji}\) for vectors pairing nontrivially.
This includes \(2E_{ii}\) if \(i=j\). Take linear combinations
and exponentiate in the unipotent group. The corner squares
to zero and the brackets vanish on every first extension.
This proves the lemma, also after extension of scalars.
\end{proof}

\section{The polar height in every even weight}\label{bsd:sec:polar}

In addition to the systems of Section~\ref{bsd:sec:mixed}, we use
the local comparison and genericity statements of
\cite[Theorem 43.1 and Proposition 50.3]{ATC}.

\subsection{The local comparison}

On the finite tensor stage include the Kummer system \(K(p)\)
of \cite[Lemma 50.2]{ATC}. Denote the algebraic local fibre of
Theorem 43.1 there by \(\omega_p\). On global morphisms the
comparisons belong to the torsor
\[
              \mathcal Z=\operatorname{Isom}^{\otimes}
                           _{k_0}(\omega_p,D).
\]
Write \(P_0\) for the actual semistable comparison at the branch
\(\log_p p=0\) in the specified local frame. Write \(\mathcal Z_*\)
for its geometric component. We use the following content of the
two results.
\begin{enumerate}
\item The individual linear Weil operators \(R(g)\), monodromy
      with its Tate input, and the spaces of Weil--Deligne
      maps are defined on the local fibre over \(k_0\), with their
      actual \(p\)-adic realizations. In particular inertia uses
      Fontaine descent with the scalar fixed on the extended
      linear fibre.
\item By right torus rescaling and monodromy translation over
      \(\Omega\), \(P_0\) can be made generic over \(k_0\) on
      \(\mathcal Z_*\). A regular function over \(k_0\) vanishing
      there at the modified point vanishes identically on the
      component. Both changes preserve transported invariant
      vectors for the Weil--Deligne pair. The torus commutes with
      the Weil operators. On \(M,M'\) the monodromy is zero.
\end{enumerate}
Consequently the conclusion on vanishing applies to rational
expressions defined at \(P_0\) in transported invariant vectors
and the transported inertia operators of the two planes. Indeed
their entries do not change at the modified point, including the
denominators being used. Clear denominators there. We will
translate such identities on the left by \(U\) over \(\Omega\).
This stays in the component by connectedness and fixes the
comparisons on all pure objects. The Hodge filtration in \(D\)
is held fixed throughout. The group here acts on the unfiltered
fibre functor.

Put \(H_M=\Fil^0D(M)\), \(t_M=D(M)/H_M\), with the same notation
for other objects. Set \(\mathscr P\subset\Omega\) equal to the
field generated over \(k_0\) by the entries, in algebraic de Rham
bases, of
\[
             P_0R_M(i)P_0^{-1}\qquad(i\text{ in inertia}).
\]
In these bases the polar section is defined over \(\mathscr P\).
Indeed the transported matrices give precisely the inertia action
used in \cite[\S1.3]{Pol}. At a crystalline extension for \(M\)
this is the transport of the descent action from the unramified
coefficient field, evaluated at the chosen embedding. There is no
Frobenius power for an inertia element. The fixed lines of each
nonscalar matrix have eigenvalues which are roots of unity,
hence lie over \(\mathscr P\). Take the reduced union. Averaging
the transverse sections, or taking the other stabilizer-fixed
line if \(H_M\) belongs to this divisor, gives the claim. The
independence and descent to the original field follow from
\cite[Theorem 1.1(a)]{Pol}. In the second case one can keep the
selected eigenvalue of one nonscalar stabilizer element and
solve for its other line. We need only an expression defined
at the actual point. We make no assertion of regularity across
the change of rule.

\subsection{Expression of the height as a period}

For \(A=X_j,Y_i,Z_{ij}\) denote its kernel over \(\mathbf 1\)
by \(P_A\). Take a lift \(f_A\in\Fil^0D(A)\) of \(1\) by strictness,
and the unique Weil--Deligne invariant lift \(e_A\) of \(1\) in
\(\omega_p(A)\). These can be taken over \(k_0\). To verify
the latter assertion, over \(\Omega\) the invariant vectors
are \(D_{\rm cris}(A_p)^{\varphi=1}\) after scalar extension.
Indeed killing monodromy, then taking inertia invariants and
the fixed space of the linearized Frobenius gives exactly this
description over \(\Qp\). Finiteness gives a crystalline lift
of \(1\). On the kernels for \(X_j,Y_i\) the crystalline space
is zero. On \(Y_i^\dagger=P_{Z_{ij}}\) it is the Tate line
where \(1-\varphi\) is invertible, so adjust the lift uniquely
to be fixed. Theorem 43.1 of \cite{ATC} now gives the assertion
by linear algebra. The invariant lifts on \(Z_{ij}\) project
to the ones on \(X_j\).

For a varying comparison \(P\) put
\[
       \ell_A(P)=[f_A-Pe_A]\in t_{P_A},\qquad
       \ell_j(P)=\ell_{X_j}(P),\qquad
       \ell'_i(P)=\ell_{Y_i}(P).
\]
Brackets denote tangent classes. The difference lies in
\(D(P_A)\), and changing \(f_A\) adds an element of filtration
zero. At \(P_0\) these are the local logarithms of the finite
classes up to a common sign. In the exponential sequence of
\cite[Theorem 1.15]{Nek}, lifting \(1\) by its crystalline
fixed lift gives zero \(1-\varphi\) component and the image of
the lift modulo the filtration component. Subtracting the
filtered lift of \(1\) computes that component in \(t_{P_A}\).
This gives the assertion with the same convention for all
three objects. Use \(d_{\mathcal T}\) of
\cite[Lemma 50.2]{ATC}, realizing as the cyclotomic basis
divided by its period, so the Tate logarithm is the Kummer
logarithm in this basis.

Let \(a_i(P):D(M)\to D(Y_i^\dagger)\) be the section annihilating
\(Pe_{Y_i}\). For a section \(s:t_M\to D(M)\) define
\(B_s(P)\) by
\begin{equation}\label{bsd:eq:matrixperiod}
 B_s(P)_{ij}d_{\mathcal T}
    =\operatorname{pr}a_i(P)s\ell_j(P)-\ell_{Z_{ij}}(P)
       \quad\text{in } t_{Y_i^\dagger}.
\end{equation}
The two terms have the same projection to \(t_M\) by strictness
and functoriality. The kernel is \(D(\mathcal T)\), since
\(\Fil^0D(\mathcal T)=0\). At \(P_0\), \eqref{bsd:eq:lifts} and
\eqref{bsd:eq:hodge} identify this matrix with the height matrix
up to one overall sign. In particular the relative minus sign
compares the local Hodge lift with the unique global finite lift.
If \(s\) has coordinates in \(\mathscr P\), express those
coordinates as rational functions of transported inertia, with
denominators nonzero at \(P_0\). In varying \(P\) one may use
a fixed algebraic reference section plus a variable map into
\(H_M\), so it remains a section. This puts \eqref{bsd:eq:matrixperiod}
within the genericity assertion above.

\begin{theorem}[Polar nondegeneracy]\label{bsd:th:perfection}
Subject to the simultaneous realization and period inputs just
specified, the inertia-polar height is perfect on
\(\mathcal S(V^\dagger)\times\mathcal S(V)\) in every even
weight and for every residual image. If \(r>0\), both localization
maps are nonzero. In any bases let \(u,v\) be the columns of
local logarithms of \(x_j,y_i\) in nonzero scalar coordinates
of the respective tangent lines, and \(B_0\) the polar height
matrix with the dual argument first. Then
\begin{equation}\label{bsd:eq:contraction}
                u^{\rm t}\operatorname{adj}(B_0)v\ne0.
\end{equation}
For \(r>0\) exactly one section over the original coefficient field has
degenerate height. In the coordinates of the simultaneous system
its parameter is transcendental over \(\mathscr P\), taking a
reference section and nonzero direction over \(\mathscr P\).
In rank zero every section gives the empty perfect pairing.
\end{theorem}

\begin{proof}
Work first in the bases of \eqref{bsd:eq:finitebases}, using algebraic
tangent coordinates. Suppose \(r>0\). If all the \(X_j\)
logarithms vanished, the same equations would hold on the
component. But postcomposition by \(U\) subtracts arbitrary
projected columns \(a_j\bmod H_M\) from the \(\ell_j\)
by Lemma~\ref{bsd:lem:blocks}. This is impossible. The argument
for \(Y_i\) is identical, using the surjection to the second
columns also in the self-dual case. Hence \(u,v\ne0\).

Now use the second part of Lemma~\ref{bsd:lem:blocks}. It fixes
all first-extension data and all pure data. On every \(Pe_{Z_{ij}}\)
it adds \(C_{ij}d_{\mathcal T}\), since the vector projects to
\(1\). Formula \eqref{bsd:eq:matrixperiod} therefore changes by
\(B_s(P)\mapsto B_s(P)+C\). In particular the determinant cannot
vanish at \(P_0\) for the polar rule. Otherwise it vanishes also
after adding \(zI_r\) for every \(z\in\Omega\), contradicting the
leading coefficient one in \(z\). This proves perfection.

There is an invertible symmetric \(C\) with
\(u^{\rm t}\operatorname{adj}(C)v\ne0\). Indeed choose \(w\) with
\((u^{\rm t}w)(w^{\rm t}v)\ne0\). The symmetric matrix
\(ww^{\rm t}+zI_r\) is invertible and has nonzero contraction
with \(u,v\) for general \(z\). Take its inverse for \(C\).
If \eqref{bsd:eq:contraction} failed, the same identity would hold
on adding every multiple of \(C\) to the period matrix. The
coefficient of degree \(r-1\) in that multiple is nonzero, a
contradiction. This includes \(r=1\). All these nonvanishing
statements pass to arbitrary bases and tangent coordinates.
For instance \(B_0\mapsto Q^{\rm t}B_0 P_1\) sends
\(u,v\) to \(P_1^{\rm t}u,Q^{\rm t}v\), multiplying the
contraction by \(\det(P_1)\det(Q)\) before any tangent rescaling.

For a nonzero direction \(\delta:t_M\to H_M\) the change along
\(s_{\rm pol}+t\delta\) adds \(t\,dvu^{\rm t}\) to the period
matrix, for \(d\ne0\). Indeed, evaluate the lift of
\(\delta\ell_j\) annihilating \(Pe_{Y_i}\) on \(f_{Y_i}\).
Its value is the pairing of \(\delta\ell_j\) with \(\ell'_i\),
which computes its tangent class in the Tate line by filtered
duality. This works for varying comparison and gives
\(d\in\mathscr P^\times\) in the chosen coordinates when
\(\delta\) is defined over \(\mathscr P\). For the actual
height the same rank-one variation follows up to the common
sign. Its determinant has nonzero slope by
\eqref{bsd:eq:contraction}, hence a unique root. Taking a direction
over \(E\) in the original representation shows this section is
defined over \(E\).

Finally suppose the root in simultaneous coordinates for a
direction over \(\mathscr P\) is algebraic over \(\mathscr P\).
It is the negative ratio of constant to linear coefficient of
the determinant. Clear denominators in a nonzero polynomial
relation for this ratio, expressing the coefficients by the
inertia entries. Genericity propagates the relation to all
translations by \(zC\) where the slope stays nonzero. Those
translations fix the coefficients. The numerator has degree
\(r\) in \(z\), and the denominator has degree \(r-1\) with
nonzero leading coefficient by the choice of \(C\). Their ratio
is nonconstant and cannot take values in a fixed finite root
set. This proves transcendence. Changing the reference section
and direction over \(\mathscr P\) is an invertible affine change.
\end{proof}

\section{Higher-weight leading terms and their localizations}
\label{bsd:sec:even}

We return to integral bases and the minimal function
\eqref{bsd:eq:minimal}. Write \(L_{\rm pol}(s)=L^{\min}_{p,{\rm pol}}(f,s)\).
The finite quotient is \eqref{bsd:eq:sha}; no integral lattice
of algebraic cycles is required.

\begin{theorem}[Even-weight central formula]\label{bsd:th:even}
Let \(\kappa=2c\ge2\), with arbitrary nebentype, odd \(p\) and
supercuspidal component at \(p\). Use Theorem~\ref{th:all}, the polar rule of
\cite[Theorem 1.1(a)]{Pol} and the realization and period
inputs of Sections~\ref{bsd:sec:mixed}--\ref{bsd:sec:polar}. For every
stable lattice, without a restriction on its reduction,
\begin{equation}\label{bsd:eq:high}
 \begin{aligned}
  \ord_{s=c} L_{\rm pol}(s)&=r=\dim_E H^1_f(\Q,V^\dagger),\\
  \frac{L_{\rm pol}^{(r)}(c)}{r!}\,\cO
     &=(c-1)!R_{\rm pol,\log}(T)\,\mathfrak A_\alpha(T).
 \end{aligned}
\end{equation}
The arithmetic ideal is \eqref{bsd:eq:arith}, including both global
invariant factors; the right side is nonzero. If \(r>0\), the orders of the global Kato class
and its localization, in the completed cohomology, satisfy
\begin{equation}\label{bsd:eq:bothorders}
      \ord_X z^{(p)}=\ord_X z_p=r-1,\qquad
      0\ne\loc_p Z_{r-1}\in H^1_f(\Qp,V).
\end{equation}
In rank zero both orders are zero.

With the additional central-order input
\cite[Theorem 1.1]{Order}, one also has
\begin{equation}\label{bsd:eq:complex}
                 r=\ord_{s=c}L(f,s).
\end{equation}
\end{theorem}

\begin{proof}
Theorem~\ref{bsd:th:perfection} supplies precisely the nonvanishing
required by Theorem~\ref{bsd:th:coefficient}. Thus \eqref{bsd:eq:general}
is a leading ideal. In positive rank apply the local logarithm
to \eqref{bsd:eq:vector}. In a nonzero scalar coordinate this gives
\[
 p^{r-1}\log_V(\loc_p Z_{r-1})
       =\pm\eta\,u^{\rm t}\operatorname{adj}(B_{\rm pol})
                                  \mathbf L^\dagger .
\]
Here \(u_j\) is the coordinate of \(\log_V(\loc_p x_j)\) and
\(\mathbf L^\dagger\) is a column of the allowed dual coordinates
by filtered duality. This expression is nonzero by
\eqref{bsd:eq:contraction}. The divisibilities and the finite
condition follow from Theorem~\ref{bsd:th:vector}, proving
\eqref{bsd:eq:bothorders}. For \(r=0\), \eqref{bsd:eq:centre} and
\eqref{bsd:eq:high} give a nonzero dual exponential at zero.

For \eqref{bsd:eq:complex} apply \cite[Theorem 1.1]{Order}
to \(V^\dagger=V_1(f)(c)\) over \(\Q\). It is absolutely
simple, geometric, and of weight \(-1\) since the good geometric
Frobenius eigenvalues have absolute value
\(q^{(\kappa-1)/2-c}=q^{-1/2}\). Take a field isomorphism
\(\overline{\Q}_p\simeq\C\) matching the fixed embeddings of
the algebraic numbers. The local polynomial at \(q\ne p\) is
\(P_{f,q}(q^{-c-z})\) in the variable \(z\) of that paper.
Indeed invariants of inertia in the representation are the
inertia invariants in the kernel of Weil--Deligne monodromy.
At \(p\) the polynomial is one. Thus the full finite \(L\)-function
there is \(L(f,c+z)\). The local conditions are exactly the
unramified and crystalline-kernel conditions used here. This
proves \eqref{bsd:eq:complex} independently of the assertion about
the \(p\)-adic order.
\end{proof}

\subsection{The branch before imposing the unit condition}

For globally reducible residual semisimplification, still use
the period inputs but omit the supported unit theorem. Put
\(\nu,u_\nu\) as in Section~\ref{bsd:sec:converse}. With forward
divisibility alone, \eqref{bsd:eq:high} changes to
\begin{equation}\label{bsd:eq:highloss}
 \begin{aligned}
       \ord_{s=c} L_{\rm pol}(s)&=r+\nu,\\
 \frac{L_{\rm pol}^{(r+\nu)}(c)}{(r+\nu)!}\,\cO
       &=p^\nu u_\nu (c-1)!R_{\rm pol,\log}(T)
                               \,\mathfrak A_\alpha(T).
 \end{aligned}
\end{equation}
Indeed \eqref{bsd:eq:loss} and Theorem~\ref{bsd:th:perfection} give the
two statements without a reverse divisibility. In particular
exact order tests \(\nu=0\), and then the required ideal tests
\(u_0\in\cO^\times\).

The two Kato orders now both equal
\(\nu+\max(0,r-1)\). To see this, the bound on the minors in
Theorem~\ref{bsd:th:integral} applied to \(w\), together with
\eqref{bsd:eq:ES} and \(E_S(0)\ne0\), gives this lower bound
globally and locally. In rank zero a larger local order
would contradict \eqref{bsd:eq:highloss} by \eqref{bsd:eq:rows}.
In positive rank suppose the local order were at least
\(\nu+r\). The coefficient of degree \(\nu+r\) of
\(a!J(z_p)\) would then be the same for all sections, since
their constant row is \(\ell_\alpha\). This contradicts
\eqref{bsd:eq:loss} for the polar and the unique exceptional section
of Theorem~\ref{bsd:th:perfection}. Thus the lower bounds are equalities.

In particular, with or without the unit input, \(h=r+\nu\)
in \eqref{bsd:eq:C} in the globally reducible case, taking
\(\nu=0\) with the unit input. For \(r>0\) the alternative
\(h=m=\nu+r-1\) would give a nonzero coefficient too early.
For \(r=0\) the nonzero coefficient in degree \(\nu\) forces
the first line of \eqref{bsd:eq:C}. Hence in every positive rank
the second line is essential and the polar coefficient there
is nonzero. Under the supported unit theorem the same statements
hold for arbitrary residual image by \eqref{bsd:eq:high} and
\eqref{bsd:eq:bothorders}.

Finally take \(g=f\otimes\theta\) for each of the \(p-1\)
characters of \(\Delta\), extended trivially on \(\Gamma\).
Twisting preserves global residual reducibility. By
Theorem~\ref{bsd:th:twist}, the conjunction of \eqref{bsd:eq:high} for
these forms, taking each one's own Selmer rank and normalization,
is equivalent under the period inputs and forward divisibility
to the supported main conjecture on every branch of \(f\).
This test uses no analytic-rank comparison.

\part{Noncentral critical values}
\section{Removing Euler factors before specialization}
\label{bsd:sec:unramified}

For the other critical integers a deleted Euler factor can
vanish at the point of specialization. We give a determinant
calculation that includes this case. It will also apply to
odd weights, for which there is no central critical integer.

Use the conventions of Section~\ref{bsd:sec:integral} with these
changes. Assume rational invariants vanish globally and at \(p\)
on the two planes. Retain the local hypotheses at \(p\), the
generic line in degree one and the same inverse action.
At \(q\ne p\) allow arbitrary local invariants and take the
unramified rational condition on both planes. Again propagate
the conditions by inverse image to lattices and by image to
discrete quotients. At \(q\notin S_0\) this last condition is
the full unramified subgroup by right exactness of Frobenius
coinvariants for the unramified coefficient sequence.

Write \(W=V^\dagger,\ T'=T^\dagger,\ A'=A^\dagger\).
For \(q\in S_0\setminus\{p\}\) set
\[
 \begin{aligned}
 \Xi_q&=(T')^{I_q}\otimes_{\cO}\Lambda,\qquad
 \mathcal U_q=[\,\Xi_q\xrightarrow{F_q[\langle q\rangle]-1}\Xi_q\,],
       &\deg&=0,1,\\
 \mathcal L_q&=\operatorname{RHom}_{\Lambda}
                      (\mathcal U_q,\Lambda)[-2],
       &\deg&=1,2 .
 \end{aligned}
\]
Here \(F_q\) is arithmetic Frobenius on the indicated coefficients.
The positive variable on the dual is essential. Use cup product
and the local invariant with the inflation of the unramified
complex \(\mathcal U_q\) to define
\(R\Gamma(\Q_q,\mathbb T)\to\mathcal L_q\). More explicitly,
\(\mathcal U_q\) computes the procyclic cohomology of the inertia
invariants of \(T'\otimes\Lambda(\Psi)\). Inertia acts trivially
on the variable, so the invariants are as displayed. The pairing
lands in \(\Lambda(1)\) with trivial variable action. Cup product
followed by the degree-two trace thus gives the adjoint map.
These constructions commute with specialization at \(X=0\),
using the free two-term model, or the compatible finite coefficient
quotients and their limits as in Section~\ref{bsd:sec:integral}.

Set
\begin{equation}\label{bsd:eq:adjust}
 \begin{aligned}
 C^\circ&=\operatorname{Fib}\left(C\longrightarrow
                 \bigoplus_{q\in S_0\setminus\{p\}}\mathcal L_q\right),\\
 E(X)&=\prod_{q\in S_0\setminus\{p\}}
       \det(1-F_q^{-1}[\langle q\rangle]^{-1}\mid\Xi_q).
 \end{aligned}
\end{equation}
Each local determinant is nonzero in \(\Lambda\), since
\([\langle q\rangle]\) is a nonconstant series and the determinant
polynomial has constant term one. Thus \(C^\circ\) has the same
generic line as \(C\). For suitable determinant bases the generic
image \(w^\circ\) of \(\det^{-1}C^\circ\) is
\begin{equation}\label{bsd:eq:adjustedw}
                         w^\circ=w/E(X).
\end{equation}
Indeed the extra factor of the inverse determinant is
\(\det\mathcal L_q\). For a generically invertible differential
from degree one to degree two the basis of this line maps to
the reciprocal determinant. Factoring \(F_q[\langle q\rangle]\)
out of \(F_q[\langle q\rangle]-1\) costs just a unit.

\begin{proposition}[Specialization with local invariants]
\label{bsd:prop:adjust}
The image of \(w^\circ\) in the completed global degree-one
cohomology is regular. Put
\(b^\circ=\ell_\alpha(\loc_p w^\circ\bmod X)\), with
\(\ell_\alpha,d_\alpha\) as in Section~\ref{bsd:sec:jet}.
If \(b^\circ\ne0\), both rational Selmer groups vanish,
\(\mathcal S(A')\) is finite, and
\[
                    b^\circ\cO=\mathfrak A_\alpha(T).
\]
The definitions \eqref{bsd:eq:tam} and \eqref{bsd:eq:arith} apply
unchanged even when \(E(0)=0\).
\end{proposition}

\begin{proof}
At \(X=0\) write a subscript \(*\) for derived specialization.
Use the integral map \(R\Gamma(\Qp,T)\to J_*[-1]\) with
coordinate \(L_0=d_\alpha\ell_\alpha\) from
Section~\ref{bsd:sec:integral}. Put
\[
          C_0^\circ=\operatorname{Fib}
                (C^\circ_*\longrightarrow J_*[-1]).
\]
Write \(K_q\) for the fibre of the local map to
\(\mathcal L_{q,*}\) at \(q\ne p\) in the support, and \(K_p\)
for the fibre of the integral map at \(p\).
The compact support triangle is
\[
 R\Gamma_c(G_{\Q,S},T)\longrightarrow C_0^\circ
        \longrightarrow \bigoplus_{q\in S_0}K_q\longrightarrow .
\]

We compute the local terms, in particular the finite error
from inertia. For \(q\ne p\) put \(B_q=W^{I_q}/(T')^{I_q}\).
There is an exact sequence
\[
 0\longrightarrow B_q\longrightarrow(A')^{I_q}
   \longrightarrow D_q\longrightarrow0,\qquad
              D_q=H^1(I_q,T')_{\rm tors}.
\]
Finiteness follows as in Section~\ref{bsd:sec:coefficient}.
Local duality identifies \(K_q\) with the \(E/\cO\)-dual,
shifted by \(-2\), of the cone on
\begin{equation}\label{bsd:eq:unrammap}
 [\,B_q\xrightarrow{F_q-1}B_q\,]\longrightarrow
                             R\Gamma(\Q_q,A').
\end{equation}
Indeed the domain is \(\mathcal U_{q,*}\otimes E/\cO\)
and the dual of the arrow is exactly the cup product map above,
by \cite[\S5]{PT}. This uses the ordinary linear duality
on discrete torsion modules from Section~\ref{bsd:sec:integral}.

The image on \(H^1\) in \eqref{bsd:eq:unrammap} is the propagated
finite subgroup, since \(W^{I_q}\to B_q\) is surjective and
coinvariants are right exact. Therefore \(H^1(K_q)\) maps
injectively to local \(H^1(T)\) with image its exact annihilator,
which is \(H^1_f(\Q_q,T)\) by rational unramified orthogonality
and propagation. Equivalently, unramified classes cup to zero
by cohomological dimension one on the quotient, and the local
Euler formula gives complementary rational dimensions.
The degree-zero cohomology of the cone in \eqref{bsd:eq:unrammap}
is an extension of the kernel on \(H^1\) by the cokernel on
\(H^0\). The lengths of these two groups add to
\(\lambda(D_q^{F_q=1})\). In fact taking Frobenius invariants
and coinvariants of the sequence for \(B_q\) gives
\[
 0\longrightarrow\operatorname{coker}H^0
   \longrightarrow D_q^{F_q=1}
   \longrightarrow\ker H^1\longrightarrow0,
\]
where the kernel is unchanged by the injective inflation from
the unramified quotient. The map on \(H^0\) is injective.
It follows that
\[
 H^3(K_q)=0,\qquad
 \mathfrak f(H^2(K_q))=\mathfrak c_q(T').
\]
At \(p\), \(H^1(K_p)=H^1_f(\Qp,T)\),
\(H^2(K_p)=H^2(\Qp,T)\), and \(H^3(K_p)=0\).

Let \(N=H^2(C_0^\circ)\). The local targets have no \(H^0\)
and the map from \(H^1\) of each local fibre is injective.
Thus \(H^1(C_0^\circ)=\mathcal S(T)\). By compact support
duality the triangle gives
\begin{equation}\label{bsd:eq:adjustedN}
 0\longrightarrow\mathcal S(A')^*\longrightarrow N
  \longrightarrow\bigoplus_{q\in S_0}H^2(K_q)
  \longrightarrow H^0(\Q,A')^*\longrightarrow0 .
\end{equation}
Here the last surjectivity follows already from the \(p\)-term
by injectivity of restriction on invariants. In particular
\(H^3(C_0^\circ)=H^3(C^\circ_*)=0\).

Take a bounded free model of \(C^\circ\) in degrees zero to
three. The differential onto degree three is surjective by
the last vanishing and Nakayama, so split off degree three
over \(\Lambda\). Global invariants vanish in degree zero.
Moreover the torsion of \(H^1(C^\circ_*)\) is still \(H^0(\Q,A)\),
since \(H^1(\mathcal L_{q,*})\) is free and \(H^0(\mathcal L_{q,*})=0\).
Thus the degree-zero Smith calculation \eqref{bsd:eq:degreezero}
and the cofactor construction of \eqref{bsd:eq:minor} apply to
\(C^\circ\). In particular \(w^\circ\) is regular over \(R\),
and the map \(C^\circ\to C\) gives the asserted image.

After splitting the nonzero degree-zero block over
\(R\) the remaining rows have size \(n\) by \(n+1\) by generic
rank. At zero the integral map to \(J_*[-1]\) is represented
on the complement since it kills the nonzero Smith pivots.
Append it to obtain a square matrix \(P_0\). Expansion of the
last row gives \(d_\alpha b^\circ=\pm u\det P_0/\det D_*(0)\)
with \(u\in\cO^\times\). Its kernel is the free Selmer lattice
and its cokernel is \(N\). Hence \(b^\circ\ne0\) implies that
\(\mathcal S(V)=0\) and \(N\) is finite. By
\eqref{bsd:eq:adjustedN}, \(\mathcal S(A')\) is finite. The image
of \(\mathcal S(W)\) in that group is divisible with kernel a
lattice, so \(\mathcal S(W)=0\) as well. In particular
\(\mathcal X^\dagger=\mathcal S(A')\).
Now take lengths in \eqref{bsd:eq:adjustedN}. The \(p\)-term has
length \(\lambda H^0(\Qp,A')\) and the Smith denominator has
valuation \(\lambda H^0(\Q,A)\). Division by \(d_\alpha\)
gives precisely \(\mathfrak A_\alpha(T)\).
\end{proof}

\section{The arithmetic formula at noncentral critical integers}\label{bsd:sec:critical}

The central interpolation of \cite{Hex} is specified for even
weight. For odd weight \(\kappa\), \(\kappa/2\) is not an integer and
there is no corresponding central integral Tate twist. There
is nevertheless an arithmetic identity at \emph{every}
critical integer in odd weight. The same argument covers all
noncentral critical integers in even weight. It needs none of
the period genericity, polar nondegeneracy or finiteness inputs.

Let \(f\) be a normalized cuspidal newform, supercuspidal at
the odd prime \(p\), of any weight \(\kappa\ge3\). Fix an integer
\(1\le j\le \kappa-1\), \(2j\ne \kappa\), and set
\begin{equation}\label{bsd:eq:criticalplanes}
 \begin{gathered}
  V_j=V_1(f^*)(\kappa-j),\qquad W_j=V_1(f)(j)=V_j^\vee(1),\\
  T_j\subset V_j,\qquad T'_j=T_j^\dagger,\qquad
  A_j=V_j/T_j,\qquad A'_j=W_j/T'_j,\qquad
  \sigma_j=(-1)^{\kappa-j-1}.
 \end{gathered}
\end{equation}
Use any stable lattice \(T_j\) and a primitive Betti vector
of sign \(\sigma_j\) on \(T_j(j-\kappa)\). Take \(\alpha\) and
\(\Omega_f^{\sigma_j}\) as in \eqref{bsd:eq:period} with this
vector and sign. Define the nonzero algebraic value in
its \(p\)-adic embedding by
\[
      \mathcal V_j(f)=(j-1)!
          \left[\frac{L(f,j)}{(2\pi i)^j\Omega_f^{\sigma_j}}\right]_p .
\]
In this section \(\mathfrak A_\alpha(T_j)\) always uses
\eqref{bsd:eq:criticalplanes} and the local logarithm of \(W_j\)
in \eqref{bsd:eq:dalpha}.

\begin{theorem}[Critical value away from the centre]\label{bsd:th:critical}
Under Theorem~\ref{th:all}, with no condition on the residual image,
\begin{equation}\label{bsd:eq:off}
 \begin{gathered}
 H^1_f(\Q,V_j)=H^1_f(\Q,W_j)=0,\qquad
                         \#\mathcal S(A'_j)<\infty,\\
 \mathcal V_j(f)\cO=(j-1)!\,\mathfrak A_\alpha(T_j).
 \end{gathered}
\end{equation}
In particular the finite factor at the top of \eqref{bsd:eq:arith}
is the Fitting ideal of the full discrete Selmer group on \(A'_j\).

For globally reducible residual semisimplification one can drop
the unit input. The two vanishing assertions and finiteness
still hold. The value ideal becomes
\begin{equation}\label{bsd:eq:offloss}
        \mathcal V_j(f)\cO
         =U_{f,j}(0)(j-1)!\,\mathfrak A_\alpha(T_j),
           \qquad 0\ne U_{f,j}(0)\in\cO ,
\end{equation}
where \(U_{f,j}\) is the supported coordinate in twist
\eqref{bsd:eq:criticalplanes} on the trivial tame component.
Consequently the ideal in \eqref{bsd:eq:off} at this one integer
tests the full branch \(j-1\bmod p-1\) at arithmetic index one.
\end{theorem}

\begin{proof}
At \(p\) the two Weil planes are absolutely irreducible,
with no inertia invariants. The filtration jumps are
\(j-\kappa,j-1\) and \(-j,\kappa-j-1\), respectively. This gives
the hypotheses at \(p\), including that \(\alpha\) generates
\(\Fil^0D_{\rm dR}(V_j)\), by \cite[\S\S9.2--9.4]{Ka} and
\cite[Theorems 0 and 1]{Sa}. There are no global rational
invariants. For \(q\ne p\) use the unramified conditions
of Section~\ref{bsd:sec:unramified}.

At arithmetic index one take \(b=j-1\bmod p-1\).
The integral automorphism \([u]\mapsto u^{j-1}[u]\)
inserts the principal part of \(\chi_{\rm cyc}^{1-j}\)
and the branch supplies its tame part. Thus it gives \(V_j\)
and transports the input of sign \((-1)^{\kappa+b}=\sigma_j\).
The group translates and the classes transform as in the
proof of Proposition~\ref{bsd:prop:transport}, since the extra
Tate exponent is \(1-j\). The supported product is exactly
\(E(X)\) of \eqref{bsd:eq:adjust}, with factors
\(P_{f,q}(q^{-j}[\langle q\rangle]^{-1})\). Hence in the
generic line
\[
             E(X)z_j^{(p)}=U_{f,j}(X)w,\qquad
             z_j^{(p)}=U_{f,j}(X)w^\circ .
\]
Use the determinant bases of \eqref{bsd:eq:adjustedw}.
Theorem~\ref{th:all} implies $U_{f,j}\in\Lambda^\times$.
For the second assertion use Theorem~\ref{th:forward} on the
original branch and the same integral transport. It applies in
both weight parities: the arithmetic representation is odd,
and the support calculation is unchanged. Hence
$0\ne U_{f,j}\in\Lambda$ without a reverse divisibility.

The class \(z_j^{(p)}\) is the actual image of the rational
primitive class by restriction of the open and Tate transport
by \(\kappa-j\). In particular it is regular before comparison with
\(w^\circ\), by \cite[\S12.2 and Theorem 12.5(1)]{Ka}.
The equality in the generic line therefore gives equality
after localization at \(p\) in \(\mathcal H\), which is free
over \(R\). This uses the regularity of Proposition~\ref{bsd:prop:adjust}
and avoids dividing by \(E(0)\).

Apply the same reciprocity law at \(j\) with trivial character.
The signed period exponent is \(\kappa-j-1\), so that
\[
           0\ne\mathcal V_j(f)
              =(j-1)!\,\ell_\alpha(\loc_p z_j^{(p)}\bmod X)
              =(j-1)!\,U_{f,j}(0)b^\circ .
\]
It gives algebraicity, and the omitted \(p\)-factor is one.
Nonvanishing on the right of the centre follows from
\cite[Theorem 13.5(1)]{Ka} since \(j\ge(\kappa+1)/2\) there.
On the left use the functional equation with \(f^*\) at
\(\kappa-j\). Both critical gamma factors are finite and nonzero.
Consequently \(b^\circ\ne0\) and \(U_{f,j}(0)\ne0\).
Proposition~\ref{bsd:prop:adjust} proves all the group assertions
and the two ideal formulas. The unit criterion follows since
\(\Lambda\) is local and the remaining ideal can be cancelled.
\end{proof}

\subsection{Twisted values and the interpolation nodes}

For any finite character \(\theta\) of \(p\)-power conductor
let \(g=f\otimes\theta\) be primitive. On the transported
lattice one has
\begin{equation}\label{bsd:eq:offtwist}
 U_{g,j}\Lambda
   =\mathcal T_{\theta,j}(U_{f,b})\Lambda,\qquad
 \mathcal T_{\theta,j}([u])=u^{j-1}\theta(u)^{-1}[u],\qquad
 \theta|_\Delta=\omega^{j-1-b}.
\end{equation}
Here the statement is about the fractional ideals before
any unit input. We give the changes required in the proof of
Theorem~\ref{bsd:th:twist}. The marked-point correspondence
\eqref{bsd:eq:Phi} has the same coefficient pullback \(m^{\kappa-2}\)
in both parities of \(\kappa\). The source sign is now
\((-1)^{\kappa+b}=\sigma_j\theta(-1)\), so the image has sign
\(\sigma_j\). Transport at the finite levels by \(\kappa-j\).
For each character \(\chi\) trivial on \(\Delta\) the two
signed tests are equal by
\[
 (2\pi i)^{\kappa-j-1}L^{(p)}(f,\chi\theta,j)e'
   =(2\pi i)^{\kappa-j-1}L^{(p)}(g,\chi,j)e'.
\]
Indeed the same conjugation rule for \(\Phi\) and both
period maps apply. The target values are all nonzero by the
preceding argument applied to the primitive twists of \(g\),
which remain supercuspidal at \(p\). The generic line argument
of Theorem~\ref{bsd:th:twist} thus applies before completion.
The extra twist is \(1-j\) together with \(\theta\), giving
the indicated principal multiplier and the trivial target
tame component. Its Euler argument is
\(q^{-j}\theta(q)[\langle q\rangle]^{-1}\).
This proves \eqref{bsd:eq:offtwist}. For globally reducible reduction,
at any fixed noncentral \(j\), testing \eqref{bsd:eq:off} for the
\(p-1\) tame twists is therefore equivalent to testing all
supported branches. This uses no period genericity.

When \(\kappa=2c\) and \(\theta|_\Delta=\omega^{j-c}\),
the value in \eqref{bsd:eq:nodes} is on the original branch.
For \(\theta\) of actual conductor \(p^n\) we have
\begin{equation}\label{bsd:eq:nodevalue}
 A_{j,\theta}(f)=
  \frac{p^{nj}}{\tau(\theta)}
  \left[\frac{\Omega_g^{\sigma_j}}{\Omega_f^{(-1)^{c-1}}}\right]_p
  \mathcal V_j(g).
\end{equation}
Indeed the two \(L\)-values agree at every factor and the ratio
of periods is algebraic by the two nonzero algebraic normalized
values. Thus \eqref{bsd:eq:off} computes the ideal at every such
node. In particular no unit status for the Gauss sum, conductor
power or period ratio may be presumed.

\section{Minimal corrections and critical interpolation}
\label{bsd:sec:fourier}

Return to \(\kappa=2c\) and set \(a=c-1\). In higher weight there
are \(2a+1\) critical lines. The coefficients of a single
Laurent series record the contribution from all of them.
The calculation also determines the order and leading term for
the exceptional section of Theorem~\ref{bsd:th:perfection}.

Use the notation \(A_i(\zeta),S_{i,n}\) of \eqref{bsd:eq:F}, where
\(0\le i\le 2a\). Put
\[
 d_i=\prod_{\substack{0\le j\le2a\\j\ne i}}(i-j),\qquad
 \delta_i=\frac{d_a}{d_i}
       =(-1)^{a-i}\frac{\binom{2a}{i}}{\binom{2a}{a}},
 \qquad \rho_{i,\zeta}=\gamma^{i-a}\zeta.
\]
For \(d\ge1\) define
\begin{equation}\label{bsd:eq:alllayers}
 \mathscr C^{(c)}_d
  =\sum_{i=0}^{2a}\delta_i
      \sum_{n\ge0}\ \sum_{\ord(\zeta)=p^n}^{\prime}
        \frac{\rho_{i,\zeta}A_i(\zeta)}
             {(\rho_{i,\zeta}-1)^d}.
\end{equation}
The prime omits only \((i,\zeta)=(a,1)\). This is the only
zero denominator, since \(\gamma\) has infinite order. Use
complete conductor layers. Let \(B\) bound the \(p\)-adic
absolute values of all coefficients of \(S_{i,n}\) for \(n\ge1\),
as in Section~\ref{bsd:sec:central}. Write \(|p|_p=p^{-1}\).

\begin{proposition}\label{bsd:prop:alllayers}
The sums converge and the Laurent expansion at zero is
\begin{equation}\label{bsd:eq:alllaurent}
          \frac{F(X)}{D_c(X)}
             =\frac{A_a(1)}X-\sum_{d\ge1}\mathscr C^{(c)}_d X^{d-1}.
\end{equation}
Truncating \eqref{bsd:eq:alllayers} at \(n\le N\), \(N\ge0\),
gives an error in absolute value at most
\(Bp^{-N}\max_i|\delta_i|_p\) simultaneously for
\(1\le d\le\varphi(p^{N+1})\).
\end{proposition}

\begin{proof}
The product defining \(D_c\) is
\(p\prod_{j=0}^{2a}(w_X-j)/d_a\).
The Lagrange factor in \eqref{bsd:eq:F} multiplied by
\(\log_p Y_i=p(w_X-i)\) is therefore \(\delta_iD_c\).
On division the remaining rational function at layer \(n\ge1\)
is
\[
  \frac{p^n S_{i,n}(Y_i)}{Y_i^{p^n}-1}
   =\sum_{\ord(\zeta)=p^n}\frac{\zeta A_i(\zeta)}{Y_i-\zeta}
   =\sum_{\ord(\zeta)=p^n}
       \frac{\rho_{i,\zeta}A_i(\zeta)}
            {X-(\rho_{i,\zeta}-1)} .
\]
The first equality follows by the residues and vanishing at
infinity, since the lower-order values of \(S_{i,n}\) vanish.
At \(n=0\) one has \(A_i(1)/(Y_i-1)\), with the same last
expression for \(\zeta=1\). The central term is \(A_a(1)/X\).
Expanding every other summand gives \eqref{bsd:eq:alllaurent}.
Passage to fixed Laurent coefficients follows also from convergence
in \eqref{bsd:eq:F} and \(D_c/X\) being a formal unit.

For the bound we extend the group ring argument of
\cite[\S8.1]{Hex} to the shifted roots. Work in the group
algebra with \(T^{p^n}=1\) in the group basis, and write
\(s=S_{i,n}(T)\), \(\lambda=\gamma^{i-a}\), \(Z=\lambda T-1\),
\(e=\varphi(p^n)\). The element \(s\) is killed by
\(\Phi_{p^n}(T)\), as is seen on characters. In \(\Zp[Y]\),
\[
           \lambda^e\Phi_{p^n}((1+Y)/\lambda)
                  =Y^e+pR(Y),\qquad R(0)\in\Zp^\times .
\]
Indeed reduction gives \(Y^e\) and the constant term has
valuation one. For \(\lambda=1\) it is \(p\), and otherwise
the valuations of \(\lambda^{p^n}-1\) and
\(\lambda^{p^{n-1}}-1\) differ by one since \(p\) is odd
and \(\lambda\in1+p\Zp\). Thus \(R(Z)\) is an integral
group ring unit by reduction modulo \(p,T-1\). On the kernel
of \(\Phi_{p^n}(T)\) over \(E\), \(Z^{-e}=-p^{-1}R(Z)^{-1}\).
For \(l=\lceil d/e\rceil\) use \(l\) such inversions and
multiply by \(Z^{el-d}\). This bounds the coefficients of
\(\lambda T Z^{-d}s\) by \(Bp^l\).
Orthogonality gives the inner layer of \eqref{bsd:eq:alllayers}
before \(\delta_i\) as \(p^n\) times the identity coefficient
of this element. Its absolute value is at most \(Bp^{l-n}\).
For \(n>N\) in the indicated range of \(d\) we have \(l=1\).
The ultrametric inequality proves the stated bound, retaining
the possible denominators of the \(\delta_i\).
\end{proof}

\begin{corollary}[Interpolations with the predicted leading ideal]
\label{bsd:cor:allselection}
Under the hypotheses of Theorem~\ref{bsd:th:even}, use the polar
leading formula \eqref{bsd:eq:high} and put
\(b=[X^r]F_{\min,{\rm pol}}\ne0\). Every \(E\)-analytic function
on the open unit disc with the same nodes and values and the
growth bound of \eqref{bsd:eq:F} has the form
\[
                G=F+D_cQ,\qquad Q\in\cO[[X]][1/p].
\]
If \(r=0\) they all have the same nonzero central value.
If \(r>0\), then
\begin{equation}\label{bsd:eq:allQ}
 \begin{aligned}
 Q_{\min,{\rm pol}}
    &=\sum_{d=1}^r\mathscr C^{(c)}_dX^{d-1}+bX^{r-1},\\
 b\cO&=p^{-r}(c-1)!R_{\rm pol,\log}(T)
                               \mathfrak A_\alpha(T).
 \end{aligned}
\end{equation}
Still for \(r>0\), after substitution \(X=\exp(p(s-c))-1\),
the function \(G\)
has the order and leading ideal of \eqref{bsd:eq:high} precisely when
\begin{equation}\label{bsd:eq:alltest}
 Q=Q_{\min,{\rm pol}}+(u-1)bX^{r-1}+X^rW,\qquad
             u\in\cO^\times,\quad W\in\cO[[X]][1/p].
\end{equation}
In particular the uncorrected Fourier function passes this test
if and only if
\[
 \mathscr C^{(c)}_d=0\quad(1\le d<r),\qquad
                  -\mathscr C^{(c)}_r/b\in\cO^\times .
\]
For the exceptional section in positive rank the order \(n_*\)
and the leading coefficient in \(s-c\) are respectively
\begin{equation}\label{bsd:eq:exception}
       n_*=\min\{d>r:\mathscr C^{(c)}_d\ne0\},\qquad
                       -p^{n_*}\mathscr C^{(c)}_{n_*}.
\end{equation}
\end{corollary}

\begin{proof}
Divide \(G-F\) by the simple zeros of \(D_c\). The quotient is
analytic on every strict disc and thus on the open unit disc.
Near the boundary the logarithm has Gauss norm comparable to
\((1-\rho)^{-1}\) as in Section~\ref{bsd:sec:dependence}. Subtracting
a fixed constant does not change this norm there. Multiplicativity
gives \(\|D_c\|_\rho\asymp(1-\rho)^{1-\kappa}\).
Hence the quotient has bounded coefficients. Conversely every
such \(Q\) works. This part uses only the analytic data.

Now \(h=r\), and for \(r>0\) the central value \(A_a(1)\)
vanishes. Apply \eqref{bsd:eq:minimal} to \eqref{bsd:eq:alllaurent}
and \(C_{\rm pol}=bX^r\) to obtain \eqref{bsd:eq:allQ}.
Since \(D_c=X+O(X^2)\), the coefficients below \(r\) agree
exactly when the two multipliers agree modulo \(X^{r-1}\).
The difference of the degree-\(r\) coefficients is then
\([X^{r-1}](Q-Q_{\min,{\rm pol}})\). This proves
\eqref{bsd:eq:alltest} and its specialization to \(Q=0\).
For the exceptional section \(C_{\mathfrak s}=0\) and the
correction simply cancels the first \(r\) regular coefficients
in \eqref{bsd:eq:alllaurent}. The remaining series is nonzero by
Proposition~\ref{bsd:prop:interpolation}. Its first surviving term,
multiplied by \(D_c\) and expressed in \(s-c\), gives
\eqref{bsd:eq:exception}. The order here uses the Fourier data
beyond the first variation.
\end{proof}

\appendix

\section{Character components of the auxiliary-conductor unit space}
\label{sec:tameaudit}

We justify a step in the factorization of \cite{Kriz} used in
Section~\ref{sec:Katzratio}.
In \cite[p.~25]{Kriz} the full group of $p$-units of a
real cyclotomic field is treated as a regular representation
after tensoring with $\mathbf C$. At general auxiliary
conductor there can be more than one prime above $p$.
Only a single character component enters the logarithm
comparison. We verify that step directly, retaining the
special-value formulas of \cite[p.~24]{Kriz} as inputs.

\begin{lemma}\label{lem:logtransfer}
Let $n=fp^a$, $(p,f)=1$, $a\ge2$, and let $\chi$ be an
even primitive character of conductor $n$. Write
$M^+=\mathbf Q(\mu_n)^+$, $A=\operatorname{Gal}(M^+/\mathbf Q)$,
and $S_n$ for the primes of $M^+$ above $n$. On
\[
  \left(\mathbf C\otimes_{\mathbf Z}
            \mathcal O_{M^+}[1/n]^\times\right)^{\chi^{-1}}
\]
the logarithm at any one real embedding, extended
$\mathbf C$-linearly, is injective, and this space has
dimension one. The same holds with only $p$ inverted.
In particular, an equality at this embedding of logarithms
of two vectors in this space with algebraic coefficients
gives the same equality of $p$-adic logarithms under
compatible embeddings.
\end{lemma}
\begin{proof}
First take ordinary units. Dirichlet's unit theorem
identifies their complexification under the vector of
real logarithms with the augmentation hyperplane of
$\mathbf C[A]$. Each nontrivial character occurs once.
On a character line the entries are translates of a
single entry by nonzero character values. Thus vanishing
of one entry implies vanishing of the vector.

The extra valuations in the localization sequence map
to the permutation space $\mathbf C[S_n]$. For
$\ell\mid n$ the summand over $\ell$ is induced from
the trivial representation of a decomposition group
$D_\ell$. The restriction of $\chi$ to its inertia is
nontrivial by primitivity. Indeed the inertia image
from the full cyclotomic field is the image of the
$\ell$-primary modulus factor in $(\mathbf Z/n)^\times$,
and $\chi$ is trivial on the sign quotient's kernel.
Primitivity means it cannot be trivial on that factor.
Frobenius reciprocity therefore kills the $\chi^{-1}$
component of every extra summand. Exactness on character
spaces proves both assertions about units.

For the last assertion subtract the vectors. Injectivity
gives zero in the complexified group, hence zero over the
algebraic coefficients by faithful scalar extension. Map
these coefficients into $\mathbf C_p$ and apply the linear
extension of the $p$-adic logarithm on the group. This uses
no injectivity assertion about the $p$-adic logarithm.
\end{proof}

In the finite-character step of \cite[pp.~23--25]{Kriz}
away from the quadratic discriminant, take $n$ to be the
exact conductor of the even extension, with the stipulated
split auxiliary conductor. There $C^+(x),F^+(x)$ are the
cyclotomic and normed elliptic units indexed by $x\in A$.
The two vectors $\sum_{x\in A}\chi(x)\otimes C^+(x)$
and $\sum_{x\in A}\chi(x)\otimes F^+(x)$ have character
$\chi^{-1}$ by the conjugacy of the indexed units.
The special-value identities there and complex Artin
factorization give
\[
 \sum_{x\in A}\chi(x)\log|F^+(x)|
   =-3n w_n B_{1,\chi\delta}
                \sum_{x\in A}\chi(x)\log|C^+(x)|,
\]
where $w_n$ counts the roots of unity congruent to one
modulo $n\mathcal O_K$. In fact $L(\chi,0)=0$,
$L(\chi\delta,0)=-B_{1,\chi\delta}$, and the two logarithm
coefficients in the derivatives at zero are $-1/(6nw_n)$
and $-1/2$ respectively. The lemma gives the same formula
with $\log_p$. The factor $3$ is retained also when $p=3$.
This verifies the passage between logarithms used in that
finite-character step. Theorem 28 of \cite{Kriz}, including
its functional equation argument for the other parity on
restriction, is the external result used in the main proof.

\section*{Use of generative AI}
The work was developed under human guidance, with the text primarily
generated by AI. Some parts have been checked and understood by a
human, but not all.

\renewcommand{\bibliofont}{\small}

\end{document}